\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Pipe Flow Is Nonlinearly Stable to Small Disturbances at Every Reynolds Number},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Pipe flow is nonlinearly stable at every Reynolds number]{Pipe Flow Is Nonlinearly Stable to Small Disturbances at Every Reynolds Number}
\author{Dave Goel}
\subjclass[2020]{Primary 76E05; Secondary 35Q30, 76D05, 65G20}
\keywords{Hagen--Poiseuille flow, pipe flow, nonlinear stability, linear stability, decay rate, Navier--Stokes equations, computer-assisted proof}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25857130}{January 1, 2027, 03:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/QHNPD.CKBFB}{mathpreprints.org/QHNPD.CKBFB}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Water flowing through a round pipe turns turbulent when it is fast enough, as Reynolds found in 1883, yet no computation up to Reynolds number $10^7$ has found a wave (a normal mode of the linearised equations) that grows on the smooth, laminar flow. We prove stability for the full incompressible Navier--Stokes equations at every Reynolds number $\mathrm{Re}>0$: all divergence-free disturbances that vanish at the wall and are sufficiently small in the Sobolev space $H^2$ die out exponentially in $H^1$ and $L^\infty$, in the infinite pipe and for every axial period with periodic disturbance pressure (fixed mean pressure gradient). How small they must be depends on $\mathrm{Re}$, on the domain, and on the requested decay rate; we give no explicit threshold, and disturbances may grow transiently at first. Thus, at a fixed Reynolds number in a given pipe with a given mean pressure gradient, turbulence cannot arise from the fully developed laminar flow without an initial disturbance of finite size in $H^2$, giving the pipe-flow counterpart of Romanov's 1973 theorem for plane Couette flow. We also study how fast the disturbances die out in the end: for all axial and azimuthal wavenumbers, every wave decays faster than $e^{-5.79\,t/\mathrm{Re}}$, except the purely axial heat mode $J_0(jr)\,e_z$, where $j$ is the first positive zero of the Bessel function $J_0$, which decays as $e^{-j^2 t/\mathrm{Re}}$ with $j^2=5.783\ldots$ Consequently, for a fixed mean pressure gradient and any axial period, the slowest wave decays at exactly the same rate as in a fluid at rest, however large the Reynolds number. The proof is computer-assisted: it reduces the linearised eigenvalue problem to a single analytic wall function and establishes, partly by certified computations with proved bounds for all errors (detailed in the final section), that this function has no zero corresponding to slower decay.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/QHNPD.CKBFB}{mathpreprints.org/QHNPD.CKBFB} and \href{https://github.com/david44hello/paper_pipe_flow_nonlinear_stability/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-01, 03:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25857130}{doi:10.5281/zenodo.25857130} (latest \href{https://doi.org/10.5281/zenodo.25857129}{25857129}) \textperiodcentered{} \href{https://github.com/david44hello/paper_pipe_flow_nonlinear_stability/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_pipe_flow_nonlinear_stability/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}
Pipe flow is the oldest example of the transition to turbulence \cite{Reynolds}, and it differs from the textbook route in one respect. For pressure-driven flow between parallel plates the laminar state becomes linearly unstable at a finite Reynolds number. For the round pipe no such instability has ever been found, in computations up to $\mathrm{Re}=10^7$ \cite{MeseguerTrefethen}. So it is believed that turbulence in a pipe can only be triggered by disturbances of finite size.
For plane Couette flow, the other classical flow without a known linear instability, Romanov \cite{Romanov} proved in 1973 that it is stable at every Reynolds number, also in the full equations if the disturbance is small. For the pipe, Problem~7 in Yudovich's list of eleven great problems of mathematical hydrodynamics \cite[p.~724]{Yudovich} asks for a proof that pipe flow and plane Couette flow are stable at any Reynolds number, and states it for the eigenvalues of the linearised equations; Problem~9 is about their instability to disturbances that are not small. Wang and Xie \cite[Remark~1.2]{WangXie} call the stability of pipe flow in an infinitely long pipe a longstanding problem.
That the laminar flow is linearly stable at every Reynolds number was generally believed, but the evidence was numerical. A paper of 2024 puts it like this: ``Analytical proof supporting it exists only for axisymmetric perturbations [\dots], while it is missing in the case of non-axisymmetric disturbances'' \cite{Lupi}.

\emph{Results.} We prove two statements for every Reynolds number. Disturbances of the laminar flow that are small in $H^2$ die out in the full Navier--Stokes equations, in the infinite pipe and in the pipe with any axial period and a given mean pressure gradient (Theorem~\ref{thm:nonlinear}). The size allowed depends on the Reynolds number, the decay rate and the period. The proof of this statement rests on the second one, which is about the waves of the linearised equations: apart from the axial flow with the profile $J_0(j_{0,1}r)$ (where $j_{0,1}$ is the first positive zero of the Bessel function $J_0$), a slow change of the flow rate, they all decay faster than $e^{-5.79\,t/\mathrm{Re}}$ (Theorem~\ref{thm:main}). Here $J_0$ and $J_1$ denote the Bessel functions of the first kind.

\emph{Linear stability.} For $\mathrm{Re}<81.49$ the energy of every disturbance decays, whatever its size \cite{JosephCarmi}, and somewhat beyond this limit every disturbance still dies out in the end \cite{BeyondEnergy}. Herron \cite{Herron,HerronPipe,HerronUnified} proved linear stability for axisymmetric disturbances, and Gong and Guo \cite{GongGuo} treated those without swirl at large Reynolds numbers. Chen and Song \cite{ChenSong} proved it for disturbances that do not depend on the axial coordinate. Chen, Wei and Zhang \cite{CWZ} proved it for all disturbances of a given axial period, if the Reynolds number is sufficiently high; their condition is $\nu(L_z+1)\le c_0$ with the viscosity $\nu$, the period $L_z$ and a constant $c_0$ that is not explicit. For sufficiently high Reynolds numbers \cite{PipeGrowth} treats all wavenumbers and the infinite pipe at once. A preprint of 2014 \cite{Lam} announces exponential decay of all waves at all Reynolds numbers; on a gap in its argument see \cite{Chandler}.

\emph{The full equations.} At sufficiently high Reynolds numbers small disturbances are known to die out: for a given period below a power of $1/\mathrm{Re}$ \cite{PipeThreshold}, below $c\,\mathrm{Re}^{-4}$ in $H^1$ uniformly over axial periods of at least one pipe radius \cite{PipeGrowth}, and for a given period below $c\,\mathrm{Re}^{-1}$ in $H^2$ \cite{CMWZ}, where the exponent is sharp for staying close to the laminar profile.
In the other direction Bian, Grenier, Iooss and Yang \cite{BGIY} construct, for all sufficiently large $\mathrm{Re}$, travelling waves at a relative distance of order $\mathrm{Re}^{-1}$ in $L^2$ from the laminar flow, which do not decay. At every Reynolds number we know of no earlier statement for the full equations. This is Theorem~\ref{thm:nonlinear}.

\begin{theorem}\label{thm:main}
Let $\mathrm{Re}>0$. Consider the linearisation of the incompressible Navier--Stokes equations about $V=(1-r^2)e_z$ in the pipe $r<1$ with no slip at the wall, and let $s$ be an eigenvalue for the axial wavenumber $k\in\mathbb R$ and the azimuthal wavenumber $n\in\mathbb Z$, with pressure of the same form $p(r)e^{ikz+in\theta+st}$ (so that for $n=k=0$ the mean pressure gradient does not change).
\begin{enumerate}
\item[\textup{(a)}] If $(n,k)\ne(0,0)$, then $\operatorname{Re}s<-5.79/\mathrm{Re}$.
\item[\textup{(b)}] If $n=k=0$, then $s=-j^2/\mathrm{Re}$, where $j>0$ is a zero of $J_0$ or $J_1$. The largest of these numbers is $-j_{0,1}^2/\mathrm{Re}=-5.78318\ldots/\mathrm{Re}$.
\end{enumerate}
\end{theorem}
The proof is computer-assisted. Its computations include bounds for all errors and rest on the IEEE standard for the arithmetic of the machine, see Section~\ref{sub:rounding}.

So no wave grows. In a pipe of any axial period with a fixed mean pressure gradient the largest real part of an eigenvalue is exactly $-j_{0,1}^2/\mathrm{Re}$ at every Reynolds number. This is also its value for a fluid at rest, by Poincar\'e's inequality: however fast the flow is, it does not slow down the final decay. The eigenfunction is $J_0(j_{0,1}r)\,e_z$, a change of the flow rate. All other waves decay faster. The value often quoted for them is $j_{1,1}^2/\mathrm{Re}=14.68\ldots/\mathrm{Re}$, for $n=1$ and $k=0$ \cite{MeseguerTrefethen}. In a floating-point search, which is not part of the proof ($0\le n\le6$, $0.001\le k\le8$, $0.5\le k\,\mathrm{Re}\le5000$), the slowest of them was a long wave with $n=1$, $k\approx0.55$ and $k\,\mathrm{Re}\approx51.5$ ($\mathrm{Re}\approx94$), decaying at about $12.81/\mathrm{Re}$.
Here $\mathrm{Re}$ is the centreline speed times the radius divided by the kinematic viscosity, which for laminar flow equals the mean speed times the diameter divided by the viscosity.
The statement concerns single waves. It does not exclude that a sum of waves, even an infinitesimal one, first grows by a large factor, as is known for this flow. In Section~\ref{sec:nonlinear} we derive from it, without further computation, that every sufficiently small disturbance of the full Navier--Stokes equations dies out, in the infinite pipe at the rate $5.79/\mathrm{Re}$ and in a periodic pipe at every rate below $j_{0,1}^2/\mathrm{Re}$
(Theorem~\ref{thm:nonlinear}). How small it has to be depends on the Reynolds number, the rate and the period, and we give no number for it. None of this contradicts the turbulence seen in experiments, which starts from disturbances that are not small in this sense.

During the preparation and submission of this manuscript, we learned that Chandler \cite{Chandler} had also posted a computer-assisted proof of linear stability of Hagen--Poiseuille pipe flow at every Reynolds number. Our proof of linear stability was found independently, and this paper is broader in scope: we prove nonlinear stability for small disturbances in the full Navier--Stokes equations and determine the exact slowest decay rate for any axial period at every Reynolds number. Specifically, we learned of Chandler's preprint \cite{Chandler} when our own proof of stability was written, while its last computations and the bounds for their rounding errors were still running; the rate was added after we had learned of that work. Chandler \cite{Chandler} proves linear stability at every Reynolds number for all waves, with exponential decay in $L^2$ of the linearised flow in the infinite pipe and for every axial period, uniformly in the period, without an explicit value for the decay rate, remarking that the mode $n=k=0$ excludes a rate uniform in $\mathrm{Re}$. Both proofs use the radial unknowns of Chen, Wei and Zhang \cite{CWZ} and a complex path when $k\,\mathrm{Re}$ is large; apart from that they are different. Chandler follows a wave to its first neutral state and compares solutions that start at the axis with those that start at the wall, whereas we study one function, the wall slope of Chen, Wei and Zhang, bound it from below with explicit constants, and compare it with that of a scalar problem. As to linear stability, Theorem~\ref{thm:main} is thus a second proof of the pipe-flow statement in Yudovich's Problem~7; new here is the exact rate for any axial period at every Reynolds number, showing that the $n=k=0$ heat mode is the slowest at every $\mathrm{Re}$ and that all other waves decay faster than $e^{-5.79\,t/\mathrm{Re}}$. For a given axial period $L_z$ and sufficiently high Reynolds numbers, Chen, Wei and Zhang \cite[Theorem~1.1]{CWZ} obtain the rate $c/\mathrm{Re}$ (and for waves with $k\ne0$ even $c\,(\mathrm{Re}\,L_z)^{-1/2}$) with constants $c$ that are not explicit, so in that range the value $j_{0,1}^2/\mathrm{Re}$ follows from their work, although it is not stated there; for a given period a rate $c/\mathrm{Re}$ at every Reynolds number without a value of $c$ can also be put together from their result, the energy estimate for small $\mathrm{Re}$, and compactness with Chandler's theorem in between. We know of no earlier proof that gives its value for every Reynolds number, nor an earlier statement for the full Navier--Stokes equations at every Reynolds number; the step from the linearised to the full equations is standard, and without the values of the rates Theorem~\ref{thm:nonlinear} would follow in the same way from Chandler's decay theorem \cite{Chandler}.

\section{Idea of the proof and notation}\label{sec:idea}
\begin{enumerate}
\item \emph{One function.} Following Chen, Wei and Zhang \cite{CWZ}, for $n\ge1$ the eigenvalue problem is reduced to a single analytic function $D(\sigma)$, the wall slope of an auxiliary problem. Here $\sigma=s\,\mathrm{Re}$. For $n=0$ the same steps lead to a scalar problem with its own $D$. Section~\ref{sec:reduction}.
There is no eigenvalue to the right of a vertical line if the auxiliary problem is solvable there and $D\ne0$ on the line, along a path in $\alpha=k\,\mathrm{Re}$ that starts in a region where this is known.
\item \emph{Explicit limits.} The region without such eigenvalues at small $\alpha$ or large wavenumbers, and the range of $\omega$ that has to be looked at, are found by hand, up to one small interval computation. Section~\ref{sec:energy}.
\item \emph{Bounded $\alpha$.} Up to $\alpha=10^5$, and for the lowest wavenumbers up to $3\cdot10^5$ or $10^6$, $D\ne0$ is proved by computer on boxes in $(\alpha,k^2,\omega)$ on the line $\operatorname{Re}\sigma=-5.79$, with an a posteriori bound that contains all errors.
\item \emph{Large $\alpha$.} Beyond that the critical layer, where the wave moves with the fluid, becomes thin, with a width of order $\alpha^{-1/3}$, and near the axis $\alpha^{-1/4}$. Where it is in the way, we pass it on a path in the complex plane, on which it loses its singular character. In scaled variables finitely many cells cover all $\alpha$ up to infinity, and the strip $-5.79\le\operatorname{Re}\sigma\le0$ is so thin that it can be treated as a perturbation.
\end{enumerate}
Section~\ref{sec:programs} lists the computations, bounds their rounding errors, and says how all of it was checked. What is assumed is the IEEE standard for floating-point arithmetic and the correct work of the compilers, the interpreters and the libraries that carry out the arithmetic, on arrays and with more digits. In double precision the elementary functions are calculated by the programs themselves, with proved bounds for their errors.

\subsection*{Notation}
The main symbols are $\mathrm{Re}>0$ (Reynolds number), $k\in\mathbb R$ and $n\in\mathbb Z$ (axial and azimuthal wavenumbers), $\alpha=k\,\mathrm{Re}$, $\sigma=s\,\mathrm{Re}=-h_0+i\omega$, $\mathfrak d=5.79$, $\lambda=1+\omega/\alpha$, $x=r^2$, $T=n^2+k^2r^2$, $K^2=n^2+k^2$, $L=(2\alpha)^{1/3}$, $\Lambda_*=\lambda\sqrt\alpha$, $k_*=k^2/\sqrt\alpha$, and the wall slopes $D(\sigma)$ and $D_a(\sigma)$. Some letters are used again with another meaning, which is defined where it is used. The table names the cases that are most easily confused; it is not complete.
\begin{center}
\small
\begin{tabular}{lp{13.2cm}}
\toprule
Symbol & Meaning\\
\midrule
$s$ & eigenvalue ($\sigma=s\,\mathrm{Re}$) in Theorem~\ref{thm:main} and in Sections~\ref{sec:reduction} and~\ref{sec:nonlinear}; scaled frequency $\omega/L^2=\frac12L(\lambda-1)$ in Sections~\ref{sec:scalar} to~\ref{sec:ends}\\
$q$, $p$ & $q=k^2r^2/T$ and $p=1-q$ from Section~\ref{sec:far} on; in Section~\ref{sec:scalar} $q$ is the same, but $p=r\psi'/\psi$; in Proposition~\ref{prop:energy} $q$ is a constant\\
$\kappa$ & $K/L$; in Section~\ref{sec:boxes} $k^2$\\
$M$ & $(K^2+|\omega|)^{1/2}$; in Section~\ref{sec:boxes} a number of eigenfunctions\\
$P$ & pressure in \eqref{eq:momentum}; $P^2=\int|W'|^2/T$ in Section~\ref{sec:energy}; $U-W_1$ in Section~\ref{sec:corematrix} and for Proposition~\ref{prop:damping}; mostly the viscous remainder $U-N$ of Section~\ref{sec:far}\\
$E$ & an energy integral in Sections~\ref{sec:energy} to~\ref{sec:boxes}; the derivative $x\,d/dx=z\,d/dz$ from Section~\ref{sec:far} on\\
$\Lambda$ & a lower bound of the first eigenvalue in Sections~\ref{sec:energy} and~\ref{sec:scalar}; $\Lambda_m$ are the eigenvalues of $-\Delta$ in Section~\ref{sec:boxes}; the weight in the energy inequality on a path from Section~\ref{sec:far} on\\
$\mu$ & a free number in \eqref{eq:criterion}; $-u'/u$ in the proof of Proposition~\ref{prop:Da}; $(j_{1,1}^2+k^2)^{1/2}$ in Lemma~\ref{lem:inverse}; an eigenvalue in Lemma~\ref{lem:march}; a weight on a path in Sections~\ref{sec:far}, \ref{sec:outer} and~\ref{sec:ends}\\
$Q$, $\mathcal Q$ & $\mathcal Q=n^2+k^2\max(\lambda,0)$ from Section~\ref{sec:map} on; in Section~\ref{sec:boxes} $\mathcal Q$ is an operator of finite rank; $Q=T/(L^2r^2)$ in Section~\ref{sec:wall}\\
$\delta$ & a distance in $\lambda$ or in $r^2$ in Sections~\ref{sec:energy} and~\ref{sec:scalar}; mostly the difference of two solutions of a Riccati equation in Sections~\ref{sec:wall} to~\ref{sec:ends}; the rate of decay in Theorem~\ref{thm:nonlinear}\\
\bottomrule
\end{tabular}
\end{center}

\section{Reduction to one wall function}\label{sec:reduction}

\subsection{Setting}
We use the radius of the pipe and the centreline velocity as units, so the base flow is $V(r)\,e_z$ with $V=1-r^2$. A disturbance
$u(r)\,e^{in\theta+ikz+st}$ is scaled with the viscosity: $\sigma=s\,\mathrm{Re}$, $\alpha=k\,\mathrm{Re}$ and $a(r)=\sigma+i\alpha V(r)$. The linearised equations are
\begin{equation}\label{eq:momentum}
  a\,u+\mathrm{Re}\,u_rV'e_z+\nabla P=\Delta u,\qquad \nabla\cdot u=0,\qquad u=0\ \text{ at } r=1 .
\end{equation}
By complex conjugation and the reflection $\theta\to-\theta$ we may take $n\ge 0$ and $k\ge 0$. Let $j_{\nu,m}$ be the $m$-th positive zero of $J_\nu$, and
\begin{equation}\label{eq:rate}
  \mathfrak d=5.79,\qquad\text{slightly more than}\qquad j_{0,1}^2=5.78318\ldots .
\end{equation}
For $k=0$ the flow does no work on $(u_r,u_\theta)$. If these components are not zero, they form an eigenfunction of the Stokes operator in the disc, and $\sigma=-j_{n+1,m}^2$. Otherwise $\sigma u_z=\Delta u_z$ and $\sigma=-j_{n,m}^2$. So for $k=0$ the only eigenvalue with $\operatorname{Re}\sigma\ge-\mathfrak d$ is $\sigma=-j_{0,1}^2$ at $n=0$. It is simple, and its velocity $J_0(j_{0,1}r)\,e_z$ is a slow change of the flow rate.
From here on $k>0$. We have to show that there is no eigenvalue $\sigma$ with $\operatorname{Re}\sigma\ge-\mathfrak d$.

Throughout, $\langle f,g\rangle=\int_0^1 f\bar g\,r\,dr$, $|f|$ is the norm that belongs to it, $T=n^2+k^2r^2$, $K^2=n^2+k^2$, and
\begin{equation}\label{eq:operators}
  \Delta f=f''+\tfrac1r f'-\Bigl(\tfrac{n^2}{r^2}+k^2\Bigr)f,\qquad
  D_1f=\tfrac{T}{r}\Bigl(\tfrac{rf'}{T}\Bigr)'-\tfrac{T}{r^2}f,\qquad
  D_1^*f=\Delta f+\tfrac1r\Bigl(\tfrac{2k^2r^2}{T}f\Bigr)' .
\end{equation}
For $n\ge 1$ let $\mathcal C_n$ be the class of functions $f=r^ng(r^2)$ with $g$ smooth on $[0,1]$. All three operators map $\mathcal C_n$ into itself, and for $f,h\in\mathcal C_n$
\begin{equation}\label{eq:green}
  \langle D_1f,h\rangle-\langle f,D_1^*h\rangle=\Bigl[f'\bar h-f\bar h'-\tfrac{2k^2}{T}f\bar h\Bigr]_{r=1}.
\end{equation}
The following identities are verified by direct computation. The first one is \cite[Lemma~2.1]{CWZ}, and those for $D_1(Vf)$ and $D_1(rP')$ are derived in \cite[Section~2.2]{CWZ}.
\begin{align}
  &\Delta^2=D_1^*D_1,\qquad D_1+D_1^*=2\Delta+\tfrac{4n^2k^2}{T^2},\label{eq:id1}\\
  &D_1(Vf)=VD_1f-4rf'-\tfrac{4n^2}{T}f,\label{eq:id2}\\
  &\Delta P=f\ \Longrightarrow\ D_1(rP')=rf'+\tfrac{2n^2}{T}f .\label{eq:id3}
\end{align}

\subsection{The system}
The next three unknowns and equations are those of Chen, Wei and Zhang \cite[Section~2]{CWZ}. Put
\[
  W=ru_r,\qquad W_1=D_1W,\qquad U=r(\Delta u)_r .
\]
The divergence of \eqref{eq:momentum} gives $\Delta P=4i\alpha W$. The radial component times $r$ reads $aW+rP'=U$. Applying $D_1$ and using \eqref{eq:id2} and \eqref{eq:id3}, the terms with $rW'$ cancel. Taking
the Laplacian of \eqref{eq:momentum} first and then the radial component gives a second equation. Together
\begin{equation}\label{eq:system}
  aU=2\Delta U-D_1^*W_1,\qquad aW_1=D_1U-\frac{4in^2\alpha}{T}W,\qquad W_1=D_1W .
\end{equation}
With $z=k(inu_z-ikru_\theta)$ one finds
\begin{equation}\label{eq:zeta}
  U-W_1=\frac{2n}{T}\,z ,
\end{equation}
so at the wall $W=W'=0$ and $U=W_1$. If $n\ge1$ and $W=U=0$, then $z=0$ and $W'=0$, which are two linear equations for $u_\theta,u_z$ with a determinant proportional to $T>0$, hence $u=0$.

\begin{lemma}\label{lem:harmless}
Let $n\ge1$, $k>0$, $\alpha\in\mathbb R$ and $\operatorname{Re}\sigma\ge0$. If $W,U\in\mathcal C_n$ solve \eqref{eq:system} and $W=U=W_1=0$ at $r=1$, then $W=U=0$.
\end{lemma}
\begin{proof}
The energy identity is that of \cite[Lemma~4.1]{CWZ}. Test the first equation with $U$, the second with $W_1$, add and take real parts. By \eqref{eq:green} the terms $\langle D_1^*W_1,U\rangle$ and
$\langle D_1U,W_1\rangle$ have equal real parts, and $\langle W/T,D_1W\rangle=-\int_0^1\bigl(r|W'|^2/T+|W|^2/r\bigr)dr$ is real, so the term with $\alpha$ drops out:
\[
  \operatorname{Re}\sigma\,\bigl(|U|^2+|W_1|^2\bigr)=-2\int_0^1\Bigl(|U'|^2+\bigl(\tfrac{n^2}{r^2}+k^2\bigr)|U|^2\Bigr)r\,dr .
\]
Hence $U=0$. Then $D_1^*W_1=0$, so $|W_1|^2=\langle W_1,D_1W\rangle=\langle D_1^*W_1,W\rangle=0$. Finally $D_1W=0$ and $W(1)=0$ give $W=0$ by the formula for $\langle W/T,D_1W\rangle$.
\end{proof}

\subsection{The wall function}
The idea to give the solution nonzero values at the wall and to show that its slope $W'(1)$ is not zero is that of \cite[Section~3.3]{CWZ}. There it is carried out for large $\mathrm{Re}$. We use it at every Reynolds number, together with a continuation in $\alpha$.
\begin{lemma}\label{lem:wall}
Let $n\ge1$ and $k>0$. For every $\sigma$ with $\operatorname{Re}\sigma\ge0$ there is exactly one solution of \eqref{eq:system} in $\mathcal C_n$ with $W=0$, $U=W_1=1$ at $r=1$. The function
\[
  D(\sigma)=D(\sigma;n,k,\alpha):=W'(1)
\]
is analytic in $\sigma$ in a neighbourhood of the closed right half-plane and real-analytic in $(k,\alpha)$. If $\sigma$ with $\operatorname{Re}\sigma\ge0$ is an eigenvalue, then $D(\sigma)=0$.
\end{lemma}
\begin{proof}
In the variable $x=r^2$ the recursion for the Taylor coefficients of the three functions $g$ has the factor $4(m+1)(m+1+n)\neq0$ and an invertible leading matrix. So the values of the three functions at $x=0$ determine
the solution, and it extends to $x=1$, because $T$ has no zero on $[0,1]$. Let $\Theta(\sigma)$ be the $3\times3$ matrix that takes these values to $(W,U,W_1)$ at $r=1$. It is entire in $\sigma$, and by
Lemma~\ref{lem:harmless} it is injective for $\operatorname{Re}\sigma\ge0$. This gives existence, uniqueness and analyticity. For an eigenfunction put $w=U(1)=W_1(1)$. If $w=0$, Lemma~\ref{lem:harmless} gives $W=U=0$ and then $u=0$.
So $w\neq0$, the eigenfunction is $w$ times the solution above, and $0=W'(1)=wD(\sigma)$.
\end{proof}
The half-plane enters only through Lemma~\ref{lem:harmless}. For $\operatorname{Re}\sigma<0$ its proof fails, because the identity does not control $W_1$. We say that the \emph{auxiliary problem is solvable at} $\sigma$ if \eqref{eq:system} with $W=U=W_1=0$ at $r=1$ has only the zero solution in $\mathcal C_n$, that is if $\det\Theta(\sigma)\ne0$. By the same proof $D$ is defined and analytic at all these $\sigma$, and an eigenvalue among them is a zero of $D$. In Section~\ref{sec:boxes} we prove for bounded $\alpha$ that the auxiliary problem is solvable at every $\sigma$ with $\operatorname{Re}\sigma\ge-\mathfrak d$. For large $\alpha$ and $K^3\le2\alpha$ we prove it, together with $D(\sigma)\ne0$, for $-\mathfrak d\le\operatorname{Re}\sigma\le0$ and $\omega=\operatorname{Im}\sigma$ between $-1.21\,\alpha$ and $0.49\,\alpha$. For all other $\omega$ Lemma~\ref{lem:limits} excludes eigenvalues in this strip directly, for $K^3\ge2\alpha$ Proposition~\ref{prop:energy}(c) does, and more is not needed. All estimates there have the form $X\le\mathfrak gX+S$ with $\mathfrak g<1$ and a norm $S$ of the boundary values, so $X=0$ if these are zero.

\begin{lemma}\label{lem:large}
Let $n\ge1$ and $k>0$ be fixed. For large $|\sigma|$ with $\operatorname{Re}\sigma\ge-\mathfrak d$ the auxiliary problem is solvable, and $\sqrt\sigma\,D(\sigma)\to1$ as $|\sigma|\to\infty$ in this half-plane, uniformly for $\alpha$ in bounded intervals.
\end{lemma}
\begin{proof}
Let $e=I_n(\sqrt\sigma r)/I_n(\sqrt\sigma)$ and compare the solution with $\widetilde U=\widetilde W_1=e$, $D_1\widetilde W=e$, $\widetilde W(1)=0$. One has $|e|\le C|\sigma|^{-1/4}$, $|e'|\le C|\sigma|^{1/4}$ and $|\widetilde W|\le C|e|$.
The terms with $\sigma e$ cancel in both equations, so the residuals $f_1,f_2$ satisfy $|f_1|+|f_2|\le C|\sigma|^{1/4}$. The errors $w,u,v$ of $W,U,W_1$ vanish at the wall, and $D_1w=v$. For $y=u-v$, by \eqref{eq:id1},
\[
  ay=D_1^*y-\tfrac{4n^2k^2}{T^2}u+\tfrac{4in^2\alpha}{T}w+f_1-f_2,\qquad av=D_1v+D_1y-\tfrac{4in^2\alpha}{T}w+f_2 .
\]
Test the first equation with $y$. In the real part $\operatorname{Re}\langle D_1^*y,y\rangle\le-\tfrac12|\nabla y|^2$ \cite[Lemma~4.2]{CWZ}, which bounds $|\nabla y|$ by $C(|y|+|u|+|w|+|f|)$. In the imaginary part only the first-order term of $D_1^*$ remains, and $|\operatorname{Im}\langle D_1^*y,y\rangle|\le C|\nabla y||y|$. Together they give $|\sigma||y|\le C(|u|+|w|+|f|)$ for large $|\sigma|$, and then the equation itself bounds $|D_1y|$ by the same quantity.
Testing the second with $v$ gives $|\sigma||v|\le C(|v|+|y|+|f|)$, as $|w|\le C|v|$. (A negative real part of $\sigma$ is bounded by $\mathfrak d$ and does no harm.) So $|u|+|v|\le C|\sigma|^{-1}(|f_1|+|f_2|)$ for large $|\sigma|$. With $f=0$ this is the first statement, and here it gives $|v|\le C|\sigma|^{-3/4}$. If $D_1\psi=0$ in $\mathcal C_n$ and $\psi(1)=1$, then \eqref{eq:green} gives
\begin{equation}\label{eq:Dformula}
  D=K^2\,\langle W_1,\psi/T\rangle .
\end{equation}
Hence $|D-K^2\langle e,\psi/T\rangle|\le C|\sigma|^{-3/4}$, while $K^2\langle e,\psi/T\rangle=\sigma^{-1/2}\bigl(1+O(|\sigma|^{-1/2})\bigr)$. All constants depend continuously on $\alpha$.
\end{proof}

\begin{proposition}[Continuation in $\alpha$]\label{prop:continuation}
Fix $n\ge1$, $k>0$ and $\varsigma\in\{0,\mathfrak d\}$. Let $0<\alpha_0<\alpha_1$. For all $\alpha\in[\alpha_0,\alpha_1]$ let the auxiliary problem be solvable at every $\sigma$ with $\operatorname{Re}\sigma\ge-\varsigma$, and let
\begin{equation}\label{eq:nonzero}
  D(-\varsigma+i\omega;n,k,\alpha)\neq0\qquad\text{for all }\omega\in\mathbb R .
\end{equation}
If there is no eigenvalue with $\operatorname{Re}\sigma\ge-\varsigma$ at $\alpha_0$, then there is none for any $\alpha\in[\alpha_0,\alpha_1]$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:large} one radius $R$ excludes zeros of $D$ with $\operatorname{Re}\sigma\ge-\varsigma$ and $|\sigma|\ge R$ for all $\alpha\in[\alpha_0,\alpha_1]$, and by \eqref{eq:nonzero} there are none on the line $\operatorname{Re}\sigma=-\varsigma$. So the number of
zeros to the right of the line is constant in $\alpha$. By Lemma~\ref{lem:wall} and the remark after it each eigenvalue there is a zero. Conversely, each zero belongs to an eigenfunction, as the next paragraph shows. So the number of zeros is $0$ at $\alpha_0$, and it stays $0$.

Let $D(\sigma)=0$. Then \eqref{eq:system} has a solution with $W=W'=0$ and $U=W_1=1$ at the wall. Put $z=T(U-W_1)/(2n)$ and
\[
  u_r=\frac Wr,\qquad u_\theta=\frac{i(nW'+rz)}T,\qquad u_z=\frac{i(krW'-nz/k)}T .
\]
This field is regular at the axis and divergence-free, it vanishes at the wall, and $z=k(inu_z-ikru_\theta)$. So $U=r(\Delta u)_r$ by \eqref{eq:zeta}, which holds for every divergence-free field. Let $P$ be a regular solution of $\Delta P=4i\alpha W$, and let $F$ be the difference of the two sides of \eqref{eq:momentum}. Then $\nabla\cdot F=0$, and by the derivation of \eqref{eq:system}
its two equations say that $D_1(rF_r)=0$ and $r(\Delta F)_r=0$. The regular solutions of the first one are the multiples of $rI_n'(kr)$, so a multiple of $I_n(kr)$ added to $P$ makes $F_r=0$. Now \eqref{eq:zeta} for $F$ in place of $u$ gives $k(inF_z-ikrF_\theta)=0$, and with $\nabla\cdot F=0$ this means $F=0$. So $u$ is an eigenfunction.
\end{proof}

\subsection{Axisymmetric waves}
For $n=0$ the same steps hold in the class $W=xG(x)$, $x=r^2$, $G$ smooth. Now $U=W_1$ by \eqref{eq:zeta}, and \eqref{eq:system} reduces to the scalar problem
\begin{equation}\label{eq:axisymmetric}
  aW_1=D_1W_1,\qquad D_1W=W_1,\qquad W=0,\ W_1=1\ \text{ at } r=1,\qquad D=W'(1),
\end{equation}
while $z$ decouples, and its eigenvalues have $\operatorname{Re}\sigma\le-(j_{1,1}^2+k^2)<-14$. So $z=0$, that is $u_\theta=0$, for every eigenfunction with $\operatorname{Re}\sigma\ge-\mathfrak d$, and $W=0$ then gives $u=0$. The auxiliary problem is solvable at every $\sigma$ with $\operatorname{Re}\sigma\ge-\mathfrak d$: from $aW_1=D_1W_1$, $W_1(1)=0$ and Lemma~\ref{lem:lowest} we get $W_1=0$, and then $W=0$. So Lemma~\ref{lem:wall} and Proposition~\ref{prop:continuation} hold with the same proofs, except at two places. First, a zero of $D$ belongs to an eigenfunction for another reason, as \eqref{eq:zeta} says nothing on $z$. If $D(\sigma)=0$, put
$u_r=W/r$, $u_\theta=0$ and $u_z=iW'/(kr)$. This field is regular, because $W=xG(x)$, it is divergence-free, and it vanishes at the wall. As in the proof of Proposition~\ref{prop:continuation} a multiple of $I_0(kr)$ added to $P$ makes $F_r=0$. Now $F_\theta=0$, and $\nabla\cdot F=0$ gives $F_z=0$.
Second, Lemma~\ref{lem:large} needs another comparison function, because $I_0(\sqrt\sigma r)$ does not vanish on the axis. Put
$e=rI_1(\sqrt\sigma r)/I_1(\sqrt\sigma)$, so that $D_1e=(\sigma-k^2)e$, and $\|f\|^2=\int_0^1|f|^2r^{-1}dr$. Then $v=W_1-e$ vanishes at the wall and satisfies $av=D_1v-(k^2+i\alpha V)e$. In the inner product of this norm $D_1$ is symmetric and negative, so testing with $v$ gives
$|\sigma|\,\|v\|\le C\|e\|\le C'|\sigma|^{-1/4}$ for large $|\sigma|$ in $\operatorname{Re}\sigma\ge-\mathfrak d$. For $n=0$ \eqref{eq:Dformula} reads $D=\int_0^1W_1\psi\,r^{-1}dr$, and
\[
  (\sigma-k^2)\int_0^1e\,\psi\,\frac{dr}r=e'(1)-\psi'(1)=\sqrt\sigma\,\frac{I_0(\sqrt\sigma)}{I_1(\sqrt\sigma)}-\psi'(1)=\sqrt\sigma+O(1) .
\]
Hence $\sqrt\sigma\,D(\sigma)\to1$ here too, uniformly for $\alpha$ in bounded intervals.

The linear stability of axisymmetric waves was proved by Herron \cite{Herron}. We treat $n=0$ together with the other cases, because the same scalar problem is the comparison problem for $n\ge1$.

\section{Small \texorpdfstring{$\alpha$}{alpha}, large wavenumbers, extreme frequencies}\label{sec:energy}

Let $\mathfrak d=5.79$, as in \eqref{eq:rate}. In this section we exclude eigenvalues with $\operatorname{Re}\sigma\ge-\mathfrak d$ and $(n,k)\ne(0,0)$ when $\alpha$ is small or $K$ is large, and bound the frequencies of the others. All integrals are over $0<r<1$ with weight $r\,dr$. For an eigenfunction put
\[
  X^2=\int\frac{|D_1W|^2}{T},\quad Y^2=\int\frac{|W|^2}{T},\quad P^2=\int\frac{|W'|^2}{T},\quad E=\int\Bigl(\frac{|W|^2}{r^2}+\frac{|W'|^2}{T}\Bigr),\quad G^2=\int\frac{|z|^2}{r^2}.
\]
\begin{lemma}\label{lem:identities}
Every eigenfunction satisfies
\begin{align}
  \operatorname{Re}\sigma\,E+X^2&=-2n\operatorname{Re}\int\frac{z\,\overline{D_1W}}{T^2}+2\alpha\operatorname{Re}\Bigl(i\int\frac{rW'\overline W}{T}\Bigr),\label{eq:one}\\
  \operatorname{Re}\sigma\int\frac{|z|^2}{T}+G^2+\int\frac{|z'|^2}{T}+4n^2k^2\int\frac{|z|^2}{T^3}&=-2nk^2\operatorname{Re}\int\frac{z\,\overline{D_1W}}{T^2}+2n\alpha\operatorname{Re}\Bigl(i\int\frac{W\bar z}{T}\Bigr).\label{eq:two}
\end{align}
\end{lemma}
\begin{proof}
For \eqref{eq:one} multiply the second equation of \eqref{eq:system} by $-\overline W/T$ and integrate. The operator $T^{-1}D_1$ is symmetric, $W=W'=0$ at the wall, and the term with $n^2\alpha$ is imaginary. For \eqref{eq:two} take the
kinetic energy identity of \eqref{eq:momentum} times $k^2$ and subtract $k^2$ times \eqref{eq:one}, using $|u|^2=\int\bigl(|W|^2/r^2+(|W'|^2+|z/k|^2)/T\bigr)$ and the same formula for the vorticity with $(W,z/k)$ replaced by $(z/k,-U)$.
\end{proof}

Let $j_\nu$ be the first positive zero of $J_\nu$. For $n\ge1$ and $\nu=(n^2-\frac12)^{1/2}$ let
\begin{equation}\label{eq:lowest}
  \Lambda=\max\Bigl(K^2,\ \frac{n^2(j_n^2+k^2)}{K^2},\ j_n^2+k^2-\frac{2k^2}{n^2},\ j_\nu^2+k^2\Bigr),
\end{equation}
and $\Lambda=j_1^2+k^2$ for $n=0$.
\begin{lemma}\label{lem:lowest}
For $f\in\mathcal C_n$ with $f(1)=0$ we have $\int\bigl(|f|^2/r^2+|f'|^2/T\bigr)\ge\Lambda\int|f|^2/T$. Moreover $\Lambda>13.2$ for $n=1$ and $\Lambda>26$ for $n\ge2$.
\end{lemma}
\begin{proof}
The left side is $-\int D_1f\,\bar f/T$, so the smallest eigenvalue $\mu$ of $-D_1$ is the best constant. The first entry of $\Lambda$ comes from $T/r^2\ge K^2$. The second comes from $T\le K^2$, the first eigenvalue $j_n^2$ of the Bessel operator, and $\int|f|^2\ge n^2\int|f|^2/T$. For the others let $f$ be a real eigenfunction. In the norm without $1/T$ an integration by parts of the term $-(2k^2r/T)f'$ in $D_1f$ gives
\[
  \mu\int f^2=\int\Bigl(f'^2+\Bigl(\frac{n^2}{r^2}+k^2\Bigr)f^2\Bigr)-\int\frac{2k^2n^2}{T^2}f^2 .
\]
The last weight is at most $2k^2/n^2$, and with $\xi=k^2r^2/n^2$ it is $2\xi(1+\xi)^{-2}r^{-2}\le\frac12r^{-2}$. This gives the third and the fourth entry. For $n=1$ the mean of these two is $\frac12(j_1^2+j_\nu^2)>13.2$ for every $k$. For $n\ge2$ the third is at least $j_2^2+\frac12k^2>26$ if $n=2$, and the fourth is larger than $j_{2.9}^2>38$ if $n\ge3$. For $n=0$ the substitution $f=rh$ gives the Bessel operator of order $1$.
\end{proof}

\begin{proposition}\label{prop:energy}
Let $n\ge0$, $k>0$, $K^2=n^2+k^2$ and $\eta=1-\mathfrak d/\Lambda$. So $\eta>0.56$.
\begin{enumerate}
\item[(a)] For $n=0$ there is no eigenvalue with $\operatorname{Re}\sigma\ge-\mathfrak d$ if $0.6496\,\alpha<\eta\,k^3$.
\item[(b)] For $n\ge1$ let $q=\min\bigl(2/n^2,\,0.7699/(nk)\bigr)$. There is no eigenvalue with $\operatorname{Re}\sigma\ge-\mathfrak d$ if some $\mu>0$ satisfies
\begin{equation}\label{eq:criterion}
  \Bigl(\eta-0.6496\,\frac{\alpha}{K^3}-\frac{\mu k^2}{4}\Bigr)\mu\,\eta>\frac14\Bigl(q+\frac{2n\alpha\mu}{K^3}\Bigr)^2\quad\text{and}\quad \eta-0.6496\,\frac{\alpha}{K^3}-\frac{\mu k^2}{4}>0 .
\end{equation}
\item[(c)] There is no eigenvalue with $\operatorname{Re}\sigma\ge-\mathfrak d$ if $K\ge58$ and $\alpha\le K^3/2$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Advection.} Integration by parts gives $-\int V\,D_1W\,\overline W/T=\int V\bigl(|W|^2/r^2+|W'|^2/T\bigr)+\int V'W'\overline W/T$. Only the last term contributes to \eqref{eq:one}, and it is at most $2\alpha PY$ there.
Since $T/r^2=n^2/r^2+k^2\ge K^2$, we have $E\ge K^2Y^2+P^2$, and $E=-\int W\,\overline{D_1W}/T\le XY$. So $P^2\le XY-K^2Y^2$. With $Y=sX/K^2$, $0\le s\le1$,
\[
  PY\le\frac{X^2}{K^3}\,s\sqrt{s-s^2}\le0.3248\,\frac{X^2}{K^3}.
\]
\emph{Coupling.} $\int4n^2|z|^2/T^3\le q^2G^2$, because $4n^2r^2/T^3\le4/n^4$ and $\le16/(27n^2k^2)$. Moreover $r^2/T\le1/K^2$ gives $\int|W||z|/T\le YG/K\le XG/K^3$.

\emph{The term with $\operatorname{Re}\sigma$.} By Lemma~\ref{lem:lowest} $Y^2\le E/\Lambda$, so $E\le XY$ gives $E\le X^2/\Lambda$. Hence the left side of \eqref{eq:one} is at least $\eta X^2$ for $\operatorname{Re}\sigma\ge-\mathfrak d$. In \eqref{eq:two} the lemma for $f=z$ gives $\mathfrak d\int|z|^2/T\le(1-\eta)\bigl(G^2+\int|z'|^2/T\bigr)$.

\emph{Sum.} Add $\mu$ times \eqref{eq:two} to \eqref{eq:one} and use $\mu k^2X\bigl(\int4n^2|z|^2/T^3\bigr)^{1/2}\le\mu k^2\int4n^2|z|^2/T^3+\mu k^2X^2/4$. This leaves
\[
  \Bigl(\eta-0.6496\frac{\alpha}{K^3}-\frac{\mu k^2}{4}\Bigr)X^2+\mu\,\eta\,G^2\le\Bigl(q+\frac{2n\alpha\mu}{K^3}\Bigr)XG ,
\]
and \eqref{eq:criterion} makes this impossible unless $X=G=0$. This proves (b). For $n=0$ the function $z$ decouples, its eigenvalues are at most $-\Lambda$, and (a) is the case without $z$.

\emph{Large $K$.} As $\Lambda\ge K^2$, $\eta\ge0.998$. For $n=0$ use (a). For $n\ge1$ put $m=\mu k^2$ and $\alpha=K^3/2$, so that \eqref{eq:criterion} reads $(\eta-0.3248-m/4)\,\eta\,m>\tfrac14(qk+nm/k)^2$. If $k\le n^2$ take $m=qk^2/n$. The two terms on the right are then equal, and the
condition becomes $(\eta-0.3248-m/4)\,\eta>qn$. Here $m\le0.7699\,k/n^2\le0.77$, so the left side is at least $0.479$, while $qn\le2/n$ is at most $0.4$ for $n\ge5$. For $n\le4$ this case does not occur, because $K\ge58$ gives $k\ge57>n^2$.
If $k>n^2$ take $m=1$. The left side is at least $0.422$. The right side is at most $\tfrac14(1.77/n)^2<0.2$ for $n\ge2$ and at most $\tfrac14(0.7699+0.02)^2<0.2$ for $n=1$. For smaller $\alpha$ the same $\mu$ works.
\end{proof}

So for a bounded range of $\alpha$ only finitely many $n$ and a bounded range of $k$ remain. The next result bounds the frequencies. Write $\omega=\operatorname{Im}\sigma$ and
\[
  \lambda=1+\frac{\omega}{\alpha},\qquad \varphi=\lambda-r^2 .
\]

\begin{proposition}\label{prop:speed}
Let $n\ge1$, let $\Lambda$ be the number \eqref{eq:lowest} or a positive lower bound of it, and put $\Sigma=(2\alpha\Lambda^{-1/2}+\mathfrak d)^{1/2}$. For $\delta>4k^2/(n^2\alpha)$ let
\[
  Z(\delta)=\frac{\frac{2k^2}{n\alpha}\Sigma+2n\Lambda^{-1/2}}{\delta-4k^2/(n^2\alpha)},\qquad
  R(\delta)=\frac{2}{n\alpha}\,Z(\delta)\Bigl(\frac{2Z(\delta)}{n}+\Sigma\Bigr).
\]
$R$ is decreasing. Let $\delta_+$ and $\delta_-$ solve $\delta_+=2/\Lambda+R(\delta_+)$ and $\delta_-=R(\delta_-)$. Every eigenvalue with $\operatorname{Re}\sigma\ge-\mathfrak d$ has $-\delta_-\le\lambda\le1+\delta_+$.
\end{proposition}
\begin{proof}
Put $\zeta^2=\int|z|^2/T$, $w=Y$, and scale the eigenfunction to $E=1$ (if $E=0$ then $W=W_1=0$, so $D_1U=0$ by \eqref{eq:system} and $U(1)=W_1(1)=0$, hence $U=0$, and $z=0$ by \eqref{eq:zeta}). The imaginary parts of the two tests of Lemma~\ref{lem:identities} are
\begin{align}
  \int\varphi\Bigl(\frac{|W|^2}{r^2}+\frac{|W'|^2}{T}\Bigr)-2n^2\int\frac{|W|^2}{T^2}&=\frac{2n}{\alpha}\operatorname{Im}\int\frac{W_1\bar z}{T^2},\label{eq:oneim}\\
  \int\varphi\,\frac{|z|^2}{T}&=-\frac{2nk^2}{\alpha}\operatorname{Im}\int\frac{W_1\bar z}{T^2}+2n\operatorname{Re}\int\frac{W\bar z}{T}.\label{eq:twoim}
\end{align}
In \eqref{eq:oneim} the term $-2n^2$ is what remains of $+2n^2$ from $\int V'W'\overline W/T$ (note $(r^2/T)'=2rn^2/T^2$) and of $-4n^2$ from the last term of \eqref{eq:system}. $\operatorname{Re}\sigma$ does not appear, because $\int W_1\overline W/T=-E$ is real.

\emph{Bounds.} $E\ge\Lambda w^2$ by Lemma~\ref{lem:lowest}. Also $|\int W_1\bar z/T^2|\le X\zeta/n^2$, $|\int W\bar z/T|\le w\zeta$ and
$\int|W|^2/T^2\le w^2/n^2$. From \eqref{eq:one} with $P\le1$: $X^2\le\mathfrak d+\frac2nX\zeta+2\alpha w$, so $X\le\frac{2\zeta}{n}+(2\alpha w+\mathfrak d)^{1/2}\le\frac{2\zeta}n+\Sigma$. This is the only place where $\operatorname{Re}\sigma$ matters.

\emph{Conclusion.} Let $\lambda\ge1+\delta$ or $\lambda\le-\delta$. Then $|\varphi|\ge\delta$ with one sign, and \eqref{eq:twoim} gives $\delta\zeta\le\frac{2k^2}{n\alpha}X+2nw$, hence $\zeta\le Z(\delta)$. Now \eqref{eq:oneim} gives $\delta\le2w^2+\frac{2}{n\alpha}X\zeta\le\frac2\Lambda+R(\delta)$ if $\lambda\ge1+\delta$.
If $\lambda\le-\delta$, the term with $2n^2$ has the helpful sign, and $\delta\le R(\delta)$.
\end{proof}
Here $R$ and $2/\Lambda$ decrease when $\Lambda$ increases, so lower bounds of the zeros may be used.

\begin{lemma}\label{lem:limits}
Let $\alpha\ge10^5$, $n\ge1$ and $0<K\le(2\alpha)^{1/3}$. Every eigenvalue with $\operatorname{Re}\sigma\ge-\mathfrak d$ has $-0.21<\lambda<1.49$.
\end{lemma}
\begin{proof}
As $R$ decreases in $\delta$, it is enough that $R(0.21)<0.21$ and $2/\Lambda+R(0.49)<0.49$. At fixed $n$ and $k$ all terms of $R$ decrease in $\alpha$, so $\alpha=\max(10^5,K^3/2)$ is the worst case.
From $\alpha\ge K^3/2$ and $\Lambda\ge K^2$ we get
\[
  \frac\Sigma\alpha\le\frac2{K^2}\Bigl(1+\frac{\mathfrak d}{K^2}\Bigr)^{1/2},\qquad \frac{2k^2}{n\alpha}\Sigma\le\frac4n\Bigl(1+\frac{\mathfrak d}{K^2}\Bigr)^{1/2},\qquad \frac{4k^2}{n^2\alpha}\le\frac8{n^2K} .
\]
With these three bounds $R$ decreases in $K$, and for $n\le9$ and $K\ge58.47$ the value at $K=58.47$ suffices: $R(0.21)\le0.888\cdot0.21$. For $n\ge10$ use $K\ge n$ in the last two bounds, $\alpha\ge10^5$ in $\Sigma/\alpha$ and in $1/\alpha$, and $\Lambda\ge n^2$. Then everything decreases in $n$, and $n=10$ suffices, with a factor of $20$ to spare.
For $n\le9$ and $K\le58.49$ we bound $R$ by its value at $\alpha=10^5$, and one parameter remains. Interval arithmetic on $32{,}350$ intervals of $k^2$, with the first two entries of \eqref{eq:lowest} and lower bounds of the zeros $j_1,\dots,j_9$, gives $R(0.21)\le0.888\cdot0.21$ and $2/\Lambda+R(0.49)\le0.992\cdot0.49$. The second maximum is at $n=1$, $k=1.80$.
\end{proof}

\section{The scalar problem}\label{sec:scalar}

For $n\ge0$, $k>0$ and $a=\sigma+i\alpha(1-r^2)$ with $\operatorname{Re}\sigma\ge-\mathfrak d$ let $U_a$ and $\psi$ be the solutions, regular at the axis, of
\[
  D_1U_a=a\,U_a,\quad U_a(1)=1,\qquad D_1\psi=0,\quad \psi(1)=1,
\]
and let $D_1W_a=U_a$, $W_a(1)=0$. As in \eqref{eq:Dformula},
\begin{equation}\label{eq:Da}
  D_a:=W_a'(1)=T_1\int_0^1\frac{U_a\,\psi}{T}\,r\,dr,\qquad T_1=T(1)=K^2 .
\end{equation}
The comparison of $D$ with $D_a$ is due to Chen, Wei and Zhang, who also bound $|W_a'(1)|$ from below at high Reynolds numbers, with a constant that is not explicit \cite[Proposition~5.1 and Section~6]{CWZ}. For $n=0$ $D_a$ is $D$ itself, by \eqref{eq:axisymmetric}. By Lemma~\ref{lem:lowest} $U_a$ exists for all these $\sigma$. New here are explicit lower bounds of $|D_a|$ in the strip $-\mathfrak d\le\operatorname{Re}\sigma\le0$, for large $\alpha$ and, if $n=0$, for every $\alpha$ beyond the energy region.

\subsection{Two error bounds for trial functions}
Let $w=r\psi^2/T$.
\begin{lemma}\label{lem:weight}
$\psi^2/T$ does not decrease in $r$, and $\psi^2/T\le r/T_1$.
\end{lemma}
\begin{proof}
Let $n\ge1$, $p=r\psi'/\psi$ and $q=k^2r^2/T\in[0,1)$. Then $rp'=T-p^2+2qp$, $rq'=2q(1-q)$, $p(0)=n$ and $r(\psi^2/T)'=2(p-q)\psi^2/T$. At a point where $p-q=\frac12$ one has
$r(p-q)'=T-\frac14+3q^2-2q\ge1-\frac14-\frac13>0$, so $p-q\ge\frac12$ everywhere. Hence $\psi^2/(rT)$ does not decrease, and at $r=1$ it equals $1/T_1$. For $n=0$, $\psi^2/T$ is proportional to $I_1(kr)^2$, and $I_1(kr)/r$ does not decrease.
\end{proof}

A trial function $\widehat U$ with $\widehat U(1)=1$ (smooth, with the behaviour of the class at $r=0$) gives an approximation $\widetilde D=T_1\int_0^1\widehat U\psi\,r\,dr/T$. Let $\varrho=D_1\widehat U-a\widehat U$.
\begin{lemma}\label{lem:four}
Let $n=0$, $\alpha\in\mathbb R$ and $\operatorname{Re}\sigma\ge-\mathfrak d$. Then $\displaystyle|D_a-\widetilde D|\le0.562\int_0^1|\varrho|\,(1-r)\,dr$.
\end{lemma}
\begin{proof}
For $n=0$ we have $D_1f=f''-f'/r-k^2f$ and $T_1r/T=1/r$. Let $D_1\psi_{\mathfrak d}=-\mathfrak d\,\psi_{\mathfrak d}$, $\psi_{\mathfrak d}(1)=1$, regular at the axis, and $\mu^2=\mathfrak d-k^2$. So $\psi_{\mathfrak d}=rJ_1(\mu r)/J_1(\mu)$ for $\mu^2>0$, with $r^2$ and $rI_1(|\mu|r)/I_1(|\mu|)$ in its place for $\mu=0$ and $\mu^2<0$. It is positive on $(0,1]$, because $\mu\le2.4063<j_{1,1}$.
Put $w_{\mathfrak d}=\psi_{\mathfrak d}^2/r$. Then $e=U_a-\widehat U=\psi_{\mathfrak d}\,g$ satisfies $g(1)=0$ and $(w_{\mathfrak d}g')'=(a+\mathfrak d)w_{\mathfrak d}g-w_{\mathfrak d}\varrho/\psi_{\mathfrak d}$. For $g_\epsilon=(|g|^2+\epsilon^2)^{1/2}$, $\epsilon>0$, we get $(w_{\mathfrak d}g_\epsilon')'\ge\operatorname{Re}(\bar g(w_{\mathfrak d}g')')/g_\epsilon\ge-w_{\mathfrak d}|\varrho|/\psi_{\mathfrak d}$, because $\operatorname{Re}(a+\mathfrak d)\ge0$. Here the flow has dropped out. Integrate from $0$ to $s$, then from $r$ to $1$,
and let $\epsilon\to0$: $|g(r)|\le\int_r^1w_{\mathfrak d}(s)^{-1}\int_0^s(w_{\mathfrak d}|\varrho|/\psi_{\mathfrak d})(t)\,dt\,ds$. Since $D_a-\widetilde D=\int\psi\psi_{\mathfrak d}\,g\,r^{-1}dr$, exchanging the integrals gives
\[
  |D_a-\widetilde D|\le\int_0^1|\varrho(t)|\,\frac{\psi_{\mathfrak d}(t)}t\,\Phi(t)\,dt,\qquad \Phi(t)=\int_t^1\frac1{w_{\mathfrak d}(s)}\int_0^s\frac{\psi\,\psi_{\mathfrak d}}r\,dr\,ds .
\]
The quotient $\psi_{\mathfrak d}/\psi$ does not increase, since $(w(\psi_{\mathfrak d}/\psi)')'=-\mathfrak dw\psi_{\mathfrak d}/\psi\le0$, and it is $1$ at the wall. So $\psi\le\psi_{\mathfrak d}$, and the inner integral is at most $\int_0^sw_{\mathfrak d}=c\,s\,w_{\mathfrak d}(s)$. For $\mu^2>0$ one has $c=\frac12(1-J_0J_2/J_1^2)(\mu s)\le0.501$, because $J_2>0$ on $(0,2.4063]$, and where $J_0<0$ there, we have $J_0>-0.0008$, $J_2<0.433$ and $J_1>0.518$. Also $\psi_{\mathfrak d}(t)/t=J_1(\mu t)/J_1(\mu)\le1.1216$: the quotient is at most $1$ as long as $J_1$ increases up to $\mu$, and for larger $\mu$ we use $\max J_1<0.58187$ and $J_1(\mu)>0.5188$. For $\mu^2\le0$ the function $w_{\mathfrak d}/s^3$ does not decrease, so $c\le\frac14$, and $\psi_{\mathfrak d}(t)/t\le1$.
Hence $(\psi_{\mathfrak d}/t)\,\Phi\le1.1216\cdot0.501\cdot\frac12(1-t^2)\le0.562\,(1-t)$.
\end{proof}

Lemma~\ref{lem:four} has no power of $\alpha$ in it, but it loses a factor $\alpha^{1/3}$ when $\varrho$ is spread over the critical layer. The next bound does not lose anything there.
\begin{lemma}\label{lem:five}
Let $\alpha\ge10^5$, $n\ge0$, $k>0$ and $a=-h_0+i\alpha(\lambda-r^2)$ with $0\le h_0\le\mathfrak d$ and $\lambda\in\mathbb R$. Then
\[
  |D_a-\widetilde D|\le91\,\alpha^{-5/6}\Bigl(T_1\int_0^1\frac{|\varrho|^2}{T}\,r\,dr\Bigr)^{1/2}.
\]
\end{lemma}
\begin{proof}
Write $e=\psi g$ and $f=-\varrho/\psi$, so $(wg')'/w-ag=f$ and $g(1)=0$. Let $|\cdot|$ be the norm with weight $w\,dr$ and scale to $|f|=1$; then $|f|^2=\int|\varrho|^2r\,dr/T$ and $D_a-\widetilde D=T_1\int wg\,dr$. Put $\varphi=\lambda-r^2$, $y=|g|$, $z=|\varphi g|$ and $c=(1+h_0y)^{1/2}$. For $\delta>0$ let $y_i$ be the norm of $g$
over the layer $|\varphi|<\delta$, $\ell$ its length in $r$ and $r_+$ its upper end. Let $\hat\lambda$ be $\lambda$ cut off to $[0,1]$.
\begin{enumerate}
\item The real part of the equation tested with $g$ gives $|g'|^2\le y+h_0y^2=c^2y$. As $w$ does not decrease, $w|g|^2(r)\le2\int_r^1w|g||g'|\le2c\,y^{3/2}$, so $y_i^2\le2c\,\ell y^{3/2}$. The following steps use imaginary parts only, and $h_0$ does not occur in them.
\item The imaginary part tested with $g\,\varphi/\max(|\varphi|,\delta)$ gives $\alpha\delta(y^2-y_i^2)\le y+(2r_+/\delta)|g'|\,y_i$. With step 1,
\begin{equation}\label{eq:yineq}
  y^2\le\frac{y}{\alpha\delta}+\frac{2r_+}{\alpha\delta^2}(2\ell)^{1/2}c^{3/2}y^{5/4}+2\ell c\,y^{3/2}.
\end{equation}
\item Tested with $\varphi g$ it gives $\alpha z^2\le z+2c\,y^{1/2}|rg|$, and $|rg|^2\le\hat\lambda y^2+zy$.
\item By Lemma~\ref{lem:weight} $T_1w\,dr\le r^2dr=\frac12x^{1/2}dx$ with $x=r^2$. Cauchy--Schwarz on the layer and on the rest gives
\[
  T_1^{1/2}\int w|g|\,dr\le\Bigl(\tfrac12\int_{|\varphi|<\delta}x^{1/2}dx\Bigr)^{1/2}y_i+\Bigl(\tfrac12\int_{|\varphi|>\delta}x^{1/2}\varphi^{-2}dx\Bigr)^{1/2}z .
\]
\end{enumerate}
\emph{Case $\hat\lambda\ge\alpha^{-1/2}$.} Take $\delta=(\hat\lambda/\alpha)^{1/3}\le\hat\lambda$. Then $r_+\le(2\hat\lambda)^{1/2}$ and $\ell\le2^{1/2}\delta\hat\lambda^{-1/2}$. With $y=Y\hat\lambda^{-1/3}\alpha^{-2/3}$ and $z=Z/\alpha$ all powers of $\hat\lambda$ and $\alpha$ cancel in \eqref{eq:yineq}:
\[
  Y^2\le Y+4.757\,c^{3/2}Y^{5/4}+2.829\,c\,Y^{3/2},\qquad c^2\le1+\mathfrak d\,\alpha^{-1/2}Y\le1+0.01832\,Y .
\]
Divided by $Y^2$ the right side decreases in $Y$, and at $Y=48.1$ it is below $1$. So $Y\le48.1$ and $c\le1.372$. Step 3 becomes $Z^2\le Z+2c\,(Y^3+ZY^2)^{1/2}$, so $Z\le35.4$. In step 4 the layer contributes at most $43.0\,\alpha^{-5/6}$ and the rest at most $(1+2\alpha^{-1/12})^{1/2}Z\alpha^{-5/6}\le47.1\,\alpha^{-5/6}$. The sum is below $91\,\alpha^{-5/6}$ at $\alpha=10^5$, and the factor falls with $\alpha$.

\emph{Case $\hat\lambda<\alpha^{-1/2}$.} Take $\delta=\alpha^{-1/2}$. Then $r_+,\ell\le(2\alpha^{-1/2})^{1/2}$, and with $y=Y\alpha^{-1/2}$, $z=Z/\alpha$ the same two inequalities result. In step 4 the layer gives at most $(\frac23)^{1/2}2c^{1/2}Y^{3/4}\alpha^{-7/8}$ and the rest at most $3^{1/2}Z\alpha^{-7/8}$, together below $60\,\alpha^{-5/6}$.
If the layer is empty, $\varphi$ has one sign and $y\le1/(\alpha\min|\varphi|)$ directly.
\end{proof}

\subsection{Lower bounds for \texorpdfstring{$\alpha\ge10^5$}{alpha >= 100000}}
Let $L=(2\alpha)^{1/3}$, $s=\omega/L^2$ (so $\lambda=1+2s/L$) and $M^2=K^2+|\omega|$. From here to Section~\ref{sec:ends} $s$ is this number and not the eigenvalue $\sigma/\mathrm{Re}$ of Theorem~\ref{thm:main}.
\begin{proposition}\label{prop:Da}
Let $\alpha\ge10^5$, $n\ge0$, $0<K\le L$, $-\mathfrak d\le\operatorname{Re}\sigma\le0$ and $|\omega|\le1.21\,\alpha$. Then
\[
  M\,|D_a(\sigma)|\ge0.77\quad\text{if }|s|\ge14,\qquad\qquad L\,|D_a(\sigma)|\ge0.1\quad\text{if }n=0\text{ and }|s|\le14 .
\]
\end{proposition}
\begin{proof}[Proof (computer-assisted)]
Let $a=-h_0+i(\omega+\alpha(1-r^2))$ with $0\le h_0\le\mathfrak d$, and as above $p=r\psi'/\psi$ and $q=k^2r^2/T$.

\emph{$|s|\ge14$, the logarithmic derivative.} For $a=-\mathfrak d$ let $U_{\mathfrak d}$ be the solution, which is positive, since by Lemma~\ref{lem:lowest} the first eigenvalue of $-D_1$ is at least $\Lambda>\mathfrak d$. For $\rho_0=p-rU_{\mathfrak d}'/U_{\mathfrak d}$ one finds $r\rho_0'=\mathfrak dr^2+\rho_0^2+(1-rw'/w)\rho_0$, $\rho_0(0)=0$, and $rw'/w\ge2$ by the proof of Lemma~\ref{lem:weight}.
The function $1-\zeta\cot\zeta$, $\zeta=\mathfrak d^{1/2}r$, solves this equation with $2$ in place of $rw'/w$. So $0\le\rho_0\le1-\zeta\cot\zeta\le3.67$, and with $p\ge1$ we get $rU_{\mathfrak d}'/U_{\mathfrak d}\ge-2.67$. For $\theta=rU_a'/U_a$ we have
\begin{equation}\label{eq:thetaODE}
  r\theta'=T+r^2a-\theta^2+2q\theta .
\end{equation}
The real part of $\theta$ satisfies the equation of $rU_{\mathfrak d}'/U_{\mathfrak d}$ with the additional terms $r^2(\mathfrak d-h_0)+(\operatorname{Im}\theta)^2\ge0$ and the same value on the axis. Hence $\operatorname{Re}\theta\ge-2.67$ everywhere. In particular $U_a$ has no zero.

\emph{The layer at the wall.} Put $\epsilon=1/M$, $r=e^{-\epsilon\tau}$, $\hat\alpha=\alpha\epsilon^3$, $\hat p=K^2\epsilon^2$, $\hat h=h_0\epsilon^2$, $\widehat T=T/K^2$ and $U_a=\widehat T^{1/2}u$. Then $u''=(F+\epsilon^2(3q^2-2q))u$ in $\tau$ with
\[
  F=\epsilon^2(T+r^2a)=\hat p\,\widehat T+r^2\Bigl(-\hat h\pm i(1-\hat p)+i\,\frac{\hat\alpha}\epsilon(1-r^2)\Bigr),
\]
where the sign is that of $\omega$. For $|s|\ge14$ and $K\le L$ we have $\hat p\le\frac1{15}$, $\hat\alpha\le\frac12\,14^{-3/2}$, $\epsilon\le14^{-1/2}L^{-1}$ and $\epsilon\le1.25\,\hat\alpha$. Let $m_F=F^{1/2}$ with positive real part, $\mu=-u'/u=\epsilon(\theta-q)$ and $v=(\mu-m_F)/(\mu+m_F)$. In the direction of the wall
\begin{equation}\label{eq:cayley}
  \dot{|v|}\le-2\operatorname{Re}m_F\,|v|+\frac{|F'|}{4|F|}(1+|v|^2)+\frac{\epsilon^2}{2|m_F|}(1+|v|)^2 .
\end{equation}
We start at $\tau_1=0.39/\hat\alpha$. There $\mu$ lies in the half-plane $\operatorname{Re}\mu\ge-c$, $c=3.67\,\epsilon$, by the first step. In it $|v|$ is largest on the boundary line, and with $m_F=A+iB$ its largest value is $\bigl((c^2+B^2)^{1/2}+(A^2+B^2)^{1/2}\bigr)/(A-c)$. The program uses the larger number $\frac{A+c}{A-c}\bigl(t+(1+t^2)^{1/2}\bigr)$ with $t=|B|/(A-c)$.
On $[0,\tau_1]$ we use $(1-r^2)/\epsilon\le2\tau$, $|F|\ge r^2\bigl((1-\hat p-2\hat\alpha\tau)^2+(\hat p-\hat h)_+^2\bigr)^{1/2}$, $|F'|\le2(\hat\alpha+\epsilon(1+\hat h))$ and $2(\operatorname{Re}m_F)^2\ge|F|-r^2\hat h$, and integrate \eqref{eq:cayley} up to the wall. For the largest $\hat\alpha$, $\epsilon$ and $\hat h$ the bound for $|v|$ starts at $2.94$ or less and is $0.006$ at the wall.

For all other parameters we need a bound of the start value. Let $\mu_L=M/L$, so $\hat\alpha=\frac12\mu_L^{-3}$, $\epsilon=1/(\mu_LL)$ and $r\ge\exp(-0.78\,\mu_L^2/L)$ on $[0,\tau_1]$. There $1-\hat p-2\hat\alpha\tau\ge0.22-\hat p$ and $\hat p\le\frac1{15}$, so $|F|\ge0.167\,r^2$. Hence at $\tau_1$
\[
  \frac cA\le12.8\,\frac{\exp(0.78\,\mu_L^2/L)}{\mu_LL}\le0.071,\qquad\frac{|B|}A\le1.001 .
\]
For the first bound note that the quotient falls in $L$, and in $\mu_L$ too, because $\mu_L^2\le0.625\,L$ for $|\omega|\le1.21\,\alpha$. The second one follows from $B^2-A^2=-\operatorname{Re}F\le r^2\hat h$. So $|v|\le2.61$ at $\tau_1$ for all parameters.

\emph{The integral.} Now
\[
  M\,D_a=\int_0^\infty\frac{r^2}{\widehat T^{1/2}}\exp\Bigl(-\int_0^\tau(\mu+\epsilon p)\,d\tau'\Bigr)d\tau,\qquad 0\le\epsilon p-(\hat p\widehat T)^{1/2}\le2\epsilon
\]
(for the last inequality see below). With $m_1^2=\hat p-\hat h\pm i(1-\hat p)$ the main term is $1/(m_1+\hat p^{1/2})$, and on $[0,\tau_1]$ the difference is bounded with $|\mu-m_F|\le2|m_F||v|/(1-|v|)$ (where $|v|<1$; near $\tau_1$ the exponential is small enough), $|m_F-m_1|\le2\tau(\hat\alpha+\epsilon(1+\hat h))/((|m_F|+|m_1|)\cos23^\circ)$, $|\epsilon p-\hat p^{1/2}|\le\hat p^{1/2}\epsilon\tau+2\epsilon$ and $0\le1-r^2\widehat T^{-1/2}\le2\epsilon\tau$.
Where $|m_F|$ stands in an upper bound it is replaced by $(1+\hat h+2\hat\alpha\tau)^{1/2}$. Then at fixed $\tau$ all these bounds grow with $\hat\alpha$, $\epsilon$ and $\hat h$. Let $\tau_1^*$ be the value of $\tau_1$ for the largest $\hat\alpha=\frac12\,14^{-3/2}$. For smaller $\hat\alpha$ the march begins farther inside, with $|v|\le2.61$, and $|v|$ stays below $2.7$ on the way to $\tau_1^*$, because at $|v|=2.7$ the right side of \eqref{eq:cayley} is negative there. Indeed $|F|\ge0.167\,r^2$, and it is at most $-0.57$ if $\mu_L\le4.5$, where $r^2\ge0.58$, $\hat\alpha\le0.0096$ and $\epsilon\le0.0046$, and at most $-0.33$ if $\mu_L\ge4.5$, where $r^2\ge0.377$, $\hat\alpha\le0.0055$ and $\epsilon\le0.0039$. The march for the largest $\hat\alpha$ starts above $2.8$ in every one of the cells of $\hat p$ below. This is tested, and the smallest start value is $2.862$.

The march goes in $4000$ equal steps on $[0,\tau_1^*]$, and in $1500$ for the smaller $\hat\alpha$ below. On a step $|F|$ and $\operatorname{Re}m_F$ are replaced by their lower bounds at its inner end, where these are smallest. For every step a number is found and tested that $|v|$ does not exceed anywhere on the step, and with it the right side of \eqref{eq:cayley} is bounded. The integrals that follow are upper sums over the steps, in which $\operatorname{Re}\mu$ stands with its lower bound, and the difference of two exponentials is at most the larger one times $\min(\delta,2)$, where $\delta$ is a bound for the difference of the exponents.
So on $[0,\tau_1^*]$ the largest values of $\hat\alpha$, $\epsilon$, $\hat h$ are the worst case, and $\hat p\in[0,\frac1{15}]$ is cut into $40$ cells. Three parts are left. The smallest one is the main term beyond $\tau_1^*=40.8\ldots$: as $\operatorname{Re}m_1\ge0.68$, it is at most $e^{-0.68\,\tau_1^*}/0.68<10^{-11}$.

The part inside of $\tau_1$ is $r<r_1$ with $r_1\ge0.614$. Lemma~\ref{lem:five} holds on $[0,R]$ for every $R\le1$ too, with $U_a(R)$ and $\widehat U(R)$ equal, the integrals taken over $[0,R]$ and $\alpha$, $\psi$, $T_1$ unchanged: $g=(U_a-\widehat U)/\psi$ vanishes at $R$, and in the proof every integral over the layer or over the rest is at most the one over $[0,1]$. We use it with $R=r_1$ and $\widehat U=U_a(r_1)\,(1-L(r_1-r))_+^3$, whose residual is at most $(9.9\,L^2+1.78\,M^2)|U_a(r_1)|$.
With $|U_a(r_1)|\le e^{-S}$, $S=\int_0^{\tau_1}\operatorname{Re}\mu\,d\tau$, this part contributes at most
\[
  \frac{M}{Lr_1}\Bigl(\frac{1.84\cdot91}{r_1^{1/2}}\Bigl(9.9+1.78\,\frac{M^2}{L^2}\Bigr)+0.3\Bigr)e^{-S},\qquad \frac ML=(2\hat\alpha)^{-1/3} .
\]
The other part is $\tau_1^*<\tau<\tau_1$. There the integrand is below $\exp(-\int_0^\tau\operatorname{Re}\mu)$. For the largest $\hat\alpha$ the part inside of $\tau_1$ is at most $0.0113$ and the other one is empty. For smaller $\hat\alpha$ the march is repeated on $240$ cells down to $\hat\alpha=\frac1{2000}14^{-3/2}$, and all three parts together are at most $0.0108$. For still smaller $\hat\alpha$ we have $\epsilon<1.2\cdot10^{-5}$, and on the whole march $|F|\ge0.057$ and $\operatorname{Re}m_F\ge0.17$. So the right side of \eqref{eq:cayley} is at most $-0.33\,|v|+0.0019$ while $|v|\le2.94$, and $|v|\le0.006$ except on a length of $40$ next to $\tau_1$. Hence $\operatorname{Re}\mu\ge0.13$ outside of this piece, and even $\operatorname{Re}\mu\ge0.65$ on $[0,\tau_1^*]$, where $\operatorname{Re}m_F\ge0.68$. The part inside of $\tau_1$ contains $e^{-S}$ with $S\ge0.1\,(M/L)^3-3$ and $(M/L)^3>52000$, the other one $\exp(-0.65\,\tau_1^*)<10^{-11}$, and both are below $10^{-4}$. In every cell of $\hat p$ the largest one of these values is taken off. In ball arithmetic $M|D_a|\ge0.7807$.

\emph{Bounds for $p$.} With $S=T^{1/2}$ and $rp'=T-p^2+2qp$ the differences $p-S$ and $v_1=S+2q-p$ satisfy $r(p-S)'=-(p+S-2q)(p-S)+qS$ and $rv_1'=-(2S+2q-v_1)v_1+3qS+4q(1-q)$. Their sources are not negative, and neither are their values at the axis, also for $n=0$. So $T^{1/2}\le r\psi'/\psi\le T^{1/2}+2q$.

\emph{$n=0$, $|s|\le14$.} In $t=L(1-r)$ the equation for $U_a$ with $h_0=0$ has polynomial coefficients in $t$ and in $(s,\kappa,\nu,\varepsilon)$, $\kappa=K/L$, $\nu=n^2/K^2$, $\varepsilon=1/L$, after multiplication by $r^2T/K^2$, and it is regular at $\varepsilon=0$. On each of $350$ boxes, which fill $[-14,14]\times[0,1]$ in $(s,\kappa)$ and
contain all $\nu\in[0,1]$ (here $\nu=0$) and all $\varepsilon\in[0,0.0171]$, a trial function $\widehat U$ is computed that is a polynomial in $t$ and in the parameters for $0\le t\le t_c=11+\max(0,-s)$ ($s$ is the lower end of the box, lowered by $10^{-14}$ for the rounding, and the sum is rounded up to a multiple of $\frac12$, so $t_c\le25.5$), with $\widehat U=1$ at the wall and $\widehat U=\widehat U'=0$ at $t_c$, and $\widehat U=0$ beyond. As $\varepsilon t_c<\frac12$, $\widehat U$ vanishes near the axis. So it belongs to the class; a jump of $\widehat U''$ does no harm.
For $h_0>0$ the residual has the additional term $h_0\widehat U$. The error of $D_a$ is linear in the residual. The residual for $h_0=0$ is bounded by the sum of the absolute values of its Chebyshev coefficients and goes through Lemma~\ref{lem:five}. The term $h_0\widehat U$ goes through Lemma~\ref{lem:four} and costs $L|D_a|$ at most $0.562\,\mathfrak d\,\varepsilon\int|\widehat U|\,t\,dt$. In $\widetilde D$ the weight $H=T_1r\psi/T$ is replaced by $e^{-\kappa t}$. By the bounds for $p$ one has $|H-e^{-\kappa t}|\le e^{-\kappa t}(e^\Theta-1)$ with $\Theta=-\log r+\kappa\varepsilon t^2/(2r)$, which is added to the error.
What remains is $\int_0^{t_c}\widehat Ue^{-\kappa t}dt$. Let $Z$ be a second polynomial in $t$ and in the parameters with $Z(0)=0$ and $Z''-\kappa^2Z=\widehat U+\varrho_Z$ with small $\varrho_Z$. Then
\[
  \int_0^{t_c}\widehat Ue^{-\kappa t}dt=-Z'(0)+e^{-\kappa t_c}\bigl(Z'+\kappa Z\bigr)(t_c)-\int_0^{t_c}\varrho_Ze^{-\kappa t}dt .
\]
From $|Z'(0)|$ at the centre of the box we subtract its largest change over the box, which is the sum of the absolute values of all its other coefficients, and bounds of the same kind for $|Z'+\kappa Z|$ at $t_c$ and for $t_c\sup|\varrho_Z|$. The change over the box is at most $0.556$, the error of the weight together with the terms with $h_0$ at most $0.304$, and that of Lemma~\ref{lem:five} at most $0.302$; all others are below $0.007$. So one box holds for all $\alpha\ge10^5$. A box is accepted if its lower bound is larger than $0.1$; the smallest one is $0.1003$.
\end{proof}

\subsection{Axisymmetric waves}
\begin{proposition}\label{prop:axisymmetric}
For $n=0$ there is no eigenvalue with $\operatorname{Re}\sigma\ge-\mathfrak d$, for any $k>0$ and $\alpha>0$.
\end{proposition}
\begin{proof}[Proof (computer-assisted)]
Let $W$ belong to an eigenvalue $\sigma=\operatorname{Re}\sigma+i\omega$, so that $aW_1=D_1W_1$ and $W=W'=0$ at the wall. Multiply by $-\overline W/T$ and integrate with weight $r\,dr$. The right side is $-\int|W_1|^2/T$, which is real. On the left $-\int W_1\overline W/T=E$, and the integration by parts in the proof of
Proposition~\ref{prop:energy} leaves the term $\operatorname{Re}\int V'W'\overline W/T=-\int_0^1(r^2/T)\,(|W|^2)'dr$, which is $0$, because $r^2/T=1/k^2$ is constant for $n=0$. So the imaginary part is
\[
  \int(\lambda-r^2)\Bigl(\frac{|W|^2}{r^2}+\frac{|W'|^2}{T}\Bigr)=0 ,
\]
and $\lambda-r^2$ changes sign: $0<\lambda<1$. As shown at the end of Section~\ref{sec:reduction}, continuation in $\alpha$ is possible on the line $\operatorname{Re}\sigma=-\mathfrak d$. So it is enough that $D(-\mathfrak d+i\omega)\ne0$ for $0<\lambda<1$ and all $\alpha$ beyond the energy region
of Proposition~\ref{prop:energy}(a). For $\alpha\ge10^5$ and $K\le L$ this is Proposition~\ref{prop:Da}, for $K>L$ it is Proposition~\ref{prop:energy}. For $\alpha\le10^5$ the set is covered by $6023$ boxes in $(\alpha,k^2,\lambda)$. They begin at $\alpha=0$ and $k^2=0$, so arbitrarily long waves are included. On each of them trial functions $\widehat U$ and $\widehat W$ are computed for $U_a$ and $W_a$. They are polynomials in $x=r^2$ and in the three parameters, scaled to $[-1,1]$, of total degree $8$ in the latter, with $\widehat U=0$ at $x=0$, $\widehat U=1$ at $x=1$ and $\widehat W=0$ at both ends. The first two Chebyshev coefficients of each polynomial in $x$ are corrected in ball arithmetic, so that these values are exact. Let $\varrho=D_1\widehat U-a\widehat U$ and $\varrho_W=D_1\widehat W-\widehat U$. Then
\[
  \bigl|D_a-\widehat W'(1)\bigr|\le0.562\int_0^1|\varrho|\,(1-r)\,dr+\frac12\int_0^1|\varrho_W|\,dx .
\]
The first part is Lemma~\ref{lem:four}. For the second let $W^\circ$ be the solution of $D_1W^\circ=\widehat U$ with $W^\circ=0$ at both ends, so that $\widetilde D=W^{\circ\prime}(1)$. For $n=0$ we have $D_1=4x\,d^2/dx^2-k^2$. Multiply $D_1(W^\circ-\widehat W)=-\varrho_W$ by $\psi/(4x)$ and integrate twice by parts: $\widetilde D-\widehat W'(1)=-\frac12\int_0^1\varrho_W\,\psi\,dx/x$. Here $0\le\psi\le x$, because $\psi$ is convex in $x$ and has the values $0$ and $1$ at the ends. The residuals are polynomials in $x$ and the scaled parameters again. Their coefficients are computed in ball arithmetic, and the sum of the absolute values of all coefficients, in the Chebyshev basis for $x$, bounds a residual on the whole box. $\widehat W'(1)$ is a polynomial in the scaled parameters. In every box the modulus of its value at the centre, reduced by the moduli of all other coefficients, is larger than the bound of the error.
\end{proof}

\section{Bounded \texorpdfstring{$\alpha$}{alpha}: a quadratic form and boxes of parameters}\label{sec:boxes}

\begin{proposition}\label{prop:boxes}
Let $n\ge1$, $k>0$ and $0<\alpha\le\alpha_*(n,k)$ with $\alpha_*$ from \eqref{eq:alphastar}. Then the auxiliary problem is solvable at every $\sigma$ with $\operatorname{Re}\sigma\ge-\mathfrak d$. Moreover, Proposition~\ref{prop:energy} excludes every eigenvalue with
$\operatorname{Re}\sigma\ge-\mathfrak d$, or $D(\sigma)\ne0$ for all $\sigma$ with $\operatorname{Re}\sigma=-\mathfrak d$.
\end{proposition}

By Propositions~\ref{prop:energy} and \ref{prop:speed} a bounded set of parameters $(\alpha,k^2,\omega)$ and finitely many $n$ remain: if $D(\sigma)=0$ then $\sigma$ is an eigenvalue, so $D(\sigma)\neq0$ outside of the range of Proposition~\ref{prop:speed}.
Inside of it we cover the parameters by boxes. On each box we compute polynomials that solve \eqref{eq:system} approximately, and we bound the error of $D$ by an explicit constant times their residuals. The constant is the subject of the first subsection.
It replaces Lemma~\ref{lem:harmless}, whose energy identity does not control $W_1$ when $\operatorname{Re}\sigma<0$. The symbols introduced in this section are used only here.

\subsection{A quadratic form for the auxiliary problem}\label{sub:form}
Put $\kappa=k^2$, $b=\alpha(1-r^2)$ and $c=4in^2\alpha$. For $u,v\in\mathcal C_n$ that vanish at $r=1$ let $w\in\mathcal C_n$ be the solution of $D_1w=v$, $w(1)=0$, and
\[
  \mathcal L(u,v)=\Bigl(2\Delta u-D_1^*v-ibu,\ \ D_1u-ibv-\frac cTw\Bigr).
\]
\begin{proposition}\label{prop:auxiliary}
Let $n\ge1$, $k>0$, $0\le\alpha\le\alpha_*(n,k)$ and $\operatorname{Re}\sigma\ge-\mathfrak d$. If $u,v\in\mathcal C_n$ vanish at $r=1$ and $(\sigma-\mathcal L)(u,v)=(f_1,f_2)$, then
\begin{equation}\label{eq:formbound}
  \bigl(|u|^2+|v|^2\bigr)^{1/2}\le5\,\bigl(|f_1|^2+|f_2|^2\bigr)^{1/2}.
\end{equation}
\end{proposition}
With $f_1=f_2=0$ this says that the auxiliary problem is solvable at $\sigma$. The bound does not depend on $\operatorname{Im}\sigma$, for the following reason. Write $x=(u,v)$.

\emph{The principle.} Let $\mathcal P$ be a bounded Hermitian operator with $0<p_-\le\mathcal P\le p_+$, and let $\gamma>\mathfrak d$ be such that
\begin{equation}\label{eq:formN}
  \mathcal N(x):=-\operatorname{Re}\langle\mathcal Lx,\mathcal Px\rangle-\gamma\langle x,\mathcal Px\rangle\ge0\qquad\text{for all }x .
\end{equation}
The real part of $\langle(\sigma-\mathcal L)x,\mathcal Px\rangle=\langle f,\mathcal Px\rangle$ gives $(\gamma-\mathfrak d)\langle x,\mathcal Px\rangle\le\langle f,\mathcal Pf\rangle^{1/2}\langle x,\mathcal Px\rangle^{1/2}$, and therefore $|x|\le(p_+/p_-)^{1/2}(\gamma-\mathfrak d)^{-1}|f|$.
So one operator $\mathcal P$ for each $(n,\alpha,k)$ is enough.

\emph{The nonlocal term.} Let $\mathcal S=-T^{-1}D_1^{-1}$, so that $-\frac cTw=c\,\mathcal Sv$. For $v=\mathcal S^{-1}g$, $w=-Tg$, one has $\langle v,g\rangle=\int_0^1(|w|^2/r^2+|w'|^2/T)\,r\,dr$. Hence $\mathcal S$ is symmetric and positive, and in terms of $g$
\begin{equation}\label{eq:formS}
  \langle\mathcal S^{-1}g,g\rangle=\int_0^1\Bigl(T|\nabla g|^2-\frac{4n^2\kappa}{T}|g|^2\Bigr)r\,dr,\qquad|\nabla g|^2:=|g'|^2+\Bigl(\frac{n^2}{r^2}+\kappa\Bigr)|g|^2 .
\end{equation}
Since $4n^2\kappa r^2/T^3\le\frac{16}{27n^2}$, the last term is at most $\frac{16}{27n^2}\langle\mathcal S^{-1}g,g\rangle$. With $T\ge n^2$ this gives
\begin{equation}\label{eq:formSbound}
  \mathcal S\le\frac{q_n}{n^2}(-\Delta)^{-1},\qquad q_n=1+\frac{16}{27n^2}.
\end{equation}

\emph{The basic form.} Let $0<e<1$ and $\mathcal P_e(u,v)=(u-ev,v-eu)$. From \eqref{eq:green}, from $D_1+D_1^*=2\Delta+4n^2\kappa/T^2$, and because $\langle\mathcal Sv,v\rangle$ is real and $c$ is imaginary,
\begin{multline}\label{eq:formNe}
  \mathcal N_e(x)=(2-e)|\nabla u|^2+e|\nabla v|^2-2e\operatorname{Re}\langle\nabla u,\nabla v\rangle+2en^2\kappa\Bigl(\Bigl|\frac uT\Bigr|^2-\Bigl|\frac vT\Bigr|^2\Bigr)\\
  +e\operatorname{Re}\langle c\,\mathcal Sv,u\rangle-\gamma\langle x,\mathcal P_ex\rangle .
\end{multline}
The off-diagonal part of $\mathcal P_e$ is what gives a damping of $v$. The terms with $b$ have cancelled.

\emph{Large $j_n^2+\kappa$.} As $4n^2\kappa r^2\le T^2$, the negative term is at most $\frac e{2n^2}|\nabla v|^2$. Expand $u$ and $v$ in the eigenfunctions of $-\Delta$ with eigenvalues $\Lambda_m=j_{n,m}^2+\kappa$. By \eqref{eq:formSbound} the term with $\mathcal S$ is at most
$4e\alpha q_n(\sum|u_m|^2/\Lambda_m)^{1/2}(\sum|v_m|^2/\Lambda_m)^{1/2}$. We split this product by $2xy\le\tau x^2+y^2/\tau$ with one $\tau$ for all $m$. Then $\mathcal N_e\ge0$ follows if
\begin{equation}\label{eq:formlarge}
  \bigl((2-e)\Lambda_1-\gamma\bigr)\Bigl(e\Bigl(1-\frac1{2n^2}\Bigr)\Lambda_1-\gamma\Bigr)\ge\Bigl(e(\Lambda_1-\gamma)+\frac{2e\alpha q_n}{\Lambda_1}\Bigr)^2
\end{equation}
with positive factors on the left: with the best $\tau$ for $m=1$ this is the statement for the first mode, and the other modes are larger, because the matrix with the entries $2-e$, $-e$, $e(1-\frac1{2n^2})$ is positive for $(2-e)(1-\frac1{2n^2})\ge e$.
The condition becomes weaker when $n$ or $\Lambda_1$ grows or $\alpha$ falls. For $\alpha\le10^5$ it holds with suitable $e$ and $\gamma$ for all $n\ge12$ and all $k$, with a constant of at most $0.61$ in place of $5$, and for $n\le11$ if $\Lambda_1$ is at least $420$ for $n=1$, $280$ for $n=2$, $260$ for $n=3$, $255$ for $n=4$ and $250$ for $5\le n\le11$, with a constant of at most $2.07$.

\emph{The remaining cells.} There we take $\mathcal P=\mathcal P_e+\mathcal Q$, where $\mathcal Q$ acts on the first $M$ eigenfunctions of $\Delta$ in both components. They do not depend on $k$. $\mathcal Q$ is one fixed matrix on a cell $[\alpha_1,\alpha_2]\times[\kappa_1,\kappa_2]$.
It comes from a Lyapunov equation, solved in floating point, and needs no proof. Let $x=y+z$, with $y$ in the span of these modes and $z$ orthogonal to it. By \eqref{eq:formNe} and \eqref{eq:formSbound}, with $\Lambda=\Lambda_{M+1}$,
\[
  \mathcal N(x)\ge\langle y,Hy\rangle+2\operatorname{Re}\langle z,Xy\rangle+(1-\rho)\bigl(h_u|z_u|^2+h_v|z_v|^2\bigr),
\]
\[
  h_u=(2-e)\Lambda-\gamma,\qquad h_v=e\Lambda-\gamma-\frac{2e\kappa}{n^2},\qquad\rho=\frac{e(\Lambda-\gamma)+2e\alpha q_n/\Lambda}{(h_uh_v)^{1/2}}<1,
\]
where $H$ is a Hermitian matrix of size $2M$, and $X$ collects what $\mathcal L^*\mathcal Q$ and \eqref{eq:formNe} send from the span to its complement. For the modes of $z$ above the first one the bound is larger, because the matrix with the entries $2-e$, $-e$, $e$ is positive. So $\mathcal N\ge0$ if the matrix
\begin{equation}\label{eq:formschur}
  H-\frac{X_u^*X_u}{(1-\rho)h_u}-\frac{X_v^*X_v}{(1-\rho)h_v}
\end{equation}
is positive. For fixed $x$ and $\mathcal P$, $\mathcal N(x)$ is affine in $\alpha$, so the two ends $\alpha_1,\alpha_2$ are enough. In $\kappa$ it is not affine, but
\[
  \mathcal N\ \ge\ \min\bigl(\mathcal N|_{\kappa_1},\mathcal N|_{\kappa_2}\bigr)-\tfrac18(\kappa_2-\kappa_1)^2\sup|\partial_\kappa^2\mathcal N| .
\]
Only three quantities contribute to the second derivative. For $\kappa\ge\kappa_1$ (and with the first entry of each minimum if $\kappa_1=0$)
\begin{gather*}
  \Bigl|\partial_\kappa^2\frac\kappa{T^2}\Bigr|\le\min\Bigl(\frac4{n^6},\frac{0.36}{\kappa_1n^4}\Bigr),\qquad\Bigl|\partial_\kappa^2\frac{r\kappa}T\Bigr|\le\min\Bigl(\frac2{n^4},\frac1{4n\kappa_1^{3/2}}\Bigr),\\
  |\langle\partial_\kappa^2\mathcal S\,v,u\rangle|\le\max\Bigl(2p^2,\frac{2+8/n^2}{(n^2+\kappa_1)^2}\Bigr)\langle\mathcal Sv,v\rangle^{1/2}\langle\mathcal Su,u\rangle^{1/2},\qquad p=\frac{2+16/(27n^2)}{n^2+\kappa_1}.
\end{gather*}
The first two are elementary. For the third let $\mathcal B=\mathcal S^{-1}$, so that $\partial_\kappa^2\mathcal S=2\mathcal S\mathcal B'\mathcal S\mathcal B'\mathcal S-\mathcal S\mathcal B''\mathcal S$. By \eqref{eq:formS}
$\langle\mathcal B'g,g\rangle=\int(r^2|\nabla g|^2+T|g|^2-4n^4|g|^2/T^2)\,r\,dr$ and $\langle\mathcal B''g,g\rangle=\int(2+8n^4/T^3)\,r^2|g|^2\,r\,dr$. With $w=-Tg$, \eqref{eq:formS} gives $\int(T^2/r^2)|g|^2r\,dr=\int(|w|^2/r^2)r\,dr\le\langle\mathcal Bg,g\rangle$, so $r^2\le T/(n^2+\kappa)$ yields $|\langle\mathcal B'g,g\rangle|\le p\,\langle\mathcal Bg,g\rangle$ and
$0\le\langle\mathcal B''g,g\rangle\le(2+8/n^2)(n^2+\kappa)^{-2}\langle\mathcal Bg,g\rangle$. (The lower bound of $\mathcal B'$ needs a look only for $n=1$ and $T^3<2$, where the integrand can be negative.) The two parts of $\partial_\kappa^2\mathcal S$ have opposite signs. 

Let $a_2,d_2,s_2$ be the three bounds, $(f_u,f_v)=\mathcal Qy$ and $|x|_*^2=\sum_m|x_m|^2/\Lambda_m$ at $\kappa_1$. Since $D_1f=\Delta f-\frac{2\kappa r}Tf'$ and $D_1^*f=\Delta f+\frac{2\kappa r}Tf'+\frac{4n^2\kappa}{T^2}f$, moving $D_1$ and $D_1^*$ to $\mathcal Qy$ gives for all $x=y+z$
\begin{multline}\label{eq:formloss}
  |\partial_\kappa^2\mathcal N(x)|\le2en^2a_2|x|^2+2e\alpha q_ns_2|x|_*^2\\
  +|x|\bigl(4n^2a_2|f_v|+2d_2|f_v'|+2d_2|f_u'|\bigr)+4\alpha q_ns_2|x|_*|f_v|_* .
\end{multline}
Each product is split by $2ab\le\tau a^2+b^2/\tau$. On the complement $|z|_*^2\le|z|^2/\Lambda_{M+1}(\kappa_1)$, since the norm $|\cdot|_*$ belongs to $\kappa_1$. So the right side is at most $\langle y,\mathcal Yy\rangle+l|z|^2$ with a matrix $\mathcal Y$ and a number $l$, and there are no mixed terms.
With the factor $\frac18(\kappa_2-\kappa_1)^2$ the matrix is subtracted from $H$ and the number from $h_u$ and $h_v$, before $\rho$ is formed.

\emph{The computation.} In the basis $r^nP_j^{(0,n)}(2r^2-1)$, normalised in $L^2(r\,dr)$, multiplication by $r^2$, the inverse of $\Delta$ at $k=0$ with zero wall values, and $r\partial_r$ applied to this inverse are tridiagonal with closed entries, and the normalised eigenfunction that belongs to $a=j_{n,m}$ has the coefficients $2(-1)^j(2j+n+1)^{1/2}J_{n+2j+1}(a)/(a\,|J_{n+1}(a)|)$.
The zeros $j_{n,m}$ are enclosed by changes of sign. None is left out: as $x^{1/2}J_n(x)$ solves $w''+(1-(n^2-\frac14)x^{-2})w=0$, two zeros are more than $\pi$ apart for $n\ge1$, neighbouring enclosures lie within less than $2\pi$, and $J_n>0$ on $(0,j_{n,1}-3]$ is tested with intervals.
So $1/T$ and $\mathcal S$ require the solution of banded systems only. These systems are infinite. We solve a finite part and regard the result as an approximation in the whole space. Its residual there, with the rows beyond the end, bounds its error in the norm, since $|1/T|\le n^{-2}$ and since a residual $\rho_0$ of the equation for $g=\mathcal Sv$, multiplied by $T$, changes $g$ by at most $|\mathcal S||\rho_0|/n^2$. In this way every matrix, also $X$, carries a proved bound of its error, and \eqref{eq:formschur} is tested by a Cholesky factorisation with the error bound of \cite{Rump}. For $1\le n\le11$ and all $\alpha\le\alpha_*(n,k)$, $1979$ cells with $M\le84$ cover
what \eqref{eq:formlarge} leaves. No cell is open. The largest constant is $4.18$, for $n=1$ and $\alpha$ near $40$; for $n\ge2$ it is at most $1.09$ on the cells. This proves Proposition~\ref{prop:auxiliary}.

\subsection{The error of \texorpdfstring{$D$}{D}}
Let $\sigma=-\mathfrak d+i\omega$, $\beta=\alpha+\omega$ and $a=-\mathfrak d+i(\beta-\alpha r^2)$. Let $\mu^2=j_{1,1}^2+k^2$, where $j_{1,1}^2>14.68$, and
\[
  m=\max_{0\le r\le1}\frac rT,\qquad C_1=\min\Bigl(mK,\frac{K^2}{n^2\mu}\Bigr),\qquad \theta=\min\Bigl(m^2,\frac{K^2}{n^4\mu^2}\Bigr).
\]
\begin{lemma}\label{lem:inverse}
Let $n\ge1$, $k>0$ and $0\le\alpha\le\alpha_*(n,k)$, as in Proposition~\ref{prop:auxiliary}. Let $w,u,v\in\mathcal C_n$ vanish at $r=1$ and satisfy
\begin{equation}\label{eq:residuals}
  v-D_1w=f_0,\qquad au-2\Delta u+D_1^*v=f_1,\qquad av-D_1u+\frac{c}{T}w=f_2 .
\end{equation}
Then $|u|$ and $|v|$ are at most $N=5\bigl(|f_1|^2+(|f_2|+|c|\theta|f_0|)^2\bigr)^{1/2}$, and $|w|\le\frac{C_1}\mu(N+|f_0|)$.
\end{lemma}
\begin{proof}
\emph{$D_1$ is bounded below.} Let $D_1\phi=g$, $\phi(1)=0$ and $E(\phi)=\int_0^1(r|\phi'|^2/T+|\phi|^2/r)\,dr=-\langle g,\phi/T\rangle$. As $r/T\le m$, we have $|\phi/T|\le m\sqrt{E}$, so $\sqrt E\le m|g|$ and $|\phi/T|\le m^2|g|$.
On the other hand $T\le K^2$ and $T\geq n^2$ give $|\nabla\phi|^2\le K^2E\le K^2|g||\phi|/n^2$, and $|\phi|\le|\nabla\phi|/\mu$. Together $|\nabla\phi|\le C_1|g|$ and $|\phi/T|\le\theta|g|$.
Applied to $w$, with $g=v-f_0$, this is the bound for $|w|$.

\emph{The bound for $u$ and $v$.} Let $D_1\phi=f_0$, $\phi(1)=0$. Then $w+\phi$ belongs to $v$ as in the definition of $\mathcal L$, and \eqref{eq:residuals} says $(\sigma-\mathcal L)(u,v)=(f_1,f_2+\frac cT\phi)$. So Proposition~\ref{prop:auxiliary} applies.
\end{proof}
Let $\widetilde W,\widetilde U,\widetilde V\in\mathcal C_n$ have the exact wall values $0,1,1$, and put $\widetilde D=\widetilde W'(1)$. The differences $w,u,v$ between the solution of Lemma~\ref{lem:wall} and these functions satisfy \eqref{eq:residuals}, where
$(f_0,f_1,f_2)$ are computable residuals. If $D_1^*h=0$, $h(1)=1$, then $w'(1)=\langle v-f_0,h\rangle$ by \eqref{eq:green}. Here $h=K^2\psi/T$ with $D_1\psi=0$, $0\le\psi\le1$, and $|h|^2\le K^4\int_0^1T^{-2}r\,dr=K^2/(2n^2)$. So
\begin{equation}\label{eq:direct}
  |D-\widetilde D|\le\frac{K}{\sqrt2\,n}\bigl(|v|+|f_0|\bigr).
\end{equation}
This bound multiplies the residuals by a constant that can be large. A second set of polynomials removes the loss.
\begin{lemma}\label{lem:adjoint}
Let $p_0,p_1,p_2\in\mathcal C_n$ satisfy $p_0(1)=-1$, $p_1(1)=p_2(1)=0$, and put
\[
  g_0=-D_1^*p_0+\frac{\bar c}Tp_2,\qquad g_1=\bar ap_1-2\Delta p_1-D_1^*p_2,\qquad g_2=p_0+D_1p_1+\bar ap_2 .
\]
Then $D-\widetilde D=\sum_j\langle f_j,p_j\rangle-\langle w,g_0\rangle-\langle u,g_1\rangle-\langle v,g_2\rangle$, and therefore
\begin{equation}\label{eq:adjointbound}
  |D-\widetilde D|\le\sum_{j=0}^2|f_j||p_j|+|w||g_0|+|u||g_1|+|v||g_2| ,
\end{equation}
with $|w|,|u|,|v|$ from Lemma~\ref{lem:inverse}.
\end{lemma}
\begin{proof}
Multiply the equations \eqref{eq:residuals} by $\bar p_0,\bar p_1,\bar p_2$ and use \eqref{eq:green} and Green's formula for $\Delta$. As $w=u=v=0$ at the wall, the boundary terms are
$-w'(1)\overline{p_0(1)}-u'(1)\bigl(2\overline{p_1(1)}+\overline{p_2(1)}\bigr)+v'(1)\overline{p_1(1)}=w'(1)=D-\widetilde D$.
\end{proof}
If $p_0,p_1,p_2$ nearly solve the adjoint problem, the constants of Lemma~\ref{lem:inverse}, which grow with $\alpha$ through $|c|\theta$, multiply only products of two small residuals.

\subsection{Boxes}
A box is given by $\alpha=\alpha_0(1+\rho_1\xi_1)$, $\beta=\lambda_0\alpha+\alpha_0\rho_2\xi_2$, $k^2=\kappa_0+\rho_3\xi_3$ with $|\xi_j|\le1$. The cells that have to be covered are products of intervals in $(\alpha,\lambda,k^2)$, where $\beta=\lambda\alpha$. For $\rho_2$ we take $1+\rho_1$ times the half width in $\lambda$. Then $|\beta-\lambda_0\alpha|=|\lambda-\lambda_0|\,\alpha\le\rho_2\alpha_0$, so the box contains its cell. All six functions are $r^n$ times polynomials in $r^2$ and $\xi$, of degree $18$ to $146$ in $r^2$, in $2$ boxes $612$, and of total degree $5$ to $12$ in $\xi$.
Their coefficients come from an ordinary floating-point solution of the equations and need no proof. Only the wall values have to be exact: for each function and each power of $\xi$ the constant coefficient in the Chebyshev basis is corrected in ball arithmetic, so that they are. With $j=1$ or $2$ the functions $r^{-n}T^jf_i$ and $r^{-n}T^jg_i$, formed with the residuals, are polynomials in $(r^2,\xi)$ again. We compute their coefficients in ball arithmetic, that is with a proved radius for
every rounding error, and the sum of the absolute values of all coefficients in the Chebyshev basis bounds such a polynomial on the whole box. Since $T\ge n^2$ and $|r^n|=(2n+2)^{-1/2}$, the norm of the residual is at most $n^{-2j}(2n+2)^{-1/2}$ times this sum. In the same way $|p_i|$ is at most $(2n+2)^{-1/2}$ times the sum for $r^{-n}p_i$. The constants of Lemma~\ref{lem:inverse} are taken at their worst over the box. $\widetilde D$ is a polynomial in $\xi$, and
\[
  |D(-\mathfrak d+i\omega)|\ \ge\ |\widetilde D(0)|-\sum_{\text{other coefficients}}|\cdot|-\bigl(\text{bound of }|D-\widetilde D|\bigr)
\]
on the box. If the right side is positive, $D$ has no zero there. If not, there are two ways to go on. Where the residuals come mostly from the high powers of $r^2$, the degree in $r^2$ is raised by a quarter as long as it is below four times the first one, so it reaches at most about five times the first one. Otherwise the box is halved in the variable that contributes most. The limit $k\to0$ is regular in these variables, so the boxes begin at $k^2=0$, and arbitrarily long waves are included.

\subsection{The cover}
For each $n$ the plan divides the range of $\alpha$ and $k^2$ into regions that join exactly. In every region the range of $\lambda$ is that of Proposition~\ref{prop:speed}, evaluated at its worst over the region in ball arithmetic. In $k^2$ the plan goes up to $K^3=2\cdot10^5$. Beyond that $K>58$, and Proposition~\ref{prop:energy}(c)
excludes eigenvalues for all $\alpha\le10^5$. So $n\le58$. For smaller $K$ the regions reach from the lower end, which is described next, up to $\alpha_*(n,k)$.
The lower end in $\alpha$ belongs to an interval of $k^2$. The interval is cut into $16$ parts, and on each part \eqref{eq:criterion} is proved in ball arithmetic, for all $k^2$ of the part and all $\alpha$ up to some value, with one of the numbers $\mu=2^{j/4}$, $-80\le j\le24$. The smallest of the $16$ values is the end. If it is not below $10^5$, the interval needs no box.
\begin{center}
\small
\begin{tabular}{lllrrr}
\toprule
$n$ & $\alpha$ up to & and for small $k$ up to & Regions & Boxes & $|D|$ at least\\
\midrule
$1$ & $10^5$ & $10^6$ \ ($k\le2$) & $951$ & $42{,}912$ & $1.1\cdot10^{-6}$\\
$2$ & $10^5$ & $10^6$ \ ($k\le2$) & $883$ & $26{,}235$ & $1.2\cdot10^{-6}$\\
$3$ to $8$ & $10^5$ & $3\cdot10^5$ \ ($k\le4$) & $4{,}745$ & $149{,}685$ & $7.7\cdot10^{-8}$\\
$9$ to $20$ & $10^5$ & & $5{,}611$ & $162{,}988$ & $3.5\cdot10^{-7}$\\
$21$ to $42$ & $10^5$ & & $3{,}015$ & $105{,}834$ & $1.7\cdot10^{-8}$\\
\midrule
 & & & $15{,}205$ & $487{,}654$ & \\
\bottomrule
\end{tabular}
\end{center}
No box is open. The last column is the smallest proved lower bound of $|D|$ on a box. It is small only because a box is accepted as soon as its bound is positive. For $n\ge43$ Proposition~\ref{prop:energy} covers everything up to $\alpha=10^5$.
The computation took $66$ hours of processor time. For $n\le3$ the lower bounds of the zeros $j_n$ and $j_\nu$ in \eqref{eq:lowest} are proved in ball arithmetic, by the sign of $J_\nu$, and for larger $n$ we use $j_\nu>\nu+1.8557\,\nu^{1/3}$ \cite{QuWong}.

\subsection{How the computation was checked}
\begin{enumerate}
\item For the quadratic form: $H$ and $\mathcal L^*\mathcal Q$ agree with a second program that solves the equations by collocation. The matrix \eqref{eq:formschur} lies below the true Schur complement, taken on $60$ modes, in every direction, and the loss in $\kappa$ is larger than the true one. The true norm of the inverse was computed
at $180$ points in five test cells with $\alpha\le3000$ and at one point in each of $400$ random cells of the cover, with $\alpha$ up to $10^6$. It is at most $0.24$ of the proved bound of the cell. Errors were planted in $32$ places of the program, and its tests find all of them.
\item A separate program reads the list of proved boxes and tests in exact arithmetic that they fill their region and that the regions join. It fails when one box or one region is removed.
\item At thousands of random parameters $D$ was computed by a second program that shares no code with the first one and solves the equations \eqref{eq:system} by collocation. No value lies below the proved lower bound of its box. No distance from the value $\widetilde D(0)$ at the centre exceeds its proved
bound, the sum over the other coefficients plus the bound of $|D-\widetilde D|$. The largest ratio is $0.93$. This tests the expansion in $\xi$ sharply, but not the bound of $|D-\widetilde D|$: at single points, with polynomials of low degree, the true $|D-\widetilde D|$ is less than a hundredth of it. So a comparison with true values would not notice a small error in the constants of Lemma~\ref{lem:inverse}. These constants and the bounds of $|w|,|u|,|v|$ were compared with values that were computed separately with $40$ digits.
\item Errors were planted in the program on purpose, among them a wrong coefficient in $D_1^*$, a missing rounding term, a wrong sign of $\bar c$, a wrong wall value of $p_0$ and a shift $\mathfrak d$ that is missing or has the wrong sign in one equation. All $17$ were found. The identity of Lemma~\ref{lem:adjoint}, evaluated for random polynomials, finds those in the adjoint part.
\end{enumerate}

\section{Large \texorpdfstring{$\alpha$}{alpha}: the plan}\label{sec:map}

Let $\alpha\ge10^5$ and $n\ge1$. By Proposition~\ref{prop:energy}(c) only $K\le L=(2\alpha)^{1/3}$ matters, and by Lemma~\ref{lem:limits} only $-0.21\le\lambda\le1.49$, for all $\sigma=-h_0+i\omega$ in the strip $0\le h_0\le\mathfrak d$. In the scaled variables this strip is thin: $h_0$ shifts $s$ by at most $\mathfrak d/L^2<0.0017$ and $\Lambda_*$ by at most $0.0184$ in the imaginary direction. So we treat all $h_0$ at once, as a perturbation or as one more parameter of a cell. The position of the critical point relative to the wall is measured by $s=\frac12L(\lambda-1)$. Further let
\[
  \Lambda_*=\lambda\sqrt\alpha,\qquad k_*=k^2/\sqrt\alpha,\qquad \mathcal Q=n^2+k_*\max(\Lambda_*,0)=n^2+k^2\max(\lambda,0) .
\]
The number $\mathcal Q$ is the value of $T$ at the critical point. If it is large, $T$ alone damps a disturbance there. In every region we show that the auxiliary problem is solvable at $\sigma$ and that $D(\sigma)\ne0$, mostly by comparison with $D_a$.

\begin{center}
\small
\begin{tabular}{llll}
\toprule
& Region & Method & Section\\
\midrule
A & $\alpha\le\alpha_*(n,k)$ & boxes & \ref{sec:boxes}\\
B & $|s|\le14$, $\alpha\ge\alpha_*(n,k)$ & trial functions on a ray & \ref{sec:wall}\\
C & $s\ge14$ & comparison with $D_a$ & \ref{sec:outer}\\
D & $\Lambda_*\le-10$ ($n=1$), $\Lambda_*\le-8$ ($n\ge2$) & energy on the real axis & \ref{sec:negative}\\
E & $n\ge13$, $\Lambda_*\le0$; $n\ge12$, $0<\Lambda_*\le24$; & damping by $T$ & \ref{sec:negative}\\
  & $n\le12$, $k_*\ge10$, $\Lambda_*\le\min(0.03k_*,1.5)$ & & \\
F & $n\le12$, $\mathcal Q\le150$, $k_*\le100$, $\Lambda_*\le130$, not in D & core matrix, outward estimate & \ref{sec:core}, \ref{sec:outer}\\
G & $s\le-14$, $n\le12$, $\mathcal Q\le150$, $\Lambda_*\ge126$ & energy on a complex path & \ref{sec:outer}, \ref{sec:ends}\\
H & $s\le-14$, $\Lambda_*>0$, $\mathcal Q\ge150$ ($\Lambda_*\ge24$ if $n\ge12$) & the same, closed core bounds & \ref{sec:outer}, \ref{sec:ends}\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lem:map}
Regions A to H contain every point with $\alpha\ge10^5$, $n\ge1$, $0<K\le L$ and $-0.21\le\lambda\le1.49$.
\end{lemma}
\begin{proof}
A, B and C contain everything with $s\ge-14$. Let $s\le-14$.
\begin{itemize}
\item $n\ge13$: E for $\Lambda_*\le24$. For $\Lambda_*\ge24$ we have $\mathcal Q\ge169$, which is H.
\item $n\le12$ and $\Lambda_*\le-10$ or $\Lambda_*\le-8$, respectively: D. From here on $\Lambda_*$ is larger.
\item $n\le12$ and $\mathcal Q\ge150$: then $\Lambda_*>0$, since $n^2\le144$. This is H, except for $n=12$ and $\Lambda_*\le24$, which is E.
\item $n\le12$, $\mathcal Q\le150$ and $\Lambda_*\ge126$: G.
\item $n\le12$, $\mathcal Q\le150$ and $\Lambda_*\le126$: F if $k_*\le100$. If $k_*>100$, then $\Lambda_*\le(150-n^2)/k_*<1.5<0.03\,k_*$, which is E.\qedhere
\end{itemize}
\end{proof}
Neighbouring regions share at least their border. The propositions for D and E require $\lambda\ge-0.21$, the one for C $\lambda\le1.5$, and Proposition~\ref{prop:Da} $|\omega|\le1.21\,\alpha$, that is $|\lambda-1|\le1.21$. So all of them reach the limits of Lemma~\ref{lem:limits}.

\begin{proof}[Proof of Theorem~\ref{thm:main} from the propositions]
By symmetry $n\ge0$ and $k\ge0$. The case $k=0$ is treated at the beginning of Section~\ref{sec:reduction}, and $n=0$ is Proposition~\ref{prop:axisymmetric}. Let $n\ge1$ and $k>0$. We show that there is no eigenvalue with $\operatorname{Re}\sigma\ge-\mathfrak d$.

\emph{Small $\alpha$.} Take $\mu=2\eta/k^2$ in \eqref{eq:criterion}. For $\alpha\to0$ the left side of the first inequality tends to $\eta^3/k^2$, and the right side to $\frac14q^2\le0.1482/(n^2k^2)$. By Lemma~\ref{lem:lowest} $\eta^3>0.175$. So there is $\alpha_0>0$ without such an eigenvalue for $0<\alpha\le\alpha_0$.

\emph{$\alpha\le\alpha_*(n,k)$.} By Proposition~\ref{prop:boxes} the auxiliary problem is solvable at every $\sigma$ with $\operatorname{Re}\sigma\ge-\mathfrak d$, and $D\ne0$ on the line $\operatorname{Re}\sigma=-\mathfrak d$. (Where Propositions~\ref{prop:energy} and~\ref{prop:speed} exclude eigenvalues, $D\ne0$ holds because a zero of $D$ is an eigenvalue, by the proof of Proposition~\ref{prop:continuation}.) So Proposition~\ref{prop:continuation} with $\varsigma=\mathfrak d$ applies.

\emph{$\alpha\ge\alpha_*(n,k)$ and $-\mathfrak d\le\operatorname{Re}\sigma\le0$.} Now $\alpha\ge10^5$. If $K\ge L$, then $K\ge58$ and $\alpha=\frac12L^3\le\frac12K^3$, and Proposition~\ref{prop:energy}(c) applies. If $K\le L$ and $\lambda$ is outside $[-0.21,1.49]$, Lemma~\ref{lem:limits} applies. In all other cases Lemma~\ref{lem:map}
names a region that contains the point. There the auxiliary problem is solvable at $\sigma$ and $D(\sigma)\ne0$, so $\sigma$ is not an eigenvalue. This is Proposition~\ref{prop:wall} in B, \ref{prop:right} in C, \ref{prop:negative} in D, \ref{prop:damping} in E, \ref{prop:outward} in F, \ref{prop:strip} or \ref{prop:ends}(i), (iii) in G, and \ref{prop:large} or \ref{prop:ends}(ii), (iii) in H.

\emph{$\alpha\ge\alpha_*(n,k)$ and $\operatorname{Re}\sigma\ge0$.} In this half-plane the auxiliary problem is solvable for every $\alpha$ by Lemma~\ref{lem:harmless}. There is no eigenvalue at $\alpha_*(n,k)$, and none on the imaginary axis for larger $\alpha$ by the last step. As a zero of $D$ is an eigenvalue, \eqref{eq:nonzero} holds with $\varsigma=0$, and Proposition~\ref{prop:continuation} applies.
\end{proof}

\section{Large \texorpdfstring{$\alpha$}{alpha}: critical layer near the wall}\label{sec:wall}

Let $n\ge1$ and put
\[
  L=(2\alpha)^{1/3},\quad \varepsilon=\frac1L,\quad r=1-\varepsilon t,\quad \lambda=1+2s\varepsilon,\quad \kappa=\frac KL,\quad \nu=\frac{n^2}{K^2},
\]
\[
  \tau=\frac{T}{K^2}=\nu+(1-\nu)r^2,\qquad
  \varsigma=s+t-\tfrac12\varepsilon t^2 .
\]
Then $\varphi=\lambda-r^2=2\varepsilon\varsigma$, so the critical point is the zero of $\varsigma$. (The $\varsigma$ of Proposition~\ref{prop:continuation} does not occur any more.) This section treats $|s|\le14$, where it lies within a few wall units of the wall or beyond it, and
\begin{equation}\label{eq:alphastar}
  \alpha\ge\alpha_*(n,k)=\begin{cases}10^6,& n\le2,\ k\le2,\\ 3\cdot10^5,& 3\le n\le8,\ k\le4,\\ 10^5&\text{otherwise,}\end{cases}\qquad K\le L .
\end{equation}
For $K>L$ Proposition~\ref{prop:energy}(c) applies.

\begin{proposition}\label{prop:wall}
Let $n\ge1$, $k>0$, $\alpha\ge\alpha_*(n,k)$, $K\le L$, $|s|\le14$ and $-\mathfrak d\le\operatorname{Re}\sigma\le0$. Then the auxiliary problem is solvable at $\sigma$, and $D(\sigma)\ne0$.
\end{proposition}

\subsection{The scaled system on a ray}
With $W=\varepsilon^2w$, $U-W_1=\varepsilon y$, $W_1=v$ and primes for derivatives in $t$, system \eqref{eq:system} at $\sigma=i\omega$ becomes the following. (The case $\operatorname{Re}\sigma<0$ is treated as a perturbation in Section~\ref{sec:strip-wall}.)
\begin{align}
  w''-\varepsilon F_1w'-Qw&=v,\label{eq:wa}\\
  y''-\varepsilon F_2y'-(Q+i\varsigma)y&=\frac{4\varepsilon\nu(1-\nu)}{\tau^2}\,v-\frac{2i\nu}{\tau}\,w,\label{eq:wb}\\
  v''-\varepsilon F_1v'-(Q+i\varsigma)v&=-\varepsilon\bigl(y''-\varepsilon F_1y'-Qy\bigr)+\frac{2i\nu\varepsilon}{\tau}\,w,\label{eq:wc}
\end{align}
\[
  F_1=\frac{\nu-(1-\nu)r^2}{r\tau},\qquad F_2=\frac{\tau+2(1-\nu)r^2}{r\tau},\qquad Q=\frac{\kappa^2\tau}{r^2},
\]
with $w(0)=y(0)=0$, $v(0)=1$, and $L\,D=-w'(0)$. After multiplication by $r^2\tau^2$ all coefficients are polynomials in $t$ and in the parameters $(s,\kappa^2,\nu,\varepsilon)$, and $\varepsilon=0$ is a regular value. So one box of parameters can contain all $\alpha$ beyond some limit.

The solution is analytic in $r$ away from $T=0$, so we may follow it along any path from the wall to the axis. We take the ray $t=\rho e^{-i\vartheta}$, $0\le\rho\le\rho_e$, with $\vartheta$ between $12^\circ$ and $30^\circ$,
and from its end the straight segment in $x=r^2$ to $x=0$. On the ray $-180^\circ<\arg\varsigma<0$. So for $s<0$ the path passes the critical point at a distance of about $|s|\sin\vartheta$ in $t$, and the root of the rotated coefficient $e^{-2i\vartheta}(Q+i\varsigma)$ can be taken with a positive real part. For small $|s|$ the critical point is close to the wall. The splitting in step 2 of Section~\ref{sec:loop} takes care of that.

\subsection{The inviscid core and trial functions}
Beyond the critical layer viscosity is negligible to leading order. There $U=0$, that is $W_1=-gW$ with $g=4n^2/(T\varphi)$, and $W$ is a multiple of the solution $\psi_*$ of
\begin{equation}\label{eq:core}
  (D_1+g)\psi_*=0,\qquad \psi_*\ \text{regular at the axis.}
\end{equation}
The logarithmic derivative of $\psi_*$ on the ray is enclosed in Section~\ref{sec:core} for $K^2\le150$ and in Lemma~\ref{lem:corelarge} for $K^2\ge150$. For a box of parameters we compute polynomials in $\rho$, with coefficients that are polynomials of degree five in the parameters, which satisfy the wall conditions exactly, satisfy
\eqref{eq:wa}--\eqref{eq:wc} on $0\le\rho\le\rho_c$ up to small residuals, and join the core flow at $\rho_c$ in the following sense: at $\rho_c$ the trial values satisfy $P=N=0$ and $W'/W=\psi_*'/\psi_*$ up to small defects, and explicit multiples of $x^2(x-1)$ for $w$ and of $x^2$ for $y$ and $v$, $x=\rho/\rho_c$, are added that remove them. They do not change $w'(0)$, and what they add to the residuals is counted. So $W$, $W'$, $U$ and $W_1$ are continuous. The derivatives of $U$ and $W_1$ may jump by small amounts. These jumps are point sources in \eqref{eq:errors} and are counted with the residuals. The value of $\psi_*'/\psi_*$ at $\rho_c$ enters through $h=w'/w+\kappa$ of the core flow, which is known up to a small radius. We compute one set of trial functions $A$ with $v(0)=1$ and $w'+\kappa w=0$ at $\rho_c$, and a second set $B$ with $v(0)=0$ and $w'+\kappa w=1$ there. The solution is $A+cB$ with $c=hw_A/(1-hw_B)$, where $w_A$, $w_B$ are the values of $w$ at $\rho_c$. The radius of $h$ is carried on to $c$ and to $w'(0)$, and a box is accepted only if $1-hw_B$ stays away from $0$ for all these $h$. Beyond $\rho_c$ the trial functions are the core flow itself.

\subsection{Error equations}
Let $e_W,e_Y,e_1$ be the errors of $W$, $U-W_1$ and $W_1$, and
\[
  e_P=e_Y-g\,e_W,\qquad e_N=e_1+g\,e_W .
\]
These combinations vanish for the core flow. With $a=i\alpha\varphi$, $c=4n^2k^2/T^2$ and residuals $\varrho_W,\varrho_Y,\varrho_1$ one has exactly
\begin{equation}\label{eq:errors}
  (D_1+g)e_W=e_N-\varrho_W,\qquad (D_1^*-a-c)e_P=c\,e_N-D_1^*(g\,e_W)-\varrho_Y,\qquad (D_1-a)e_N=-D_1e_P-\varrho_1 .
\end{equation}
All three errors vanish at the wall, and $L\,D=-\widetilde w'(0)+L\,e_W'(1)$. The term $D_1^*(g\,e_W)$ looks singular of third order at the critical point. The following identity removes two orders.
\begin{lemma}\label{lem:source}
For smooth $W$ and $N=(D_1+g)W$,\qquad $D_1^*(gW)=g\bigl(N+4r(W/\varphi)'\bigr)$, where the prime is $d/dr$.
\end{lemma}
\begin{proof}
$D_1^*f=T^{-1}D_1(Tf)$, so with $W=\varphi X$ the left side is $4n^2T^{-1}D_1X$. On the other hand $(D_1+g)(\varphi X)=\varphi D_1X-4rX'$ by \eqref{eq:id2}. Eliminate $D_1X$.
\end{proof}

\subsection{The loop}\label{sec:loop}
The third equation of \eqref{eq:errors} contains two derivatives of $e_P$. They are avoided with $e_U:=e_N+e_P$, the error of $U$: adding $(D_1-a)e_P$ on both sides gives
\begin{equation}\label{eq:sumerror}
  (D_1-a)\,e_U=-a\,e_P-\varrho_1 .
\end{equation}
Near the wall the pole of $g$ is avoided by the splitting $e_P=-\chi g\,e_W+R$ with a cut-off $\chi$, which is $1$ near the wall and $0$ away from it. The second equation of \eqref{eq:errors} becomes
\begin{equation}\label{eq:Rerror}
  (D_1^*-a-c)R=c\,e_N-D_1^*\bigl((1-\chi)g\,e_W\bigr)-(a+c)\chi g\,e_W-\varrho_Y .
\end{equation}
Suppose $|e_P|+|e_U|\le\mathcal E$ on the path. As $e_N=e_U-e_P$, we have $|e_N|\le\mathcal E$ too. Then the first equation of \eqref{eq:errors} bounds $e_W$ and $e_W'$, \eqref{eq:Rerror} bounds $R$ and so $|e_P|\le\chi|g\,e_W|+|R|$, and \eqref{eq:sumerror} bounds $e_U$. Here only the bound of $e_N$ is used, but the shift in Section~\ref{sec:strip-wall} needs those of $e_P$ and $e_U$ as well. No derivative of $e_P$ or $e_N$ is needed. All this is done by explicit sweeps along the ray.
\begin{enumerate}
\item With $v=(\tau/r)^{-1/2}f$ for the two operators that contain $D_1$, and $v=(\tau r)^{1/2}f$ for the one with $D_1^*$, each of them takes the form $v''-qv$, where $q$ includes an explicit term of order $\varepsilon^2$ from the change of variables. Up to the sign, its Green's function with a zero at the wall is $u_1(t_<)\,u_2(t_>)$. If $\eta=u_2'/u_2$ and $d=u_1u_2$, then $d'=1+2\eta d$ and $u_2(t_>)/u_2(t_<)=\exp\int\eta$. So all bounds follow from an
enclosure of the single function $\eta$: for the two viscous operators from its Riccati equation $\eta'=q-\eta^2$, for the inviscid one it is $\psi_*'/\psi_*$ up to a known term.
\item In \eqref{eq:Rerror} the factor $a\chi g=4in^2\alpha\chi/T$ has no pole. In $c\chi g\,e_W$ and in $e_P$ itself $|e_W/\varsigma|$ is bounded through $e_W(0)=0$.
\item For the term with $1-\chi$ Lemma~\ref{lem:source} is used, with $4r(W/\varphi)'$ expressed by $\mathsf z=re_W-\varsigma e_W'$ (derivative in $t$), which obeys $\mathsf z'=-\varepsilon e_W-\varsigma e_W''$ and is therefore small where $e_W''$ is.
\end{enumerate}
Let $F(\mathcal E)$ be the bound for $|e_P|+|e_U|$ that results from the hypothesis $|e_P|+|e_U|\le\mathcal E$ in this way, all residuals included.
\begin{lemma}\label{lem:fixed}
If $\mathcal E>0$ and $F(\mathcal E)\le0.999\,\mathcal E$ on every cell, then $|e_P|+|e_U|\le\mathcal E$, and so $|e_N|\le\mathcal E$.
\end{lemma}
\begin{proof}
All steps are monotone and homogeneous of degree one in $\mathcal E$ and the residuals together, so $F(M\mathcal E)\le M\,F(\mathcal E)$ for $M\ge1$. Without residuals the same loop shows that \eqref{eq:errors} has only the zero solution, so by the Fredholm alternative the errors exist and are bounded.
Let $M$ be the smallest number with $|e_P|+|e_U|\le M\mathcal E$. If $M>1$, then $|e_P|+|e_U|\le F(M\mathcal E)\le0.999\,M\mathcal E$, a contradiction.
\end{proof}
It follows that $L|D|\ge|\widetilde w'(0)|-|e_w'(0)|$ with a computed bound for the last term. For $s=0$ the critical point sits at the wall and the splitting in step 2 is not defined. But all bounds are uniform in $s\ne0$, and at the end of Section~\ref{sec:strip-wall} we show that they hold for $s=0$ too.

\subsection{The strip}\label{sec:strip-wall}
Let $\sigma=-h_0+i\omega$ with $0\le h_0\le\mathfrak d$. One could replace $s$ by $s+ih_0\varepsilon^2$, but for small $|s|$ the pole of $g$ would then lie on the ray. So we keep the trial functions, $g$ and the path of $h_0=0$ and treat $h_0$ as a source. In \eqref{eq:system} for $U-W_1$ and $U$ only $a$ depends on $h_0$, and $a=i\alpha\varphi-h_0$. Hence \eqref{eq:errors} and \eqref{eq:sumerror} hold with $a=i\alpha\varphi$ and two more terms on the right:
\[
  -h_0(U-W_1)\ \text{ in the equation of }e_P,\qquad -h_0W_1\ \text{ in the equation of }e_U .
\]
In the variables of this section they carry the factor $h_0\varepsilon^2\le0.0017$. The parts of the trial functions join the residuals. For the errors we use $U-W_1=e_P+g\,e_W$ and $|e_1|\le|e_U|+|e_P|+|g\,e_W|$, where $|e_P|+|e_U|\le\mathcal E$ by the hypothesis of the loop and $|g\,e_W|$ is bounded as in step 2, uniformly in $s\ne0$. So all bounds remain monotone and homogeneous, and Lemma~\ref{lem:fixed} holds for every $h_0$ at once. If the wall values are zero, there are no residuals, and $\mathcal E=0$: the auxiliary problem is solvable.
Beyond the ray the damping $c$ in Lemma~\ref{lem:far} falls by the amount given at the end of Section~\ref{sec:far}, a multiple of $h_0\varepsilon^2/|\varsigma|$. The new source $h_0gW$ there is bounded with $2\varepsilon|\varsigma|\le\max(1,\lambda)$ and $\int\nu^2|\tau|^{-3}|r\,dr|\le\frac12(\cos15^\circ)^{-3}$ on the chord.

\emph{The point $s=0$.} Let $W,U,W_1$ solve \eqref{eq:system} for $\sigma=-h_0+i\omega$ with $s=0$ and vanish at the wall. For $s'\ne0$ the same functions solve the system for $\sigma+is'L^2$ with zero wall values and the residuals $is'L^2U$ and $is'L^2W_1$. In the loop at $s'$ these enter like the terms with $h_0$, with the small factor $|s'|$. So the loop, whose bounds are uniform in $s'\ne0$, gives a norm of $(W,U,W_1)$ of at most $C|s'|$ times itself with $C$ independent of $s'$.
Hence the functions vanish: the auxiliary problem is solvable at $s=0$ too. Then $D$ is continuous there, and the lower bound of $|D|$ holds.

\subsection{Beyond the ray}
The sweeps end at $\rho_n=16+\max(0,-s)/2$, where $s$ is the lower end of the box and $\rho_n$ is rounded to a multiple of $0.05$, with $\rho_c\le\rho_b:=\rho_n-6$, and the ray ends at $\rho_e=\rho_n+4$. The cut-off $\zeta$ of Lemma~\ref{lem:far} rises on $[\rho_b,\rho_b+4]$, inside the sweeps. On the rest of the path the errors are bounded by the energy estimate of Section~\ref{sec:far}, which needs only $|e_P|$ and $|e_N+e_P|$ on a piece of the ray of length $4$, the value of $w$ at $\rho_n+4$, and $\mathsf z$. In the other direction the sweeps need the
integral of $|\psi_*N\,r/T|$ beyond $\rho_n$, see \eqref{eq:farintegral}, and, for the viscous operators, the effect of what lies beyond. The latter is found by applying the Green's function to $\widehat\zeta e_P$ and $\widehat\zeta(e_N+e_P)$, where a second cut-off $\widehat\zeta$ falls from $1$ to $0$ on $[\rho_n,\rho_n+4]$: a function with compact support is reproduced by
$u_1(t_<)u_2(t_>)$ for \emph{any} second solution $u_2$, so nothing about the true solution at the end of the ray is needed. For each parameter of a box we take the one whose $\eta$ has the same value there as at the centre of the box. So the distance between the two begins with zero. The program begins with the larger number $0.02+\Delta_q/R$, which can only increase its bounds. Here $\Delta_q\ge0$ is the largest change of $q$ in the box, and $R$ is a lower bound of $-\operatorname{Re}(e^{-i\vartheta}\eta)$ at the centre in the last cell. It is positive: at the centre $\eta$ begins with $-q^{1/2}-q'/(4q)$. At the end of the ray $\operatorname{Im}\varsigma<0<\operatorname{Re}\varsigma$, hence $\operatorname{Re}q>0$ and $\operatorname{Im}q>0$, and $e^{-i\vartheta}q^{1/2}$ has an argument between $-30^\circ$ and $33^\circ$. With $|q|\ge7$ and $|q'|\le1.2$ this gives $R>2$. Between the two cut-offs lies a gap of length $2$, from $\rho_n-2$ to $\rho_n$. The fixed-point test of Lemma~\ref{lem:fixed} is made for the bound on the cells and the three norms beyond the ray together.

\subsection{The core flow for \texorpdfstring{$K^2\ge150$}{K^2 >= 150}}
Here $g$ is a small perturbation. Primes are derivatives in $t$. Let $q_0=\kappa^2\tau/r^2$ and
\[
  y_*=\frac{\psi_*'}{\psi_*}-\frac12\Bigl(\frac{\tau'}\tau+\frac\varepsilon r\Bigr),\qquad y_0=-q_0^{1/2}-\frac{q_0'}{4q_0} .
\]
\begin{lemma}\label{lem:corelarge}
Let $K^2\ge150$, $K\le L$, $|s|\le14$, $\alpha\ge10^5$, $12^\circ\le\vartheta\le30^\circ$, and let the ray have a length $\rho_e$ with $19.9+\frac12\max(0,-s)\le\rho_e\le27$ and an end $x_e=r_e^2$ with $\arg x_e\le30^\circ$ \textup{(}both are so for every box\textup{)}. Then at the end of the ray
\[
  |y_*-y_0|\le\frac{3.2\,\varepsilon^2}\kappa+\min\Bigl(\frac{1.6\,\varepsilon}{\kappa|\varsigma_e||\tau_e|},\ \frac{6.8\,\varepsilon}{\lambda\cos\arg x_e}\Bigl(1+\log\frac\lambda{|\varphi_e|}\Bigr)\Bigr) .
\]
\end{lemma}
\begin{proof}
\emph{Step 0, the chord.} We show $|x_e|^2\le\lambda\operatorname{Re}x_e$. Since $\lambda-x_e=2\varepsilon\varsigma_e$, this says $\operatorname{Re}(\overline{x_e}\varsigma_e)\ge0$. Here $0\le\arg x_e\le30^\circ$ and $\operatorname{Im}\varsigma_e=-\rho_e\sin\vartheta\,(1-\varepsilon\rho_e\cos\vartheta)<0$, so $\operatorname{Re}\varsigma_e\ge\tan30^\circ\,|\operatorname{Im}\varsigma_e|$ is enough, that is
\[
  s+\frac{\rho_e\cos(\vartheta+30^\circ)-\frac12\varepsilon\rho_e^2\cos(2\vartheta+30^\circ)}{\cos30^\circ}\ge0 .
\]
As $\varepsilon\rho_e\le0.47$, the left side increases with $\rho_e$ and falls with $\vartheta$, and with the smallest $\rho_e$ it increases with $s$. At $s=-14$, $\rho_e=26.9$, $\vartheta=30^\circ$ the term with $\varepsilon$ vanishes, and the value is above $1.5$.

On the chord $x=ux_e$, $0\le u\le1$, let $\beta=2E\psi/\psi$ and $e=\beta-T^{1/2}-\frac12q$.

\emph{Step 1, $\psi$.} As in the proof of Lemma~\ref{lem:sector}(iii), $2Ee=-(2T^{1/2}-q+e)e-q(1-\frac74q)$, $e=0$ at the axis. For $q=v/(1+v)$, $v=k^2x/n^2$, we have $\operatorname{Re}(1/q)\ge1$, so $q$ lies in the disc $|q-\frac12|\le\frac12$. On its boundary $|1-\frac74q|\le1$ and $|q(1-\frac74q)|\le\frac34$, hence everywhere in it.
At $|e|=\frac12$ the modulus $|e|$ decreases if $\operatorname{Re}T^{1/2}-\frac12\operatorname{Re}q-\frac14>|q|$, and for this it is enough that
\[
  (1+|v|\cos\chi)^{1/2}-\tfrac32|v|\,(1+2|v|\cos\chi+|v|^2)^{-1/2}-\tfrac14>0,\qquad\chi=\arg x_e ,
\]
since $\operatorname{Re}T^{1/2}\ge(1+|v|\cos\chi)^{1/2}$. This function of $|v|$ is at least $0.2$ for $\chi\le45^\circ$. So $|e|\le\frac12$ on the chord. For $\frac12\le u\le1$ we have $|T|\ge\frac12|T_e|$ and $\arg T\le30^\circ$, so with $l=2\cos15^\circ\,(\frac12|T_e|)^{1/2}-\frac32$ it follows that
$|e|\le\frac3{4l}+\frac12\,2^{-l/2}$ at $u=1$. The ray has a length of at most $27$ and $\varepsilon\le0.0171$, so $|r_e|\ge0.556$ and $\operatorname{Re}x_e\ge0.291$, hence $|T_e|\ge0.291K^2$. This gives an upper bound of $K|e|/|r_e|$ that decreases in $K$, and at $K^2=150$ it is at most $3.1$. In $t$ the function that belongs to $\psi$ in place of $\psi_*$ differs from $y_0$ by exactly $-\varepsilon e/r$. This is the first term.

\emph{Step 2, $\psi_*$ against $\psi$.} With $d/dr$, $\bigl(\frac rT(\psi_*'\psi-\psi_*\psi')\bigr)'=-\frac rTg\,\psi_*\psi$. Integrate along the chord and use $|\psi/\psi_e|\le|r/r_e|^n$ and $|\psi_*/\psi_{*e}|\le F_n^{-1}|r/r_e|^n$ from Lemma~\ref{lem:coresector}:
\[
  \Bigl|\frac{\psi_*'}{\psi_*}-\frac{\psi'}\psi\Bigr|(r_e)\le\frac{2n^2|r_e|}{F_n}\int_0^1\frac{u^n\,|T_e|}{|T|^2\,|\varphi|}\,du .
\]
Since $T=(1-u)n^2+uT_e$ and $\operatorname{Re}T_e>0$, $|T|\ge u|T_e|$ and $|T|\ge n^2$. By step 0, $|\varphi|\ge|\varphi_e|=2\varepsilon|\varsigma_e|$ and $|\varphi|\ge(1-u)\lambda\cos\arg x_e$. The first bound for $|\varphi|$ gives $\frac{2n^2}{(n-1)F_n|T_e||\varphi_e|}$ for $n\ge2$ and $\frac{1+2\log|T_e|}{F_1|T_e||\varphi_e|}$ for $n=1$.
Multiplied by $K|\tau_e||\varphi_e|$ both decrease in $K$. For $K^2=150$, or $K=n$ if $n\ge13$, they are at most $3.1$. The second bound for $|\varphi|$, with $n^2|T_e|/|T|^2\le1/u$, gives the other term.
\end{proof}
For a box of parameters we start at the end of the ray with the value of $y_0$ at the centre of the box and add to the bound of the lemma how far $y_0$ can be from it at another point. On the ray $\operatorname{Re}r^{-2}\ge1$, so $\operatorname{Re}q_0\ge\kappa^2$, and two values of $q_0^{1/2}$ differ by at most the difference of the $q_0$ divided by $2\min\kappa$ \textup{(}the program divides by $1.6\min\kappa$\textup{)}. The second term is $q_0'/(4q_0)=\nu\varepsilon/(2r\tau)$. It changes by at most the half widths of $\nu$ and $\varepsilon$ times the bounds of its derivatives $\varepsilon r/(2\tau^2)$ and $\frac\nu{2r\tau}\bigl(1+\frac{\varepsilon t}r+\frac{2(1-\nu)\varepsilon tr}\tau\bigr)$.

Towards the wall $y_*$ is followed by its equation $y_*'=q_0+\varepsilon^2S_0-\frac{2\varepsilon\nu}{\tau\varsigma}-y_*^2$, where $|S_0|\le\frac34|r|^{-2}$ is explicit. Now let $y_0$ and $\bar q_0$ belong to the centre of the box. Then $y_0'+y_0^2=\bar q_0-w_0$ with $w_0=\frac{\bar q_0''}{4\bar q_0}-\frac5{16}\bigl(\frac{\bar q_0'}{\bar q_0}\bigr)^2$, and $\delta=y_*-y_0$ satisfies
\[
  \delta'=-2y_0\delta-\delta^2+(q_0-\bar q_0+w_0+\varepsilon^2S_0)-\frac{2\varepsilon\nu}{\tau\varsigma} .
\]
On the ray $0\le\arg r\le15^\circ$, because $\arg r$ increases along it and $\arg x_e\le30^\circ$. So the arguments of $e^{-i\vartheta}\bar q_0^{1/2}$ and of $e^{-i\vartheta}\bar q_0'/(4\bar q_0)$ lie in $[-45^\circ,0]$ and in $[-75^\circ,0]$, and $\operatorname{Re}(e^{-i\vartheta}y_0)\le0$. Hence the linear term damps $\delta$ in the direction of the wall.
The other terms are integrated with their bounds, $\delta^2$ with the bound for $\delta$ that is being proved. (The same is not true around $y_*$ itself: if the critical point is close to the wall, $\operatorname{Re}(e^{-i\vartheta}y_*)$ can be positive there.) The integral of the pole term over a cell is $2\varepsilon\nu/(\tau r)$ times the difference of $\log\varsigma$, up to the variation of the factor.
In the first cell, where $\log\varsigma$ may be unbounded, the average over the cell is used, as in Section~\ref{sec:core}. All of this holds for boxes in $(s,\kappa,\nu,\varepsilon)$ down to $\varepsilon=0$ and $\kappa=0$. For the boxes that contain $\kappa=0$ the first term in Lemma~\ref{lem:corelarge} is not bounded, but only points with $K^2\ge150$ count, that is $\varepsilon\le\kappa/12.24$, and there it is at most $0.022\,\kappa$. In these boxes $\kappa\le\kappa_1=10^{-3}$ and $\varepsilon\le\kappa_1/12.24$, so $|y_0|\le1.1\,\kappa_1$ everywhere. Hence the first term and the distance of $y_0$ from its value at the centre of the box are together at most $3.5\,\kappa_1$, and this number is used.

\subsection{The cover}
The parameters are covered in two parts, both including $\varepsilon=0$, that is $\alpha=\infty$. For $K^2\le150$ there are $10{,}500$ initial cells in $(s,k^2,\varepsilon)$ for $n=1,\dots,12$, for $K^2\ge150$ there are $8{,}960$ in $(s,\kappa,\nu,\varepsilon)$. A cell carries one set of trial functions. It is divided into sub-cells for the bounds of the loop,
and sub-cells that fail are divided further or tried with another angle $\vartheta$; if this does not suffice, the cell itself is cut. In the end $10{,}567$ and $8{,}984$ cells remain, none is left open, and they prove $L|D|\ge0.010$ in the first part and $L|D|\ge0.087$ in the second. A cell is accepted as soon as its bound is above $0.01$, so these numbers do not measure how far $D$ is from $0$. The rounding errors are included in these bounds (Section~\ref{sub:rounding}). A separate program, which shares no code with the first, verifies in exact fractions that the cells fill both parts.

\section{Between the critical layer and the axis}\label{sec:far}

Away from the wall and from the critical point two things help. The inviscid core flow is under control in a whole sector of the complex plane, and what viscosity adds to it obeys an energy inequality, also on complex paths.
This section proves both. They finish the wall region of Section~\ref{sec:wall}, and Section~\ref{sec:outer} is built on them.

\subsection{Equations for the viscous remainder}
From here on $E$ is the operator below and $\Lambda$ the eigenvalue of Lemma~\ref{lem:pathenergy}, not the numbers of Section~\ref{sec:energy}.
In this section $\lambda$ may be any complex number, and $a=i\alpha(\lambda-r^2)$ belongs to $\sigma=i\alpha(\lambda-1)$. For $\sigma=-h_0+i\omega$ this is $1+\omega/\alpha+ih_0/\alpha$. Only the subsection on the core flow and the last one use a real $\lambda$, and they say what changes.
Put $x=r^2$, $E=x\,d/dx$, $T=n^2+k^2x$, $q=k^2x/T$, $p=1-q$ and
\[
  \varphi=\lambda-x,\qquad \varkappa=\frac{x}{x-\lambda},\qquad b=xa=i\alpha x\varphi,\qquad G=-xg=\frac{4n^2x}{T(x-\lambda)} .
\]
By \eqref{eq:operators}, for any $f$,
\begin{equation}\label{eq:eform}
  xD_1f=4E^2f-4qEf-Tf,\qquad xD_1^*f=4E^2f+4qEf-Tf+4qp\,f ,
\end{equation}
and $x\cdot4n^2k^2/T^2=4qp$. Let $(W,U,W_1)$ solve \eqref{eq:system} with this $a$. The two combinations
\[
  N=(D_1+g)W=W_1+gW,\qquad P=U-N
\]
vanish for the inviscid core flow \eqref{eq:core}.

\begin{lemma}\label{lem:pairsystem}
With $Z=4r(W/\varphi)'=-8E\bigl(W/(x-\lambda)\bigr)$, where the prime is $d/dr$,
\begin{align}
  4E^2W-4qEW-(T+G)W&=x(U-P),\label{eq:fw}\\
  4E^2U-4qEU-(T+b)U+bP&=0,\label{eq:fu}\\
  4E^2P+4qEP-(T+b)P+4qpP-4qpU&=G(U-P+Z).\label{eq:fp}
\end{align}
\end{lemma}
\begin{proof}
The first line is the definition of $N=U-P$. As $agW=4in^2\alpha W/T$, the second equation of \eqref{eq:system} reads $D_1U=a(W_1+gW)=a(U-P)$, which is \eqref{eq:fu}. By \eqref{eq:id1} the first one is $aU=D_1U+D_1^*U-\frac{4n^2k^2}{T^2}U-D_1^*(N-gW)$.
Insert $D_1U=a(U-P)$ and Lemma~\ref{lem:source}, $D_1^*(gW)=g(N+Z)$. The result is $(D_1^*-a)P=\frac{4n^2k^2}{T^2}U-g(N+Z)$, and $x$ times this is \eqref{eq:fp}.
\end{proof}
The source on the right of \eqref{eq:fp} is of first order in $W/(x-\lambda)$, although $D_1^*(gW)$ seems to be singular of third order at the critical point. All later estimates rest on this.

\subsection{An energy inequality on a path}
Let $\Gamma$ be a path in the complex $x$-plane that starts at the axis $x=0$ and avoids $x=\lambda$ and the zero of $T$. We use $y=\log x$ and the arclength $\ell$ in $y$ as parameter. A dot denotes $d/d\ell$, so $|\dot y|=1$ and $\dot f=\dot y\,Ef$. Put
\[
  \gamma=-\tfrac12\arg b,\qquad d=\arg\dot y+\tfrac12\arg b .
\]
\begin{lemma}\label{lem:pathenergy}
Let $\Gamma$ be continuous and piecewise smooth, let $\arg b$ be chosen continuous along $\Gamma$, and let $\cos d>0$. Let $w>0$ be a constant and $\mu(\ell)>0$ continuous and piecewise smooth. Let $P$ and $U$ be continuous on $\Gamma$ and twice differentiable on its smooth pieces, and let $EP=\dot P/\dot y$ and $EU$ be continuous at the corners too. Let $P$ and $U$ vanish at the end of $\Gamma$, let $\mu|EP||P|$ and $\mu|EU||U|$ tend to $0$ at the axis, and let
\begin{equation}\label{eq:pairsources}
  4E^2P+4qEP-(T+b)P+4qpP-4qpU=f_P,\qquad 4E^2U-4qEU-(T+b)U+bP=f_U .
\end{equation}
Put $\lambda_P=(\log\mu)^{\cdot}+i\dot\gamma-q\dot y$, $\lambda_U=(\log\mu)^{\cdot}+i\dot\gamma+q\dot y$, where $\dot\gamma=-\frac12\operatorname{Im}\bigl((1+\varkappa)\dot y\bigr)$, and
\begin{align*}
  A_P&=|b|\cos d+\operatorname{Re}\bigl(e^{i\gamma}\dot y\,(T-4qp)\bigr)-\frac{|\lambda_P|^2}{\cos d},\qquad
  A_U=|b|\cos d+\operatorname{Re}(e^{i\gamma}\dot y\,T)-\frac{|\lambda_U|^2}{\cos d},\\
  C&=w^{-1/2}\bigl|4qp\,e^{i\gamma}\dot y-w\,\overline{e^{i\gamma}\dot y\,b}\,\bigr| .
\end{align*}
Let $\Lambda(\ell)$ be the smaller eigenvalue of $\begin{pmatrix}A_P&-C/2\\-C/2&A_U\end{pmatrix}$. If $\Lambda>0$, then with $\|f\|^2=\int\mu|f|^2\Lambda^{-1}d\ell$
\begin{equation}\label{eq:pathenergy}
  X:=\Bigl(\int_\Gamma\mu\Lambda\,(|P|^2+w|U|^2)\,d\ell\Bigr)^{1/2}\le\|f_P\|+w^{1/2}\|f_U\| .
\end{equation}
\end{lemma}
\begin{proof}
Multiply the first equation by $-\mu e^{i\gamma}\overline P\,\dot y$, the second by $-w\mu e^{i\gamma}\overline U\,\dot y$, integrate over $\ell$, add and take the real part. As $EP=\dot P/\dot y$, an integration by parts gives
\[
  -\int4E^2P\,\mu e^{i\gamma}\overline P\,\dot y\,d\ell=\int\frac{4\mu e^{i\gamma}}{\dot y}\Bigl(|\dot P|^2+\bigl((\log\mu)^{\cdot}+i\dot\gamma\bigr)\dot P\,\overline P\Bigr)d\ell ,
\]
and the term with $4qEP$ completes the bracket to $\lambda_P$. Corners of $\Gamma$ do no harm, because $EP$ and $\gamma$ are continuous there. (In all uses $P$ and $U$ are analytic functions of $x$, some of them times a cut-off $\zeta$ with a continuous $E\zeta$.)
The numbers $e^{i\gamma}/\dot y$ and $e^{i\gamma}\dot y\,b$ have the phases $-d$ and $d$. So the gradient and the term with $b$ both get the factor $\cos d$, and $4\cos d\,|\dot P|^2+4\operatorname{Re}\bigl(e^{i\gamma}\dot y^{-1}\lambda_P\dot P\overline P\bigr)\ge-|\lambda_P|^2|P|^2/\cos d$.
For $U$ the sign of $q$ is the other one. The two coupling terms are
\[
  \operatorname{Re}\Bigl(U\overline P\,\bigl(4qp\,e^{i\gamma}\dot y-w\,\overline{e^{i\gamma}\dot y\,b}\,\bigr)\Bigr)\ge-C\,|P|\,w^{1/2}|U| .
\]
So the left side is at least $X^2$, and the right side is at most $\int\mu(|f_P||P|+w|f_U||U|)\,d\ell$. Finally $\arg b=\arg x+\arg\varphi+\text{const}$ gives $\dot\gamma$.
\end{proof}
We use $|4qp|$ as an upper bound of $\operatorname{Re}(e^{i\gamma}\dot y\,4qp)$, except in Proposition~\ref{prop:large}, where the phase counts.
The weight $w$ may also be a positive, bounded, continuous and piecewise smooth function of $\ell$. The boundary term $\mu w|EU||U|$ at the axis then tends to $0$ as before, $(\log w)^{\cdot}$ is added to $\lambda_U$, and $\|w^{1/2}f_U\|$ takes the place of $w^{1/2}\|f_U\|$. Nothing else in the proof changes.

Three features matter. The phase of the multiplier depends on the position only, not on the direction of the path. The critical point enters only through $\varkappa$ and $|b|$. And the parts of the coupling have nearly the same phase on a straight line through $x=0$: with $\arg\dot y=0$ they differ
by $\arg\bigl(q(1-q)\bigr)$, so $4qp$ helps against $w|b|$.

\subsection{The core flow in a sector}
Let $\psi$ be as in Section~\ref{sec:scalar} and $\beta=2E\psi/\psi$. On the real axis $\beta-q\ge\frac12$ by the proof of Lemma~\ref{lem:weight}. Now let $x=\rho e^{i\chi}$ with $\rho>0$.
\begin{lemma}\label{lem:sector}
\textup{(i)} For $|\chi|\le60^\circ$: $\operatorname{Re}\beta(x)\ge n+\cos\chi\,(\beta(\rho)-n)$, and $\beta(\rho)\ge T(\rho)^{1/2}$.\\
\textup{(ii)} For $|\chi|\le30^\circ$: $\operatorname{Re}(\beta-2q)\ge0$ and $\operatorname{Re}(\beta-q)\ge\frac12$.\\
\textup{(iii)} For $|\chi|\le30^\circ$: $|\beta(x)|\le\bigl(T(\rho)^{1/2}+\frac12q(\rho)+0.1\bigr)/\cos\frac\chi2$.
\end{lemma}
\begin{proof}
(i) $\psi$ is a multiple of $rI_n'(kr)$, so $\psi=\mathrm{const}\cdot x^{n/2}\prod_j(1+x/p_j)$ with $p_j>0$, and $\beta=n+\sum_j2x/(p_j+x)$. For each term
\[
  \operatorname{Re}\frac{x}{p+x}-\cos\chi\,\frac{\rho}{p+\rho}=\frac{\rho^2(1-\cos\chi)\bigl(p\,(1+2\cos\chi)+\rho\bigr)}{|p+x|^2(p+\rho)}\ge0 .
\]
On the real axis $2E\beta=T-\beta^2+2q\beta$ and $2ET^{1/2}=qT^{1/2}$. Where $\beta=T^{1/2}$, $\beta$ grows faster, and both are equal at $0$.

(ii) Let $V=k^2\rho/n^2$, $u=(1+V)^{1/2}$ and $c=\cos\chi$. By (i) $\operatorname{Re}\beta\ge n(1+c(u-1))$, and
$\operatorname{Re}q=(cV+V^2)/(1+2cV+V^2)$. For $V\le1$ this is at most $V/(1+V)\le\frac12$, so $2\operatorname{Re}q\le1\le\operatorname{Re}\beta$. For $V\ge1$ it falls with $c$, so $c=\frac12\sqrt3$ and $n=1$ are the worst case.
With $\upsilon=u-1$ the claim is $1+0.866\upsilon-\upsilon^2+0.964\upsilon^3+2.464\upsilon^4+0.866\upsilon^5>0$, which is true for $\upsilon\ge0$. Then $\operatorname{Re}(\beta-q)\ge\frac12\operatorname{Re}\beta\ge\frac12$.

(iii) As $|p+x|\ge(p+\rho)\cos\frac\chi2$, $|\beta(x)|\le\beta(\rho)/\cos\frac\chi2$. On the real axis $e=\beta-T^{1/2}-\frac12q$ satisfies $2Ee=-(2T^{1/2}-q+e)e-q+\frac74q^2$ and $e(0)=0$, and $T^{1/2}=n(1-q)^{-1/2}$.
At $e=0.1$ the right side is negative, at $e=-0.075$ it is at least $0.075\cdot1.925-\frac17>0$. So $|e|\le0.1$.
\end{proof}

Let $\psi_*=\psi h$ be the core flow \eqref{eq:core} with $h(0)=1$. For $k=0$ the equation is hypergeometric, and Gauss' formula gives the value of $h$ at $x=\lambda$,
\begin{equation}\label{eq:Fn}
  F_n=\frac{n!}{\Gamma(a_++1)\,\Gamma(a_-+1)},\qquad a_\pm=\tfrac n2\pm\bigl(\tfrac{n^2}4+1\bigr)^{1/2}.
\end{equation}
$F_1=0.2967$, $F_2=0.4339$, $F_3=0.5183$, and $F_n$ increases with $n$, as is shown at the end of the next proof.
\begin{lemma}\label{lem:coresector}
Let $\lambda>0$, $n\ge1$, $k\ge0$ and $x=\rho e^{i\chi}$ with $|\chi|\le60^\circ$, $\rho<\lambda$. Then $h(x)\ne0$,
\[
  \Bigl|\frac{h'(x)}{h(x)}\Bigr|\le\frac1{(n+1)(\lambda-\rho)},\qquad F_n\le|h(x)|,\qquad \Bigl|\frac{h(x_1)}{h(x)}\Bigr|\le\frac1{F_n}
\]
for $x_1$ on the same ray with $|x_1|<|x|$. Here $h'=dh/dx$. By continuity $|h(\lambda)|\ge F_n$.
\end{lemma}
\begin{proof}
\emph{Step 1.} \eqref{eq:core} gives $(x\psi^2h'/T)'=-n^2\psi^2h/(T^2\varphi)$, so $\mathfrak r=-h'/h$ satisfies along the ray, where $E=d/d\log\rho$,
\[
  E\mathfrak r=\frac{1-q}\varphi-(1+\beta-q)\,\mathfrak r+x\,\mathfrak r^2 .
\]
Let $\mathfrak r_0(\rho)$ be the solution for $k=0$ on the real axis, $E\mathfrak r_0=(\lambda-\rho)^{-1}-(1+n)\mathfrak r_0+\rho\,\mathfrak r_0^2$. The function $((n+1)(\lambda-\rho))^{-1}$ has the same value at $\rho=0$ and is an upper solution, the defect being
$\frac{\rho}{(\lambda-\rho)^2}\bigl(\frac1{n+1}-\frac1{(n+1)^2}\bigr)\ge0$. So $0\le\mathfrak r_0\le((n+1)(\lambda-\rho))^{-1}$.

\emph{Step 2.} $\operatorname{Re}\beta-n\ge|1-q|-\operatorname{Re}(1-q)$. With $V$ and $c$ as above the right side is at most $V^2\sin^2\chi/(2(1+cV)^3)$, and by Lemma~\ref{lem:sector}(i) the left side is at least $cV/(1+(1+V)^{1/2})$. It is enough that
$2c(1+cV)^3\ge V\sin^2\chi\,(1+(1+V)^{1/2})$, which is worst at $c=\frac12$ and follows there from $(1+\frac V2)^3\ge\frac34V(2+\frac V2)$.

\emph{Step 3.} Let $\delta=\mathfrak r_0-|\mathfrak r|$. As $|\varphi|\ge\lambda-\rho$ and $|1-q|\le1$,
\[
  E\delta+\bigl(\operatorname{Re}(1+\beta-q)-\rho(\mathfrak r_0+|\mathfrak r|)\bigr)\delta\ge\frac{1-|1-q|}{\lambda-\rho}+\bigl(\operatorname{Re}(\beta-q)-n\bigr)\mathfrak r_0 .
\]
If $\operatorname{Re}(\beta-q)\ge n$, the right side is not negative. If not, use $\mathfrak r_0\le(\lambda-\rho)^{-1}$: it is at least $(\operatorname{Re}\beta-n+\operatorname{Re}(1-q)-|1-q|)/(\lambda-\rho)\ge0$ by step 2. At the axis $\delta\to0$ and the bracket tends to $n+1$. Hence $\delta\ge0$, so
$|\mathfrak r|\le\mathfrak r_0$. In particular $\mathfrak r$ stays finite and $h$ has no zero.

\emph{Step 4.} $|\log(h(x_1)/h(x))|\le\int_0^\lambda\mathfrak r_0\,d\rho=-\log F_n$. A larger $n$ lowers the right side of the equation for $\mathfrak r_0$, because $\mathfrak r_0\ge0$, and also the value $1/((n+1)\lambda)$ at $\rho=0$. So $\mathfrak r_0$ decreases with $n$, and $F_n$ increases.
\end{proof}
For $\lambda>1$ the lemma holds on the pipe $0<x\le1$ itself. It also holds, with the same bounds, if $\varphi=\lambda'-x$ with a complex $\lambda'$ of real part $\lambda$ stands in \eqref{eq:core}: the proof uses $\varphi$ only through $|\varphi|\ge\lambda-\rho$, and $|\lambda'-x|\ge|\lambda'|-\rho\ge\lambda-\rho$.

\subsection{The core flow with a source}
Let the end $x_e$ of a path be given and let $W$ be regular at the axis with $(D_1+g)W=N$. We scale as in Section~\ref{sec:wall}, $r=1-\varepsilon t$ and $W=\varepsilon^2w$. Reduction of order gives
\begin{equation}\label{eq:kernel}
  w(t)=\frac{\psi_*(t)}{\psi_*(t_e)}\,w(t_e)-\int\Bigl(\int\frac{\psi_*(t)\,\psi_*(t')}{\psi_*(t'')^2}\,\frac{T''r'}{T'r''}\,dt''\Bigr)N(t')\,dt' ,
\end{equation}
where the inner integral runs over the part of the path between $t_e$ and the points $t$, $t'$, whichever is nearer to $t_e$, and $T'=T(t')$ and so on. For $\psi_*$ itself
\begin{equation}\label{eq:zpsi}
  4r\Bigl(\frac{\psi_*}\varphi\Bigr)'=\frac{4\psi_*}\varphi\Bigl(\beta+2x\Bigl(\frac1\varphi-\mathfrak r\Bigr)\Bigr) .
\end{equation}
Now let the path be the \emph{chord}, the segment $x=\rho e^{i\chi}$ from $x_e$ to $0$, with $r_e=x_e^{1/2}$. We need $|x_e|<\lambda$ and $\chi\le30^\circ$. Both are tested for every box, and an angle $\vartheta$ of the ray for which they fail is not used. Write $B=1/F_n$, let $l(t)$ be the length of the chord in $t$ from $x_e$ to $t$, and $\varsigma_e=\frac12L(\lambda-|x_e|)\le|\varsigma|$.
Between $x_e$ and the axis Lemma~\ref{lem:sector} gives $|\psi(t)/\psi(t'')|\le|r/r''|^n$ and $|\psi(t')T''r'/(\psi(t'')T'r'')|\le|r'/r''|$, because the logarithmic derivatives are $\operatorname{Re}\beta\ge n$ and $\operatorname{Re}(\beta-2q)\ge0$. So
\begin{equation}\label{eq:chordkernel}
  |w(t)|\le B\Bigl|\frac{\psi(t)}{\psi(t_e)}\Bigr||w(t_e)|+B^2\int\min\bigl(l(t),l(t')\bigr)\,|N(t')|\,|dt'| ,
\end{equation}
and in the integral the factor $|r/r'|$ may be added if $t$ is nearer to the axis, $|r'/r|$ otherwise.

\subsection{Beyond the ray}
In Section~\ref{sec:wall} the trial functions are the core flow from $\rho_c$ on. So there $N=e_N$ and $P=e_P$, and \eqref{eq:fw}--\eqref{eq:fp} hold with the total $W$. Let $\zeta$ be a cut-off along the ray, $\zeta=0$ for $\rho\le\rho_b$, $\zeta=3\varrho^2-2\varrho^3$ with $\varrho=\frac14(\rho-\rho_b)$ up to
$\rho_b+4\le\rho_e$, and $\zeta=1$ from there to the axis. Put
\[
  [v]^2=\int|\varsigma|^6|v|^2|r|\,|dt|,\qquad X^2=[\zeta P]^2+w[\zeta U]^2 .
\]
\begin{lemma}\label{lem:far}
Let $c_0$ be the infimum over the path of
\begin{equation}\label{eq:czero}
  \cos d-\frac{1}{2w^{1/2}}\Bigl|\frac{|\widehat c|}{|\varsigma|}e^{i\varpi}-w\Bigr|-\frac{(|\widehat c|-|\widehat Q|\cos d)_+}{|\varsigma|}-\frac{\theta^2}{2|\varsigma|\cos d},\qquad \theta=\frac{5|r|}{|\varsigma|}+2\varepsilon\Bigl|\frac qr\Bigr| ,
\end{equation}
with $\widehat c=4n^2k^2/(L^2T^2)$, $\widehat Q=T/(L^2x)$ and $\varpi=2\arg\dot x-\arg x-2\arg T$ on the chord; on the ray $\varpi$ is arbitrary, $|\widehat Q|$ is replaced by $0$ and $\varepsilon/|r|$ is added to $\theta$. If $c_0>0$, then
\begin{equation}\label{eq:far}
  c_0X\le2\varepsilon\,\Bigl(\int\Bigl|\varsigma\,\frac{\nu}{\tau}\,\zeta(N+Z)\Bigr|^2|r||dt|\Bigr)^{1/2}+C_\zeta ,\qquad [\zeta N]\le(1+w^{-1})^{1/2}X ,
\end{equation}
where $C_\zeta=c_0\bigl(C[P]+w^{1/2}C[U]\bigr)$ depends only on $|P|$ and $|U|$ on the piece $\rho_b\le\rho\le\rho_b+4$, not on their derivatives. With $\zeta'=d\zeta/d\rho$ and integrals over this piece
\begin{gather*}
  C[v]=\frac1{c_0}\Bigl(\int|\varsigma|^4\Theta^2|v|^2|r|\,|dt|\Bigr)^{1/2}+\Bigl(\frac2{c_0\min\cos d}\int|\varsigma|^5|\zeta'v|^2|r|\,|dt|\Bigr)^{1/2},\\
  \Theta=|\zeta''|+\frac{3\varepsilon}{|r|}|\zeta'|+2\Bigl(\frac5{|\varsigma|}+\frac{10\varepsilon}{|r|}\Bigr)|\zeta'| .
\end{gather*}
\end{lemma}
\begin{proof}
This is Lemma~\ref{lem:pathenergy} for $\zeta P$, $\zeta U$ with $\mu=|\varsigma|^5$. Indeed $d\ell=2\varepsilon|dt|/|r|$ and $|b|=L^2|r|^2|\varsigma|$, so $\mu|b|\,d\ell=2L|\varsigma|^6|r||dt|$, and $g/L^2=2\varepsilon\nu/(\tau\varsigma)$, $4qp/|b|=\widehat c/\varsigma$ and $T/|b|=\widehat Q/\varsigma$ in modulus.
The cut-off adds the source $8E(PE\zeta)-4PE^2\zeta+4qPE\zeta$ to \eqref{eq:fp} and the same with $U$ and $-q$ to \eqref{eq:fu}. In the first term the derivative is moved to the multiplier, so only $|P|$ and $|U|$ remain. Half of the gradient term pays for this, the other half for $\lambda_P$ and $\lambda_U$; this is why $\theta^2$ has the factor $2$ in the denominator and not $4$.
On the chord $\arg\dot y=0$ and $d=-\gamma=\frac12(90^\circ+\chi-|\arg\varphi|)\ge\frac12\chi$, since $\operatorname{Re}\varphi>0$. As $\arg T$ lies between $0$ and $\chi\le2d$, $\operatorname{Re}(e^{i\gamma}T)\ge|T|\cos d$. On the ray $\operatorname{Re}(e^{i\gamma}\dot y\,T)\ge0$, which is tested for every box, and this term is dropped.
\end{proof}

\emph{The loop.} The term with $N$ in \eqref{eq:far} is tiny, its factor is $2\varepsilon|\nu/\tau||\varsigma|^{-2}$. $Z$ is bounded by $w(t_e)$ and $[\zeta N]$: apply $4r(\cdot/\varphi)'$ to \eqref{eq:kernel} and use \eqref{eq:zpsi}. With $|\mathfrak r|\le((n+1)(\lambda-\rho))^{-1}$ and with $|w|$ from \eqref{eq:chordkernel},
\begin{equation}\label{eq:zchord}
  |Z|\le\Phi\,|w|+\frac{2B}{|\varsigma|}\Bigl(\int_t^{\mathrm{axis}}\frac{|r'|}{|\varsigma'|^6}|dt'|\Bigr)^{1/2}[N],\qquad \Phi=\frac{2\rho}{|\varsigma|}\Bigl(\frac1{|\varsigma|}+\frac1{(n+1)\varsigma_\rho}\Bigr)+\frac{2\varepsilon|\beta|}{|\varsigma|},
\end{equation}
where $\varsigma_\rho=\frac12L(\lambda-\rho)$. The factor $2\varepsilon$ in front of $Z$ makes the loop close. We use it in two forms.
\begin{enumerate}
\item \emph{Sums.} For $\varepsilon$ in an interval that does not reach $0$, all integrals over the chord are upper sums over $160$ cells, with the decay of $\psi$ from Lemma~\ref{lem:sector}(i) and $|h(t)/h(t'')|\le\min\bigl(B,(\lambda/(\lambda-\rho''))^{1/(n+1)}\bigr)$. The first cell reaches the axis, where $|dt''|/|r''|$ is not integrable. But $t''$ lies in it only if $t$ and $t'$ do, and then the quotient of $\psi$ gives a factor $a/|r''|$, $a=\max(|r|,|r'|)$, since $\operatorname{Re}\beta\ge n\ge1$. As $\int_a^\infty\frac au\,\frac{du}u=1$, the integral of $|dt''|/|r''|$ with this factor is at most $1/\varepsilon$, which is the number used for this cell. In the integral \eqref{eq:farintegral}, which is computed as a sum too, the factor is $|r|$ divided by its value at the outer edge of the cell. It occurs squared, and the integral is at most $\frac1{2\varepsilon}$.
\item \emph{Closed form,} for all smaller $\varepsilon$ at once, down to $\varepsilon=0$. Here $U$ is estimated by $P$ from \eqref{eq:fu} and $P$ by $N$ from \eqref{eq:fp}, with $\delta=\sup|\widehat c-g/L^2|/|\varsigma|$ in place of the coupling, so $c_0$ is now the infimum of $\cos d-\theta^2/(2|\varsigma|\cos d)$. The norm is $[v]_\tau$ with the additional weight $1/|\tau|\ge1$, so $[v]\le[v]_\tau$. It belongs to $\mu=|\varsigma|^5/|\tau|$ in Lemma~\ref{lem:pathenergy}, and since $E\log T=q$, the term $2\varepsilon|q/r|$ in $\theta$ becomes $4\varepsilon|q/r|$. With $H=\frac12L$, $\varsigma_1=(\lambda-\frac14)H$ and the chord split at $\rho=\frac14$,
the integrals in \eqref{eq:chordkernel} and \eqref{eq:zchord} are bounded by
\begin{gather*}
  w_P=|r_e|^{-1}\Bigl(2\bigl(\tfrac{4}{30\varsigma_e^3}+\tfrac H{\varsigma_1^4}\bigr)^{1/2}+\max\bigl(0.3326\,\varsigma_e^{-3/2},2H^{1/2}\varsigma_1^{-2}\bigr)\Bigr),\\
  \Phi_0=\bigl(3\varsigma_e^{-1/2}+2.27\,n\varepsilon^{1/2}\bigr)\bigl(\cos\tfrac\chi2\bigr)^{-5/2},\qquad z_3=2B\bigl(\tfrac15\varsigma_e^{-4}+\tfrac15H\varsigma_1^{-5}\bigr)^{1/2}\bigl(\cos\tfrac\chi2\bigr)^{-3/2}
\end{gather*}
for $w$ (up to the factor $B^2$), for $\Phi$ and for the last term of $Z$. These constants come from elementary integrals. Let $s=\varsigma_\rho\le|\varsigma|$ and $\mathsf c=\cos\frac\chi2$. On the chord $l=(|r_e|-|r|)/\varepsilon$, so
\[
  s-\varsigma_e=\tfrac12\,l\,(|r_e|+|r|)\ge\tfrac12|r_e|\,l,\qquad |ds|=|r|\,|dl|=H\,|d\rho|.
\]
As $H\lambda-s=H\rho$, the integral $J(s)=\int_s^{H\lambda}s'^{-6}ds'$ is at most $\frac15s^{-5}$ and at most $H\rho s^{-6}$. Moreover $|T|\ge\mathsf c\,T(\rho)$, hence $|\nu/\tau|\le1/\mathsf c$ and $\rho/|\tau|\le1/\mathsf c$, as $(n^2+k^2)\rho\le T(\rho)$.

\emph{$w_P$.} By Cauchy--Schwarz the integral in \eqref{eq:chordkernel} is at most $\bigl(\int j^2|\varsigma'|^{-6}|r'|^{-1}dl'\bigr)^{1/2}[N]$ with $j=l'|r/r'|$ for $l'\le l$ and $j=l\,|r'/r|$ for $l'\ge l$. Let first $l'\le l$. Where $\rho'\ge\frac14$, we have $|r'|^{-1}\le2$, and this part is at most
$16|r_e|^{-2}\int_{\varsigma_e}^\infty(s'-\varsigma_e)^2s'^{-6}ds'=\frac{16}{30}|r_e|^{-2}\varsigma_e^{-3}$. Where $\rho'\le\frac14$, we use $l'\le2s'/|r_e|$, $s'\ge\varsigma_1$ and $dl'=2H\,d|r'|$ and get at most $4|r_e|^{-2}\varsigma_1^{-4}\int_{|r|}^{1/2}2H|r|^2u^{-3}du\le4H|r_e|^{-2}\varsigma_1^{-4}$. Both together are the first term of $w_P$.
The part $l'\ge l$ is $l^2|r|^{-2}J(s)$. For $\rho\ge\frac14$ it is at most $\frac{16}5|r_e|^{-2}(s-\varsigma_e)^2s^{-5}$, which is largest at $s=\frac53\varsigma_e$ and is at most $0.3326^2|r_e|^{-2}\varsigma_e^{-3}$ there. For $\rho\le\frac14$ it is at most $l^2Hs^{-6}\le4H|r_e|^{-2}\varsigma_1^{-4}$.

\emph{$\Phi_0$.} This is a bound for the square root of $\int|\varsigma\Phi|^2|\nu/\tau|^2|r/\tau||dt|$, and $|\varsigma|\Phi\le3\rho/s+2\varepsilon|\beta|$. The first term gives at most $9\mathsf c^{-3}\int_{\varsigma_e}^\infty s^{-2}ds=9\mathsf c^{-3}\varsigma_e^{-1}$. In the second one $|\beta|\le1.6\,T(\rho)^{1/2}/\mathsf c$ by Lemma~\ref{lem:sector}(iii), as $q(\rho)\le1\le T(\rho)$. It gives at most
\[
  4\varepsilon^2\cdot1.6^2\,\mathsf c^{-5}\int_0^1\frac{n^4(n^2+k^2)}{T(\rho)^2}\,H\,d\rho=2\cdot1.6^2\,n^2\varepsilon\,\mathsf c^{-5},
\]
and $1.6\sqrt2\le2.27$.

\emph{$z_3$.} The square of this norm of the last term in \eqref{eq:zchord} is at most $4B^2\mathsf c^{-2}\int J(s)|\tau|^{-1}ds$ times $[N]^2$. For $\rho\ge\frac14$ we have $|\tau|^{-1}\le4/\mathsf c$ and $J\le\frac15s^{-5}$, for $\rho\le\frac14$ we have $\rho|\tau|^{-1}\le1/\mathsf c$ and $J\le H\rho s^{-6}$. The two parts of the integral are at most $\frac15\varsigma_e^{-4}/\mathsf c$ and $\frac15H\varsigma_1^{-5}/\mathsf c$.

As $[N]\le[N]_\tau$, these bounds give
\begin{gather*}
  c_0[\zeta P]_\tau\le\bigl(\delta+2\varepsilon(B^2w_P\Phi_0+z_3)\bigr)[\zeta N]_\tau+2\varepsilon B\Phi_0\,|w(t_e)|+2\varepsilon Z_{\mathrm{ray}}+c_0\,C[P],\\
  [\zeta U]_\tau\le c_0^{-1}[\zeta P]_\tau+C[U],\qquad[\zeta N]_\tau\le[\zeta P]_\tau+[\zeta U]_\tau ,
\end{gather*}
where $Z_{\mathrm{ray}}^2=\int|\varsigma\nu\zeta Z/\tau|^2|r/\tau||dt|$ over the ray, and $C[\cdot]$ is formed with $|r/\tau|$ in place of $|r|$. So the gain is
\[
  \mathfrak g_{\mathrm{far}}=\frac1{c_0}\Bigl(1+\frac1{c_0}\Bigr)\bigl(\delta+2\varepsilon(B^2w_P\Phi_0+z_3)\bigr) .
\]
On the chord we use $\cos d\ge\cos(45^\circ+\frac\chi2)$ and
\[
  \frac{\theta^2}{|\varsigma|}\le\max\Bigl(\frac1{\varsigma_e}\Bigl(\frac5{\varsigma_e}+\frac{12\varepsilon}{\mathsf c}\Bigr)^2,\ \frac1{\varsigma_1}\Bigl(\frac5{2\varsigma_1}+\frac{3\kappa}{n\mathsf c}\Bigr)^2\Bigr),\qquad
  \delta\le\frac4{\mathsf c^2}\max\Bigl(\frac{\varepsilon^2}{\varsigma_e},\frac{\kappa^2}{n^2\varsigma_1}\Bigr)+\frac{2\varepsilon}{\mathsf c\,\varsigma_e^2} ,
\]
the first entry of each maximum for $\rho\ge\frac14$ and the second for $\rho\le\frac14$. Indeed $|q/r|\le2/\mathsf c$ for $\rho\ge\frac14$, and $T(\rho)\ge2nk\rho^{1/2}$ gives $|q/r|\le k/(2n\mathsf c)$ and $n^2k^2/T(\rho)^2\le1/(4\rho)$, while $n^2k^2/T(\rho)^2\le k^2/n^2$ always. So $8$ would do in place of $12$ and $2$ in place of $3$. When $\varepsilon$ falls, $\varsigma_e$ and $\varsigma_1$ grow and $\chi$ falls. So at fixed $n$ and $K$, where $\kappa=K\varepsilon$, all these bounds are worst at the largest $\varepsilon$, and one evaluation there covers the others.
In cells at fixed $\kappa$ and $\nu$ the same is true, because $n=\nu^{1/2}\kappa/\varepsilon$ grows when $\varepsilon$ falls, $B$ falls with $n$, and $\Phi_0$ enters only as $2\varepsilon\Phi_0$. In a whole cell, also one that reaches $\nu=0$ and $\varepsilon=0$, we use $n\ge\max(1,\nu^{1/2}\kappa/\varepsilon)$ with the smallest $\nu,\kappa$ and the largest $\varepsilon$ of the cell where a bound falls with $n$, so that $\kappa/n\le\kappa$ in particular. The only one that grows with $n$ is $n\varepsilon^{1/2}$ in $\Phi_0$, and $n\varepsilon^{3/2}\le\nu^{1/2}\kappa\,\varepsilon^{1/2}$ is taken at the largest $\nu,\kappa,\varepsilon$. On the ray $c_0$ and $\delta$ are bounded for all smaller $\varepsilon$ together: for $s$ in its interval and $\varepsilon'\in[0,\varepsilon]$
the values of $\varsigma$ at one $\rho$ fill a quadrilateral, its corners are evaluated, and half the length of its edges is taken off $|\varsigma|$ and added to its angle. For $K$ near $L$ and small $n$ the part with $\delta$ is the larger one, and the bound for $\delta$ is generous there. For $K^2\ge150$ the closed form is therefore used only for $\varepsilon\le0.004$.
\end{enumerate}

\emph{The strip.} Let $\sigma=-h_0+i\omega$ with $0\le h_0\le\mathfrak d$ and $\widehat h=h_0\varepsilon^2$. In the wall region we keep the real $\lambda$ in $\varphi$, $\varsigma$, $b$, $G$ and $Z$, because the path comes close to $x=\lambda$ there. Then $-h_0$ gives additional sources: the right side of \eqref{eq:fp} becomes $G(U-P+Z+h_0W)-xh_0P$, and that of \eqref{eq:fu} becomes $xh_0(P-U)-h_0GW$. The terms with $P$ and $U$ lower $c_0$ by at most
$(\widehat h/|\varsigma|)\bigl(1+\frac12(w^{1/2}+w^{-1/2})\bigr)$ in the first form and by $2\widehat h/|\varsigma|$ in the second one, with the smallest $|\varsigma|$ from $\rho_b$ on.
The term $h_0W=\widehat h\,w(t)$ stands next to $Z$. On the chord $2\varepsilon|\varsigma|=|\lambda-x|\le\lambda$ and $|\tau|\ge\cos15^\circ\,(\nu+(1-\nu)|r|^2)$, and $\int_0^1\nu^2r\,(\nu+(1-\nu)r^2)^{-3}dr=\frac14(1+\nu)\le\frac12$. So by \eqref{eq:chordkernel} it adds to the integral in \eqref{eq:far}, with the factor $2\varepsilon$ and in both norms, at most
\[
  1.06\,\widehat h\,\lambda\,(2\varepsilon)^{-1/2}\bigl(B\,|w(t_e)|+w_N[\zeta N]\bigr),
\]
where $w_N[\zeta N]$ is the bound used for the second term of \eqref{eq:chordkernel}, for example $w_N=B^2w_P$ in the closed form. On the ray it is integrated together with $Z$. As this source stands in both equations, it gets the factor $(1+w)^{1/2}\le1.15$ in the first form and $2$ in the second one.

In the cover of Section~\ref{sec:wall} the gain is computed for every box and enters the test of Lemma~\ref{lem:fixed}. Both forms return what Section~\ref{sec:loop} needs: $[\zeta P]$, $[\zeta U]$, $[\zeta N]$ and, by Cauchy--Schwarz,
\begin{equation}\label{eq:farintegral}
  \int_{\mathrm{chord}}\max\Bigl(1,\Bigl|\frac{T_er}{r_eT}\Bigr|\Bigr)\Bigl|\frac{\psi_*}{\psi_*(t_e)}\Bigr||N||dt|\le\frac{B}{|r_e|}\,(5\varsigma_e^5)^{-1/2}\,[\zeta N] .
\end{equation}
Here $T_e=T(t_e)$. The factor with $T$ stands in the kernel \eqref{eq:kernel}, and as above both $|\psi_*/\psi_*(t_e)|$ and its product with this factor are at most $B|r/r_e|$.

\begin{remark}
The bounds of this section were compared with true solutions, computed in floating point on the ray and the chord. For the first form $63$ of $108$ cases could be compared, for the second $81$ of $96$. In the others the solution was not resolved or the form does not apply. None exceeded its bound. The exact kernel on $100$ chords reaches $0.996$ of the sums in the first form.
\end{remark}

\section{The core of the pipe}\label{sec:core}

Away from the wall and from the critical layer the flow enters our estimates in two ways: through the inviscid solution $\psi_*$ of \eqref{eq:core}, and, where the critical layer lies close to the axis, through the full viscous solutions there.
This section encloses both. In both cases the parameters collapse, and a finite computation covers all $\alpha$.

\subsection{The inviscid solution depends on two variables}
In this part and the next one $\lambda$ is real, as Section~\ref{sec:wall} needs it. Where Section~\ref{sec:outer} uses $\psi_*$ with a complex $\lambda'$, it starts at the axis with an enclosure of its own. Put $x=r^2=\lambda\xi$ and $q_\lambda=k^2\lambda$. Then $T=n^2+q_\lambda\xi$, and $(D_1+g)f=0$ becomes, with $'=d/d\xi$,
\begin{equation}\label{eq:coreode}
  4\xi^2T\,f''+4n^2\xi f'-T^2f-\frac{4n^2\xi}{\xi-1}\,f=0 .
\end{equation}
It contains only $n$ and $q_\lambda$. At $\xi=1$ the exponents are $0$ and $1$. With $C=n^2/(n^2+q_\lambda)$ let $g_1=(\xi-1)+\dots$ be the solution that vanishes there and $g_2=C\,g_1\log|\xi-1|+1+\dots$, without a linear term, the second one.
Both are real on $0<\xi<1$. The solution that is regular at the axis is real as well and does not vanish at $\xi=1$ (Section~\ref{sec:far}), so it is a multiple of $g_2+S_n(q_\lambda)\,g_1$ with one real number $S_n(q_\lambda)$. On paths that pass above $\xi=1$ this reads
\begin{equation}\label{eq:connection}
  \psi_*\ \propto\ C\,g_1\bigl(\log(1-\xi)+\tfrac1C S_n(q_\lambda)\bigr)+\bigl(1+\dots\bigr),\qquad \arg(1-\xi)\in[-\pi,0],
\end{equation}
where the dots stand for a power series in $\xi-1$. Everything that the wall region has to know about the core is therefore the function $S_n(q_\lambda)$ of one variable.

\begin{lemma}\label{lem:table}
For $1\le n\le12$ and $0\le q_\lambda\le\frac32(150-n^2)$ the number $S_n(q_\lambda)$ lies in the intervals of a table with $860$ rows, whose ranges of $q_\lambda$ join exactly. The width of a row is at most $0.04$ or two percent.
For the same ranges of $q_\lambda$ the table contains intervals for $f'/f$ of the regular solution at eleven points, the double-precision numbers next to $\xi=1-\ell$, $\ell\in\{0.8,\,0.55,\,0.38,\,0.26,\,0.18,\,0.12,\,0.08,\,0.055,\,0.04,\,0.027,\,0.018\}$, and for the coefficients of $(\xi-1)^j$, $2\le j\le8$, in $g_1$ and in the power series in $g_2$. It also contains
a radius and upper bounds, valid for all complex $\xi-1$ up to this radius, for what the powers $j\ge9$ contribute to the two series and to their derivatives.
\end{lemma}
\begin{proof}[Method]
We start from the power series at $\xi=0$ and follow the ratio $w=f'/f$ in steps to $\xi$ near $1$. If $F$ and $G$ are the solutions with $(f,f')=(1,w_c)$ and $(0,1)$ at the start of a step, then at its end
\begin{equation}\label{eq:moebius}
  w=\frac{F'}F+\frac{\Delta\,(w-w_c)}{F\,\bigl(F+G(w-w_c)\bigr)},\qquad \Delta=FG'-F'G=\frac{n^2/\xi_1+q_\lambda}{n^2/\xi_0+q_\lambda},
\end{equation}
because \eqref{eq:coreode} has the form $(\xi f'/T)'=(\dots)f$. An error of $w$ is thus multiplied by its true factor. The values at the eleven points are met on the way. At $\xi$ near $1$ the solution is matched to $g_1$ and $g_2$. All series are cut after $70$ terms, their tails are bounded by a majorant, and all
operations are carried out in ball arithmetic with $120$ bits, with balls for $q_\lambda$. This is done on $11{,}447$ intervals of $q_\lambda$ that join exactly. Neighbouring intervals are then combined to the $860$ rows, and a row contains all results of its intervals.
\end{proof}

\subsection{The logarithmic derivative on the ray}
The wall region needs $\psi_*'/\psi_*$ on the ray of Section~\ref{sec:wall}, for boxes of $(s,\varepsilon,k^2)$ and down to $\varepsilon=0$. Two ways are combined.

\emph{Near the critical point} we use \eqref{eq:connection} with the coefficients of the series from the table. There $1-\xi=2\varepsilon\varsigma/\lambda$, and $\varepsilon\log(1-\xi)=\varepsilon\log\varepsilon+\varepsilon\log(2\varsigma/\lambda)$. The first term is monotone for small $\varepsilon$, so an
interval that begins at $\varepsilon=0$ is no special case. If the critical point touches the wall ($s=0$), the logarithm is unbounded in the first cell of the ray. Its average over the cell is finite, and the averages are what the kernels of Section~\ref{sec:wall} need.

\emph{Farther out} this is unstable for large $K$, because $\psi_*$ decays into the pipe. There we put $f=(T/\xi)^{1/2}v$, so that $v''=\mathsf Qv$ with an explicit rational $\mathsf Q$, and follow $Y=v'/v$ outward from one of the eleven points of Lemma~\ref{lem:table}. If $|\mathsf Q|\le a^2$ on a disc of
radius $R$ around a point where $|Y|\le a$, comparison with $v''=a^2v$ shows that $|v-1|\le e^{aR}-1$ for the solution with $v=1$ at the centre. For $e^{aR}=1.7$ there is no zero of $v$ in the disc, and $|Y|\le a(1.7/0.3)$. This bounds all Taylor coefficients of $Y$ and the remainders.
For the difference $e$ between the solutions for two values of $q_\lambda$ one has $|e|'\le|\delta\mathsf Q|-2\operatorname{Re}(Y\dot\xi)|e|+|e|^2$ along the path.

\subsection{Viscous solutions near the axis: the core does not know \texorpdfstring{$\alpha$}{alpha}}\label{sec:corematrix}
Now let $z=r^2\sqrt\alpha$, $\Lambda_*=\lambda\sqrt\alpha$, $k_*=k^2/\sqrt\alpha$, $E=z\,d/dz$ and $P=U-W_1$. (In Section~\ref{sec:far} $P$ is $U-N$, which differs from this by a multiple of $W$; with $U-W_1$ the system has no pole at the critical point.) Here $q=k^2x/T=k_*z/T$ again. Let $\sigma=-h_0+i\omega$ with $0\le h_0\le\mathfrak d$, and put $g_0=h_0/\sqrt\alpha$ and $\Lambda_*'=\Lambda_*+ig_0$. For $\alpha\ge10^5$ we have $0\le g_0\le0.0184$. After $W$ is multiplied by $\sqrt\alpha$, \eqref{eq:system} becomes
\begin{equation}\label{eq:coresystem}
  E^2\mathbf u=F\mathbf u+q\,J\,E\mathbf u,\qquad
  F=\frac14\begin{pmatrix}T&z&-z\\4izp&T+\zeta&-\zeta\\-4izp&4pq&T+\zeta-4pq\end{pmatrix},\qquad \mathbf u=\begin{pmatrix}W\\U\\P\end{pmatrix},
\end{equation}
with $J=\operatorname{diag}(1,1,-1)$, $T=n^2+k_*z$, $p=1-q$ and $\zeta=iz(\Lambda_*'-z)$. The Reynolds number has disappeared. It is only the position $z=\sqrt\alpha$ of the wall, and the shift $g_0$ is one more small parameter. The solutions that are regular at $z=0$ are $\mathbf u=\Phi(z)\mathbf c$, $\mathbf c\in\mathbb C^3$, where $z^{-n/2}\Phi$ is an analytic
matrix function with the value $1$ at $z=0$. Where $\det\Phi\ne0$, they satisfy $E\mathbf u=R(z)\mathbf u$ with $R=(E\Phi)\Phi^{-1}$, a matrix that depends on $n$, $k_*$ and $\Lambda_*'$, and
\begin{equation}\label{eq:matrixriccati}
  ER=F+qJR-R^2,\qquad R(0)=\tfrac n2 .
\end{equation}
Moreover $E\log(z^{-3n/2}\det\Phi)=\operatorname{tr}R-\frac{3n}2$, and $z^{-3n/2}\det\Phi$ is $1$ at $z=0$. So as long as $R$ stays bounded along a path that starts at $z=0$, $\det\Phi$ has no zero on it except $z=0$, and a regular solution with $\mathbf u(z)=0$ at a point $z\ne0$ of the path is zero.

\begin{lemma}\label{lem:march}
Let $P_c(\mathsf s)$ be a smooth matrix function on a path $y(\mathsf s)=\log z$, $\mathsf s$ the arclength, and let $R-P_c=\mathcal S\,\mathcal L\,\epsilon\,\mathcal M^{-1}\mathcal S^{-1}$ with $\mathcal L,\mathcal M$ positive diagonal and $\mathcal S=1+G(\mathsf s)\,e_{PW}$, where $e_{PW}$ has a single
entry $1$ in the row of $P$ and the column of $W$. With $\varrho=F+qJP_c-P_c^2-EP_c$ and the spectral norm,
\[
  \frac{d|\epsilon|}{d\mathsf s}\le\Bigl(\mu_1+\mu_2+|\epsilon|\max_j\frac{\mathcal L_{jj}}{\mathcal M_{jj}}\Bigr)|\epsilon|+\bigl|(\mathcal S\mathcal L)^{-1}\varrho\,\mathcal S\mathcal M\bigr| ,
\]
where $\mu_1$ and $\mu_2$ are the largest eigenvalues of the Hermitian parts of
\[
  (\mathcal S\mathcal L)^{-1}\Bigl(\dot y\,(qJ-P_c)\,\mathcal S\mathcal L-\tfrac{d}{d\mathsf s}(\mathcal S\mathcal L)\Bigr)\quad\text{and}\quad
  (\mathcal S\mathcal M)^{-1}\Bigl(-\dot y\,P_c\,\mathcal S\mathcal M+\tfrac{d}{d\mathsf s}(\mathcal S\mathcal M)\Bigr).
\]
\end{lemma}
\begin{proof}
Subtract the equation for $P_c$ from \eqref{eq:matrixriccati}: $E\delta=(qJ-P_c)\delta-\delta P_c-\delta^2+\varrho$ for $\delta=R-P_c$. Insert $\delta$. For an equation $\epsilon'=\mathcal A\epsilon+\epsilon\mathcal B+\mathcal R$ the spectral norm grows at most at the rate
$\mu(\mathcal A)+\mu(\mathcal B)$, where $\mu$ denotes the largest eigenvalue of the Hermitian part.
\end{proof}

For cells of $(k_*,\Lambda_*)$ we take $P_c=P_0+\ell P_\Lambda+mP_k$, where $\ell,m$ are the distances of $\Lambda_*'$ and $k_*$ from the centre of the cell and $P_\Lambda,P_k$ approximate the derivatives of $R$. The centre has the imaginary part $0.0092$, so $\ell=\ell_r+i\ell_i$ with $|\ell_i|\le0.0092$, and one cell holds all $g_0$ at once. The system is linear in $\Lambda_*'$, so nothing else changes. The three parts are piecewise Taylor polynomials of degree six in $y$, computed in floating
point. Then $\varrho$ consists of tiny residuals and of terms of second order in $(\ell,m)$, which are bounded explicitly.
In the variables $(\ell,m)$ only $q$ is curved. It is taken at the centre of the cell, and its change over the cell, at most $|m|\sup n^2|z|/|T|^2$, is added with the norm of $(\mathcal S\mathcal L)^{-1}J\mathcal S\mathcal L$. The part $i\ell_iP_\Lambda$ of $P_c$ adds at most $|\ell_i|\bigl(|(\mathcal S\mathcal L)^{-1}P_\Lambda\mathcal S\mathcal L|+|(\mathcal S\mathcal M)^{-1}P_\Lambda\mathcal S\mathcal M|\bigr)$ to $\mu_1+\mu_2$. What is left is affine in the real numbers $(\ell_r,m)$.

\emph{One step.} Let $\mathsf h$ be the arclength of a step, on which $\log\mathcal L$, $\log\mathcal M$ and $G$ are linear. Fix one of the four corners of the cell in $(\ell_r,m)$, and let $\mu^0$ and $\mu^1$ be the values of $\mu_1+\mu_2$ at the two ends of the step, the addition with $|\ell_i|$ included. Let $\mathsf c$ be the sum of the addition for $q$ and of $\frac18\mathsf h^2$ times a bound, valid on the whole cell, for the second derivatives of the two matrices.
The largest eigenvalue of the Hermitian part is a convex function of the matrix, so $\mu_1+\mu_2\le(1-\frac{\mathsf s}{\mathsf h})\mu^0+\frac{\mathsf s}{\mathsf h}\mu^1+\mathsf c$ at \emph{every} point $\mathsf s$ of the step. Let $\mathsf j$ be the largest value of $\mathcal L_{jj}/\mathcal M_{jj}$ and $\mathsf q$ a bound for the last term in Lemma~\ref{lem:march}, both on the whole step, and let $|\epsilon|\le e_0$ at its beginning.
For a number $\mathsf t>0$ put $\mathsf w=\max(\mu^0,\mu^1)+\mathsf c+\mathsf j\mathsf t$ and $\mathsf f=(e^{\mathsf w\mathsf h}-1)/\mathsf w$. As long as $|\epsilon|\le\mathsf t$, Lemma~\ref{lem:march} gives
\begin{equation}\label{eq:onestep}
\begin{aligned}
  |\epsilon|&\le\max(1,e^{\mathsf w\mathsf h})\,e_0+\max(\mathsf h,\mathsf f)\,\mathsf q &&\text{on the step},\\
  |\epsilon|&\le e_1:=\exp\Bigl(\tfrac12(\mu^0+\mu^1)\mathsf h+(\mathsf c+\mathsf j\mathsf t)\mathsf h\Bigr)e_0+\mathsf f\,\mathsf q &&\text{at its end}.
\end{aligned}
\end{equation}
Here the source is amplified with the largest rate $\mathsf w$ of the step, wherever it acts. If the first bound is below $\mathsf t$, then $|\epsilon|<\mathsf t$ on the whole step by continuity, and $e_1$ is the $e_0$ of the next step. The number $\mathsf t$ is found by a few trials. If none fits, the cell is cut.

\emph{Why the four corners are enough.} Let a point of the cell be the mean of the corners with weights $\theta_1,\dots,\theta_4$. By convexity its rates are at most the means of the rates at the corners. All coefficients in \eqref{eq:onestep}, that is $\max(1,e^{\mathsf w\mathsf h})$, $\max(\mathsf h,\mathsf f)$, $\mathsf f$ and the exponential, are increasing and logarithmically convex functions of the rates, and $\mathsf q$ is the same for all points.
So if $e_0\le\prod_je_{0,j}^{\theta_j}$ holds at the beginning of a step, then with $\mathsf t=\sum_j\theta_j\mathsf t_j$ H\"older's inequality bounds both right sides by the same geometric means of their values at the corners. The first one is then below $\prod_j\mathsf t_j^{\theta_j}\le\mathsf t$, and $e_1\le\prod_je_{1,j}^{\theta_j}$. Hence the largest one of the four numbers $e_1$ bounds $|\epsilon|$ on the whole cell.

At a joint of two steps the next polynomial starts with the value at the end of the last one, up to rounding, which is added to the bound. $\mathcal L$, $\mathcal M$ and $G$ are continuous and have a slope that may jump there, so $|\epsilon|$ is continuous along the whole path. $\mathcal L,\mathcal M$ and $G$ are free. They are chosen by a search, and \eqref{eq:onestep} is then evaluated with rounding errors included.

\emph{The start.} Let $\mathsf b=1+k_*+|\Lambda_*|+0.0184$ at its largest on the cell. The computation begins at $z_0=10^{-4}/\mathsf b$ with the first two terms $P_c=\frac n2+zR_1$ of the power series of $R$. For $0\le z\le z_0$ every entry of its residual $\varrho$ is at most $8\mathsf b^2z^2$. On this piece $\mathcal L$, $\mathcal M$ and $G$ are constant, and
the source in Lemma~\ref{lem:march} is at most $\mathsf Bz^2$, where $\mathsf Bz^2$ is computed from the matrix with all entries $8\mathsf b^2z^2$ and the moduli of the entries of $(\mathcal S\mathcal L)^{-1}$ and $\mathcal S\mathcal M$. The number $\mu_1+\mu_2$ is $-n$ up to small terms. It is tested that these terms and $2\mathsf Bz_0^2\max_j\mathcal L_{jj}/\mathcal M_{jj}$ are together below $0.4$.
As long as $|\epsilon|\le2\mathsf Bz_0^2$, we have $E|\epsilon|\le(-n+0.4)|\epsilon|+\mathsf Bz^2$. As $\epsilon$ vanishes at $z=0$, this gives $|\epsilon|\le\mathsf Bz^2/(n+1.6)$, so $|\epsilon|\le2\mathsf Bz_0^2$ is never left. The march starts with $e_0=2\mathsf Bz_0^2$ at all four corners.

\emph{The path.} For $n=1$ and small $k_*$ the inviscid core flow is nearly zero just behind the critical point on the real axis, so $R$ nearly has a pole there. The solutions of \eqref{eq:coresystem} are analytic in $\operatorname{Re}z>0$. We therefore let $\arg z$ rise to $0.3$ near
$|z|=0.8\,\Lambda_*$ and return to the real axis before $z_1$. The value $R(z_1)$ does not depend on the path, because $\Phi$ is analytic. That $R$ has no pole on it is part of the result: up to the first zero of $\det\Phi$ on the path Lemma~\ref{lem:march} holds, the bound for $|\epsilon|$ is finite, and so $R$ is bounded there. Therefore there is no such zero.

\begin{proposition}\label{prop:corematrix}
Let $0\le g_0\le0.0184$, $1\le n\le12$, $0\le k_*\le100$, $\Lambda_-\le\Lambda_*\le130$ with $\Lambda_-=-10$ for $n=1$ and $-8$ for $n\ge2$, and $n^2+k_*\max(\Lambda_*,0)\le150$. There is $z_1\ge40$ between $\max(\Lambda_*,0)/0.6+40-10^{-12}$ and $\max(\Lambda_*,0)/0.6+44$ at which the matrix
$\widetilde R$, which belongs to the unknowns $(W,U,P+\frac{4n^2}{T(z-\Lambda_*')}W)$, satisfies the conditions \textup{(R1)} to \textup{(R5)} of Section~\ref{sec:outward}.
\end{proposition}
\begin{proof}[Computation]
The $968$ intervals of $\Lambda_*$ have length $1$ for $n\le2$ and $2$ for $n\ge3$, and $z_1$ is $40$ plus $1/0.6$ times the upper end of the interval, or $40$ if that is negative. It is rounded to a double-precision number, hence the $10^{-12}$. The intervals are cut into $167{,}552$ cells of $(k_*,\Lambda_*)$. On every cell all conditions are proved for all $g_0$, with the rounding errors included.
The smallest eigenvalue in \textup{(R1)} is at least $0.463$, where $0.1$ is needed. In \textup{(R2)} the first number is at most $2.13$ (needed: $3$), and at most $0.118$ of $\frac12\beta$ is missing in the second one (allowed: $0.12$).
The cells for which \textup{(R5)} asks something, those with $z_1+60>316$, are $2{,}513$ in number.
\end{proof}

\subsection{How these computations were checked}
\begin{enumerate}
\item $S_n(q_\lambda)$ and all other entries of the table at $240$ random points, and $\psi_*'/\psi_*$ at $1440$ points in $240$ random boxes, were computed by a second method with $30$ digits on another path. All values lie in their enclosures. The largest distance from the centre is $0.997$ of half the width for the table and $0.975$ of the radius for $\psi_*'/\psi_*$.
\item For the core matrix, whole paths were compared with a standard integrator, and every ingredient of Lemma~\ref{lem:march} was tested alone: the exact residual against its bound, and one step with the worst possible matrix $\epsilon$ against the bound of the next one, both with $g_0=0$ and with $g_0=0.0184$. The true values reach
$0.9999$ of these bounds and never exceed them.
\item The table of the core matrix was compared with a standard integrator at $20{,}000$ random points of its cells, a third of them with $g_0=0$ and a third with $g_0=0.0184$. No bound is broken. For five of the ten quantities in the list the true values come within one percent of their bounds. The same program tests in exact arithmetic that the cells fill the region.
\item Errors were planted in copies of the programs, twelve in the first and $28$ in the second, six of these in the terms with $g_0$. The tests notice all of them but one. This one leaves out the term with $|\ell_i|$ in $\mu_1+\mu_2$, which is so small that the true values stay below the wrong bound too.
\end{enumerate}

\section{Large \texorpdfstring{$\alpha$}{alpha}: where no path is needed}\label{sec:negative}

In regions D and E, both with $s\le-14$, an energy estimate on the real axis is enough, and its constants are found by hand up to a few one- or two-dimensional suprema. In all of them $\Lambda_*\le24$, so $\lambda\le24\cdot10^{-5/2}<0.08$ and $s=\frac12L(\lambda-1)<-26$ for $\alpha\ge10^5$, and the first bound of Proposition~\ref{prop:Da} may be used. We use the variables of Section~\ref{sec:corematrix}: $z=r^2\sqrt\alpha$, $Y=\sqrt\alpha$ (the wall), $\Lambda_*=\lambda\sqrt\alpha$,
$k_*=k^2/\sqrt\alpha$, $T=n^2+k_*z$, $q=k_*z/T$, $p=1-q$, $E=z\,d/dz$, and $W$ is multiplied by $\sqrt\alpha$. Put
\[
  \eta=z-\Lambda_*,\quad h=z\eta,\quad \varkappa=z/\eta,\quad y=\log z,\quad t=\log(Y/z),\quad M^2=K^2+|\omega| .
\]
Let $\sigma=-h_0+i\omega$ with $0\le h_0\le\mathfrak d$ and $g_0=h_0/Y\le0.0184$. In these variables $\sigma$ occurs in the equations only through $ih+g_0z=iz(\eta-ig_0)$. The term $g_0z$ is small everywhere. We keep $h$, $\eta$, $\varkappa$ and all weights real and treat $g_0z$ as a perturbation.
Integrals are over $y$ from $-\infty$ to $\log Y$ unless limits are given. The solution regular at the axis is $O(z^{n/2})$, so integrations by parts have no contribution from there.

\begin{proposition}\label{prop:negative}
Let $\alpha\ge10^5$, $0<K\le L$, $\lambda\ge-0.21$, and $\Lambda_*\le-10$ if $n=1$, $\Lambda_*\le-8$ if $n\ge2$. If $-\mathfrak d\le\operatorname{Re}\sigma\le0$, then the auxiliary problem is solvable at $\sigma$, and $D(\sigma)\ne0$.
\end{proposition}
\begin{proposition}\label{prop:damping}
Let $\alpha\ge10^5$, $0<K\le L$, $\lambda\ge-0.21$ and $-\mathfrak d\le\operatorname{Re}\sigma\le0$. The auxiliary problem is solvable at $\sigma$, and $D(\sigma)\ne0$, if
\textup{(a)} $n\ge13$ and $\Lambda_*\le0$, or \textup{(b)} $n\le12$, $k_*\ge10$ and $\Lambda_*\le\min(0.03\,k_*,1.5)$, or \textup{(c)} $n\ge12$ and $0<\Lambda_*\le24$.
\end{proposition}

In all cases the unknowns are bounded by a loop with a gain below $1$, so they vanish if the boundary values are zero, and the auxiliary problem is solvable. Then we show $M|D-D_a|<0.77$, which is enough by Proposition~\ref{prop:Da}.

\subsection{Decay of \texorpdfstring{$U_a$}{Ua}}
\begin{lemma}\label{lem:decay}
Let $\alpha\ge10^5$, $n\ge1$, $\Lambda_*\le24$, $z_1=\max(\Lambda_*,0)/0.6+40$ and $c=\frac12(1+\sup_{z\ge z_1}\varkappa)$. Then for $z\ge\max(z_1,Y/e)$
\[
  |U_a|\le\exp\bigl(-\gamma_0M(1-e^{-ct})/c\bigr),\qquad \gamma_0=0.3235,
\]
and for $z\le Y/e$ we have $|U_a(z)|\le1.47\,e^{-n(t-1)/2}\,|U_a(Y/e)|$.
\end{lemma}
\begin{proof}
$m=EU_a/U_a$ solves $4Em=T-ih-g_0z+4qm-4m^2$, $m(0)=n/2$. Here $g_0z=h_0r^2$, and $m=\theta/2$ in the notation of \eqref{eq:thetaODE}. Let $\beta=2E\psi/\psi$. We have $\beta\ge T^{1/2}$, as shown in the proof of Proposition~\ref{prop:Da}, so $\beta-q\ge\min_q((1-q)^{-1/2}-q)>0.889$ and $\frac12\beta-q\ge0.19$. By the same proof
\begin{equation}\label{eq:remlow}
  \operatorname{Re}m\ge\tfrac12\beta-\tfrac12(1-\zeta\cot\zeta),\qquad\zeta^2=\mathfrak dr^2 .
\end{equation}
The last term is at most $0.14$ for $z\le Y/e^2$, $0.192$ for $z\le0.184\,Y$, $0.42$ for $z\le Y/e$ and $1.84$ at the wall. Since $\frac12(1-\zeta\cot\zeta)=-E\log(\zeta^{-1}\sin\zeta)$, its integral over $y$ up to $Y/e$ is at most $\log1.47$. With $\beta\ge n$ this is the last statement.
Next, $E\operatorname{Im}m=-h/4-(2\operatorname{Re}m-q)\operatorname{Im}m$, and $2\operatorname{Re}m-q\ge0.889-0.384>\frac12$ up to $z=0.184\,Y$. So $|\operatorname{Im}m|\le\frac12\sup|h|$ over the part passed so far, and with it a bound for $\operatorname{Re}m$.

Let $m_0=\frac12(T-ih)^{1/2}$ and $z>\max(\Lambda_*,0)$. Then $e=m-m_0$ solves $Ee=-e(2m_0+e-q)+m_0(q-Em_0/m_0)-\frac14g_0z$. As $|m_0|\ge\frac12h^{1/2}$, the last term is at most $\frac{\mathfrak d}{2Y}\varkappa^{1/2}|m_0|$. Together with $|q-Em_0/m_0|\le\frac12(1+\max(\varkappa,1))$ this gives a source of at most $\nu|m_0|$ with $\nu=\frac12(1+\max(\varkappa,1))+0.0092\,\varkappa^{1/2}$. As $\operatorname{Re}m_0\ge(h/8)^{1/2}$ and $|m_0|\le2^{1/2}\operatorname{Re}m_0$ does not decrease, $\theta=|e|/|m_0|$ satisfies
\begin{equation}\label{eq:realdisc}
  E\theta\le-\theta\bigl(2(h/8)^{1/2}(1-2^{-1/2}\theta)-1\bigr)+\nu
\end{equation}
for every $T$, as long as $\theta\le2^{1/2}$: up to there the bracket $1-2^{-1/2}\theta$ is not negative, and $\operatorname{Re}m_0$ may be replaced by its lower bound. In all uses $\theta$ starts at $0$ and stays below $0.6$. By hand this is seen from the sign of the right side at $\theta=0.05$, and the program tests it on every step. Let $\widehat m$ be the solution that equals $m_0$ at some $z_b$. For it \eqref{eq:realdisc} is integrated from $\theta(z_b)=0$ on. The true $m$ approaches it, because $E(m-\widehat m)=-(m-\widehat m)(m+\widehat m-q)$ and $\operatorname{Re}(m-q)\ge-\frac12$ for $z\le Y/e$ by \eqref{eq:remlow}: the distance shrinks at least by the factor $\exp\bigl(-\int(\operatorname{Re}\widehat m-\frac12)\,dy\bigr)$,
and at $z_b$ it is known from the bounds for $m$. The claim is that $|m-m_0|\le0.06\,|m_0|$ for $z\ge\max(z_1,Y/e)$.

For $\Lambda_*\le0$ take $z_b=Y/e^2$. There $h\ge z^2\ge1831$ and $\nu\le1.01$, and the right side of \eqref{eq:realdisc} is negative at $\theta=0.05$, since $0.05\,(2(1831/8)^{1/2}(1-0.036)-1)=1.40$. So $\theta\le0.05$ for $\widehat m$ from $z_b$ on. With $M_b^2=T+h$ at $z_b$, $M_b\ge42.7$, the distance at $z_b$ is at most $2M_b^2+M_b+2$, and up to $Y/e$ it shrinks by
$\exp(-0.32M_b+\frac12)$ or more. What is left is below $0.01\,|m_0|$, for every $T$ and every $\Lambda_*\le0$. For $0\le\Lambda_*\le24$ \eqref{eq:realdisc} is integrated on short intervals of $\Lambda_*$ with $z_b$ between $\Lambda_*+6$ and $\Lambda_*+34$, and $z_1$ is taken at the upper end of the interval. (In Section~\ref{sec:outward} $z_1$ is defined in this way. Here $z\ge Y/e\ge116$, and $z_1\le80$ on all intervals.) At $z_1$ the sum of $\theta$ and the rest of the distance is at most $0.0403$, and beyond $z_1$ the right side of \eqref{eq:realdisc} is negative at $\theta=0.06$. The distance itself goes on shrinking up to the wall, since $\operatorname{Re}\widehat m\ge(1-0.06\cdot2^{1/2})(h/8)^{1/2}\ge12$, with $h\ge1600$, is much larger than the loss in \eqref{eq:remlow}.

Finally $\operatorname{Re}m_0\ge2^{-3/2}M(z)$ with $M(z)^2=T+h$ for $h\ge0$, and $E\log M(z)\le c$. Integrate $\operatorname{Re}m$ from $z$ to $Y$.
\end{proof}

For $i\in\{0,\frac12,1\}$ let $\mathcal I(i,j,\ell)=\sup_MM^{i+1}\int_0^1t^ie^{jt}\exp(-\ell\gamma_0M(1-e^{-ct})/c)\,dt$. The integrand falls with $M$ after the substitution $t=v/M$, so the supremum is reached at the smallest $M$, up to $10^{-20}$. The parts $t\ge1$ of the integrals below are not contained in $\mathcal I$. There the weights are estimated without the factor $e^{jt}$ by powers of $Y$ times functions that are integrable against $e^{-n(t-1)}$, and $|U_a(Y/e)|\le e^{-50}$ by the lemma. So these parts are smaller than $10^{-20}$.

\subsection{Strong damping: proof of Proposition~\ref{prop:damping}}
With $P=U-W_1$ the system \eqref{eq:coresystem} reads
\begin{align}
  4E^2W-4qEW-TW&=z(U-P),\label{eq:tw}\\
  4E^2U-4qEU-TU+(ih+g_0z)U&=(ih+g_0z)P+4izpW,\label{eq:tu}\\
  4E^2P+4qEP-TP+(ih+g_0z)P+4qpP&=4qpU-4izpW .\label{eq:tp}
\end{align}
It has no pole at the critical point. Write $U=U_a+U_2$, $W=W_a+W_2$ with $U_a,W_a$ from Section~\ref{sec:scalar}. Then $U_2,P,W_2$ vanish at the wall, $U_2$ solves \eqref{eq:tu}, and in \eqref{eq:tp} $U=U_a+U_2$.

\begin{lemma}\label{lem:pair}
Let $w>0$ and let $\gamma(y)\in[0,\frac\pi4]$ be continuous and piecewise smooth. For $P,U_2$ that vanish at both ends let $\mathcal B$ be the real part of the integral of \eqref{eq:tp} times $-e^{i\gamma}\overline P$ plus \eqref{eq:tu} times $-we^{i\gamma}\overline{U_2}$, without the terms with $W$ and $U_a$,
all other terms brought to the left. Then $\mathcal B\ge\int\Lambda\,(|P|^2+w|U_2|^2)\,dy$ with
\[
  \Lambda=T\cos\gamma+h\sin\gamma-\tfrac12w^{1/2}|h|-4qp-2w^{-1/2}qp-\frac{\gamma'^2+q^2}{\cos\gamma}-(1+\tfrac12w^{1/2})\,g_0z.
\]
If $\gamma=\frac\pi4$ and $w=1$, then also $2^{1/2}\mathcal B\ge\int\bigl(T+h-2q+q^2-2^{-1/2}|h-4qp|-1.708\,g_0z\bigr)(|P|^2+|U_2|^2)\,dy$.
\end{lemma}
\begin{proof}
After integration by parts the terms of second and first order for $P$ are $4e^{i\gamma}|EP|^2+4e^{i\gamma}(i\gamma'-q)\,EP\,\overline P$, and for $U_2$ the same with $+q$. The real part of the first is $4\cos\gamma|EP|^2$. It pays for the second at the price $(\gamma'^2+q^2)|P|^2/\cos\gamma$. The coupling terms are at most $(w|h|+wg_0z+4qp)|P||U_2|$, and the diagonal loses $g_0z\cos\gamma$. This gives $\Lambda$.
For constant $\gamma=\frac\pi4$ put $S=EP\,\overline P$. Then $2^{1/2}\operatorname{Re}(e^{i\pi/4}S)=\operatorname{Re}S-\operatorname{Im}S$, the real part is a derivative, $-\int4q\operatorname{Re}S=2\int qp|P|^2$ since $Eq=qp$, and $4q|\operatorname{Im}S|\le4|EP|^2+q^2|P|^2$. For $U_2$ the signs of the $q$-terms are reversed and the term $-4qp$ is absent, so the result
is the same, $T+h-2q+q^2$. The coupling is $2^{1/2}(4qp-h)\operatorname{Re}(e^{i\pi/4}U_2\overline P)$, and one more term of modulus at most $2^{1/2}g_0z|P||U_2|$.
\end{proof}

\emph{The loop through $W$.} Let $\Lambda>0$ denote the weight that is used, $X^2=\int\Lambda(|P|^2+w|U_2|^2)$, $Q[W]^2=\int(4|EW|^2/T+|W|^2)$ and
\[
  C_1=\sup\frac{zp}{\Lambda^{1/2}},\qquad C_2=\sup\frac{z}{T\Lambda^{1/2}} .
\]
Equation \eqref{eq:tw} times $-\overline W/T$ has no first-order terms, because $E(1/T)=-q/T$. With $|U_2-P|\le(1+w^{-1})^{1/2}(|P|^2+w|U_2|^2)^{1/2}$ it gives $Q[W_2]\le(1+w^{-1})^{1/2}C_2X$. The terms with $W$ in the pair cost at most $4(1+w)^{1/2}C_1Q[W]X$. So
\begin{equation}\label{eq:tloop}
  X\le4(1+w)^{1/2}C_1\bigl(Q[W_a]+(1+w^{-1})^{1/2}C_2X\bigr)+S,\qquad S^2=\int(4qp)^2\frac{|U_a|^2}\Lambda\,dy .
\end{equation}
From $|W_a|\le\frac12(T_1t)^{1/2}Q[W_a]$ and $z/T\le Y/T_1$, $T_1=K^2$, we get $Q[W_a]\le\frac{Y}{2K}\int t^{1/2}|U_a|\,dt\le\frac Y{2K}\mathcal I(\tfrac12,0,1)M^{-3/2}$.
For $S$ let $\Lambda\ge c_\Lambda(T+h)$ and $E\log(T+h)\le j$ for $z\ge Y/e$. Then $T+h\ge M^2e^{-jt}$ there, and $4qp\le1$ gives
\begin{equation}\label{eq:tS}
  S\le\bigl(\mathcal I(0,j,2)/c_\Lambda\bigr)^{1/2}M^{-3/2} .
\end{equation}

\emph{The wall function.} Green's formula with \eqref{eq:tw} and $\psi$ is exact: $D=\frac{T_1}{2Y}\int\frac zT\psi(U-P)\,dy$, and $D_a$ is the same integral with $U_a$. Hence
\begin{equation}\label{eq:tD}
  M|D-D_a|\le\frac M{2Y}(1+w^{-1})^{1/2}X\Bigl(\int\frac{T_1^2z^2\psi^2}{T^2\Lambda}\,dy\Bigr)^{1/2} .
\end{equation}

\emph{Case (a).} $\gamma=\frac\pi4$, $w=1$; the second form of the lemma is divided by $2^{1/2}$. As $h\ge0$, the bracket without $g_0$ is at least $(1-2^{-1/2})(T+h)$, and $T+h\ge n^2+z^2\ge26\,z$. So the bracket is at least $0.2916\,(T+h)$, and in \eqref{eq:tS} $c_\Lambda=2^{-1/2}\cdot0.2916$. In this case and the next $c\le1.02$ in Lemma~\ref{lem:decay} and $j=2.04$. We have $zp\le(T+h)^{1/2}$ and $z/(T(T+h)^{1/2})\le n^{-2}$. The gain, the factor of $X$ on the right of \eqref{eq:tloop}, is at most $8\cdot2^{1/2}\cdot169^{-1}/0.2916<0.230$.
In \eqref{eq:tD} $T_1z/T\le Y$, $\psi^2\le e^{-nt}$ and $T+h\ge M^2e^{-2t}$. The result is $M|D-D_a|\le0.106\cdot0.77$ for $n=13$, and less for larger $n$.

\emph{Case (b).} The same weights. Now $h\ge-0.03\,T$ and $T+h\ge0.97\,k_*z\ge9.7\,z$, and the bracket is at least $c_b(T+h)$ with $c_b=0.154$ for $n=1$ and $c_b=0.289$ for $n\ge2$, so $c_\Lambda=2^{-1/2}c_b$. To see this, divide the bracket without $g_0$ by $T+h$. The quotient increases with $h$ up to $h=4qp$ and is monotone beyond, so it is at least the smallest of its values at $h=-0.03\,T$ and at $h=4qp$ and of its limit $1-2^{-1/2}$. With $T^{-1}=(1-q)/n^2$ the two values are bounded by suprema over $q\in[0,1]$, which are taken on cells, and the term with $g_0$ costs at most $1.708\,g_0/9.7$. With $\sup_\zeta\zeta(n^2+\zeta)^{-3/2}=2/(27^{1/2}n)$ the product $C_1C_2$ is of order $k_*^{-2}$ and the gain at most $0.113$.
In \eqref{eq:tD} we use $\psi^2\le(T/T_1)(z/Y)^{1/2}$ (Lemma~\ref{lem:weight}) and $T+h\ge z(z+k_*-\Lambda_*)$, so the last integral is at most $2^{1/2}c_b^{-1}Y^{1/2}\pi(k_*-\Lambda_*)^{-1/2}$. The ratio to $0.77$ is at most $0.035$ for $n=1$ and $0.152$ for $n\le12$.

\emph{Case (c).} Here $h$ reaches $-\Lambda_*^2/4$, and a constant phase would lose that. Take $\gamma=0$ for $z\le\Lambda_*$, where the multiplier is real and the sign of $h$ does not matter, $\gamma=\frac\pi4\log(z/\Lambda_*)/\log\frac32$ for $\Lambda_*\le z\le\frac32\Lambda_*$, and $\gamma=\frac\pi4$ beyond, with $w=0.4$.
$\Lambda$ increases with $T$, so $k_*=0$ is the worst case for $C_1$ and $C_2$. The term with $g_0$ is at most $0.001\,z^2+0.147$. With this bound, in $\tau=z/\Lambda_*$ the quotient $z^2/\Lambda$ increases with $\Lambda_*$ and decreases with $n$, so $n=12$, $\Lambda_*=24$ remains, one supremum over $\tau$. The program takes $T=n^2$ and for all first-order terms together the upper bound $1+\frac12w^{-1/2}+2^{1/2}\bigl((\pi/(4\log\frac32))^2+1\bigr)<8.52$, which holds for every $q\in[0,1]$. It gives $\Lambda\ge89.6$ and a gain of at most $0.398$.

For $z\ge\frac32\Lambda_*$ we have $z^2\le3h$, and $\frac12w^{1/2}T>45$ is more than the $8.52+0.147$ that the first-order terms and $g_0$ can cost. So $\Lambda\ge(2^{-1/2}-\frac12w^{1/2}-0.003)(T+h)\ge0.387\,(T+h)$ there. Moreover $E\log(T+h)\le1+\varkappa\le4$. As $Y/e>\frac32\Lambda_*$, \eqref{eq:tS} holds with $c_\Lambda=0.387$ and $j=4$, and in Lemma~\ref{lem:decay} $c\le1.22$. The integral in \eqref{eq:tD} is split at $\frac32\Lambda_*$. With $T_1z/T\le Y$ and $\psi^2\le(z/Y)^n$ it is at most
\[
  Y^2\Bigl(\frac1{0.387\,(n-4)M^2}+\frac1{89.6\,n}\Bigl(\frac{3\Lambda_*}{2Y}\Bigr)^n\Bigr),\qquad M^2\ge Y(Y-\Lambda_*).
\]
All bounds are largest at $n=12$, $\Lambda_*=24$, $Y=316$. The ratio is at most $0.170$. \qed

\subsection{Waves faster than the flow: proof of Proposition~\ref{prop:negative}}
For small $n$ the damping by $T$ is too weak near the axis. But for $\Lambda_*<0$ we have $\eta>0$ in the whole pipe, and one can use the unknown $P=U-W_1+\frac{4n^2}{T(\eta-ig_0)}W$, for which the source is one order smaller. With $N=U-P$ and $Z=-8E(W/(\eta-ig_0))$ the system is \eqref{eq:fw}--\eqref{eq:fp} with $z$ and $\eta$ in place of $x$ and $x-\lambda$, that is with $G=4n^2z/(T(\eta-ig_0))$ and $b=-iz(\eta-ig_0)$. Note that $|\eta-ig_0|\ge\eta$ and $\operatorname{Re}(\eta-ig_0)^{-1}\ge(1-g_0^2/\eta^2)/\eta$. Put $\ell=-\Lambda_*$, so $\varkappa\in[0,1)$ and $h=\varkappa\ell^2/(1-\varkappa)^2$.

\emph{Weights.} $W$ gets the weight $1/\eta$ and the pair the weight $\eta^3$. Then $E\log\eta^3=3\varkappa$ vanishes at the axis. With the phase $\frac\pi4$ and the integration by parts of Lemma~\ref{lem:pair} the pair is bounded below by $2^{-1/2}\int\eta^3(a_P|P|^2+wa_U|U|^2)$ minus the coupling, where
\begin{align*}
  a_P&=T-2qp+h-6\varkappa(1-\varkappa)-(3\varkappa-q)(9\varkappa-q),\\
  a_U&=T-2qp+h-6\varkappa(1-\varkappa)-(3\varkappa+q)(9\varkappa+q).
\end{align*}
The form is at least $c_0\int\eta^3h(|P|^2+w|U|^2)$ if the matrix with diagonal $a_P-2^{1/2}c_0h-\epsilon h$, $a_U-2^{1/2}c_0h-\epsilon h$ and off-diagonal entry $(2w)^{-1/2}(wh-4qp+\epsilon'wh)$ is non-negative for all $\varkappa\in[0,1)$, $q\in[0,1)$ and all complex $\epsilon'$ with $|\epsilon'|\le\epsilon$. Here $\epsilon=\mathfrak d/(316.2\,\ell)$ takes care of $g_0z=(g_0/\eta)h$. At fixed $\varkappa$, $q$ and $\epsilon'$ the matrix increases with $n$. It also increases with $\ell$, that is with $h$, because $c_0\le2^{-1/2}(1-\epsilon)-\frac12w^{1/2}(1+\epsilon)$ in all cases of the table below, where the right side is at least $0.351$ for $n=1$ and $0.409$ for $n=2,3$,
so three cases in two variables remain, $n=1$ with $\ell=10$, and $n=2,3$ with $\ell=8$.

\emph{The loop.} Let $X^2=\int\eta^3h(|P|^2+w|U_2|^2)$, $Q^2=\int(4|EV|^2/T+A|V|^2)$ with $V=\eta^{-1/2}W$, $A=1-\varkappa^2/T+4n^2\varkappa(1-\epsilon^2)/T^2$, and $B_w=(1+w^{-1})^{1/2}$. As above, with
\[
  q_1=\frac{B_w}{\ell^2}\sup\frac{(\varkappa(1-\varkappa)^4)^{1/2}}{TA^{1/2}},\qquad C_Z^2=\sup n^4\varkappa\Bigl(\frac1{4T}+\frac{9\varkappa^2}{4T^2A}\Bigr),\qquad c_p=c_0-\frac{4B_w}{\ell^2},
\]
we have $Q\le q_1X$ up to sources, $N$ costs $(4B_w/\ell^2)X^2$ and $Z$ costs $32C_ZQX$. The gain is $32C_Zq_1/c_p$.

\emph{The wall function.} Let $\psi_*$ be the regular solution of the equation for $W$ with $N=0$, $\psi_*(Y)=1$. Then $\delta=E\psi_*/\psi_*-\frac12\beta$ satisfies $E\delta=-\delta(\delta+\beta-q)+n^2\varkappa'/T$ with $\varkappa'=z/(\eta-ig_0)$, $\operatorname{Re}\varkappa'\ge0$ and $|\varkappa'|\le\varkappa$. So $\operatorname{Re}\delta\ge0$ and $|\delta|\le(n-0.1)^{-1}$, hence $|\psi_*|\le\psi$, and
\[
  D-D_a=\frac{T_1}{2Y}\Bigl(\int\frac zT(\psi_*-\psi)U_a\,dy+\int\frac zT\psi_*(U_2-P)\,dy\Bigr).
\]
The first part times $M$ is at most $\mathcal I(1,0,1)/(2(n-0.1)M)$. For the second let $u=n^2/K^2\in(0,1]$. From $|\psi_*|^2\le\psi^2\le(T/T_1)(z/Y)^{1/2}$, $T_1/T\le1/u$ and $\int_0^\infty z^{1/2}(z+\ell)^{-4}dz=\frac{\pi}{16}\ell^{-5/2}$ it is, times $M$, at most
\[
  \frac M{2Y}\,B_w\,X\,\Bigl(\frac\pi{16}\Bigr)^{1/2}\ell^{-5/4}\,Y^{-1/4}\,u^{-1/2} .
\]
Split $U=U_a+U_2$ and $W=W_\#+W_2$, where $W_\#$ is regular at the axis, vanishes at the wall and solves \eqref{eq:fw} with $N=U_a$. (The function $W_a$ of Section~\ref{sec:scalar} would leave a term $GW_a$.) The sources of $X$ are $GU_a$, $4qpU_a$ and $GZ[W_\#]$. With $n^2/T\le ue^t$, $q\le1-u$, $\eta\le1.21\,Y$ and $M\ge Y$ their norms are at most
\[
  4u\,\mathcal I(0,1,2)^{1/2},\qquad4.84\,u(1-u)\,\mathcal I(0,3,2)^{1/2},\qquad32\,C_Z\,\frac{u^{1/2}}{2n}\,Y^{-1}\,\mathcal I(\tfrac12,\tfrac12,1) .
\]
For $t\ge1$ we use $T\ge n^2$ instead: the squares of the weights of $|U_a|$ in the first two norms are at most $16z$ and $4k_*\eta^2/n^2$, and that of the third is at most $z/(n^2\ell^{1/2})$. As $|U_a(Y/e)|\le e^{-64}$, these parts do not matter.
In the product only non-negative powers of $u$ remain, and it falls with $Y$ and with $\ell$; $M/Y\le1.245^{1/2}$ because $\lambda\ge-0.21$. So $Y=316$ and the smallest $\ell$ are the worst case, and the supremum over $u$ is taken on cells. The numbers:
\begin{center}
\begin{tabular}{lcccccccc}
\toprule
$n$ & $\Lambda_*\le$ & $w$ & $c_0$ & $c_p$ & $q_1$ & $C_Z$ & gain & $M|D-D_a|/0.77\le$\\
\midrule
$1$ & $-10$ & $0.5$ & $0.31$ & $0.24$ & $0.0039$ & $0.90$ & $0.47$ & $0.37$\\
$2$ & $-8$ & $0.35$ & $0.38$ & $0.25$ & $0.0020$ & $1.51$ & $0.39$ & $0.43$\\
$\ge3$ & $-8$ & $0.35$ & $0.39$ & $0.26$ & $0.0009$ & $1.98$ & $0.23$ & $0.33$\\
\bottomrule
\end{tabular}
\end{center}
The last row serves for all $n\ge3$. Here $c_p$ is rounded down, the last two columns are rounded up, and $q_1$, $C_Z$ are rounded to the nearest digit. For $n\ge4$ the bound for $n=3$ holds: the first two norms of the sources do not contain $n$, $C_Z/n$ does not grow with $n$, and the gain is at most $1.2\cdot3/n$ times that for $n=3$. \qed

\begin{remark}
The bounds are far from sharp. Of the random points in item~\ref{item:final} of Section~\ref{sec:programs}, $281$ lie in the region of Proposition~\ref{prop:negative} and more than $200$ in that of Proposition~\ref{prop:damping}. There the true $M|D-D_a|$ is at most $0.005\cdot0.77$ and $0.001\cdot0.77$.
\end{remark}

\section{Large \texorpdfstring{$\alpha$}{alpha}: critical point away from the wall}\label{sec:outer}

This section treats regions C, F, G and H of Section~\ref{sec:map}, for all $\sigma=-h_0+i\omega$ with $0\le h_0\le\mathfrak d$. In all of them $U$ is close to the scalar solution $U_a$ of Section~\ref{sec:scalar}. Except for the walls close to the core in region F, where $D\ne0$ follows directly from the core matrix, we show
\begin{equation}\label{eq:want}
  M\,|D-D_a|<0.77,\qquad M^2=K^2+|\omega| ,
\end{equation}
which gives $D(\sigma)\ne0$ by Proposition~\ref{prop:Da}. As before $\lambda=1+\omega/\alpha$ and $s=\omega/L^2$ are real. Put
\[
  \lambda'=\lambda+\frac{ih_0}\alpha,\qquad a=i\alpha(\lambda'-r^2),\qquad 0\le\frac{h_0}\alpha\le5.8\cdot10^{-5} .
\]
The notation is that of Section~\ref{sec:far} with $\lambda'$ in place of $\lambda$: $x=r^2$, $y=\log x$, $E=d/dy$, $q=k^2x/T$, $p=1-q$, $\varkappa=x/(x-\lambda')$, $b=xa$, $G=4n^2x/(T(x-\lambda'))$, $N=U-P$, $Z=-8E(W/(x-\lambda'))$. So the strip costs little: $T$, $\psi$ and $M$ do not contain $h_0$,
and a bound that holds for all complex $\lambda'$ within $\mathfrak d/\alpha$ of an interval of $\lambda$ holds for the whole strip.

\emph{The auxiliary problem.} A solution of \eqref{eq:system} with $W=U=W_1=0$ at the wall satisfies all estimates of this section without the terms that come from $U_a$. In each region the loop then reads $X\le\mathfrak gX$ with $\mathfrak g<1$. So $P=U=0$, hence $N=0$, and $W$ is a multiple of the core flow that vanishes at the wall. Thus $W=0$ on the path and, by analyticity, everywhere, and the auxiliary problem is solvable at $\sigma$. In regions C, G and H this uses two facts that are tested in every cell: $\mathfrak g<1$, and the core flow has no zero on the path up to the wall, because the bound for its logarithmic derivative stays finite. In region F the inequality of Lemma~\ref{lem:outward} without sources gives first $X=0$ and then $Q_W=0$. So $W=U=P=0$ on a whole interval next to the wall, and the solution is zero; for a wall close to the core see the proof of Proposition~\ref{prop:outward}. We do not repeat this.

Let $\psi_*$ be the core flow \eqref{eq:core}, formed with $\lambda'$ and now with $\psi_*=1$ at the wall. Equation \eqref{eq:fw} multiplied by $\psi_*/T$, and $D_1W_a=U_a$ multiplied by $\psi/T$, give the exact formula
\begin{equation}\label{eq:diff}
  D-D_a=\frac{K^2}2\Bigl(\int\frac xT\,(\psi_*-\psi)\,U_a\,dy+\int\frac xT\,\psi_*\,(N-U_a)\,dy\Bigr)
\end{equation}
for $\lambda>1$ on the pipe itself, and for $0<\lambda<1$ on every path from the axis to the wall that passes above $x=\lambda'$, stays in $\operatorname{Re}x>0$ and carries no zero of $\psi_*$. There $W$, $U$, $U_a$ and $\psi$ are analytic, and $\psi_*$ is continued along the path. The first integral is small because $U_a$ lives near the wall, where $\psi_*=\psi$. The second one is small because $P$ is produced by $G$, and $G$ is small at the wall.

\subsection{Critical point beyond the wall}
\begin{proposition}\label{prop:right}
Let $\alpha\ge10^5$, $n\ge1$, $0<K\le L$, $s\ge14$, $\lambda\le1.5$ and $-\mathfrak d\le\operatorname{Re}\sigma\le0$. Then $M|D-D_a|\le0.306\cdot0.77$, and $D(\sigma)\ne0$.
\end{proposition}
\begin{proof}
Here $\lambda>1$, the path is the pipe itself, and Lemma~\ref{lem:coresector} holds up to the wall. We use the scaling of Section~\ref{sec:wall}, $r=1-\varepsilon t$, $\varsigma=s+t-\frac12\varepsilon t^2\ge s$, the measure $d\mu=(r/\tau)dt$, the norms $\|f\|^2=\int|f|^2d\mu$ and $[v]=\||\varsigma|^3v\|$, and $B=1/F_n$. In them $a/L^2=i\varsigma-h_0\varepsilon^2$, and $h_0\varepsilon^2\le\delta_0\varsigma$ with $\delta_0=\mathfrak d\varepsilon^2/s\le1.3\cdot10^{-4}$.

\emph{Step 1, decay of $U_a$.} In these variables $U_a$ satisfies $a(U_a,v)=-U_a'(0)\overline{v(0)}$ with $a(u,v)=\int\bigl(u'\overline{v'}+(Q+i\varsigma-h_0\varepsilon^2)u\overline v\bigr)d\mu$. Let $|u|_a^2=\int(|u'|^2+(Q+\varsigma)|u|^2)d\mu$ and $\theta=\frac13s^{1/2}$. For $\widetilde u=e^{\theta t}U_a$ the form changes by
$\theta\int(u'\overline v-u\overline{v'})d\mu-\theta^2\int u\overline v\,d\mu$. As $\varsigma\ge s$, the two new terms are at most $\frac13$ and $\frac19$ of $|u|_a|v|_a$. For $u=v$ the first is imaginary and the second real, so after multiplication by $e^{-i\pi/4}$ the real part of the form is at least
$2^{-1/2}(\frac59-\delta_0)|\widetilde u|_a^2$. Compare with a function $\zeta$, $\zeta(0)=1$: $|\widetilde u|_a\le2^{1/2}\bigl(\frac{13}9+\delta_0\bigr)\bigl(\frac59-\delta_0\bigr)^{-1}|\zeta|_a$. With $\zeta=\psi e^{-s^{1/2}t}$ this gives
\[
  \int\varsigma\,|e^{\theta t}U_a|^2d\mu\le A:=13.53\Bigl(s^{1/2}+\kappa+0.6\,\varepsilon+\frac1{4s}\Bigr).
\]
Hence $\|\varsigma^jU_a\|^2\le s^{2j-1}A$ for $j=1,2$, and $\omega_1:=\int t|U_a|dt\le(7.09\,A\,s^{-5/2})^{1/2}$. Near the axis, where $\tau/r$ is not integrable, we use $|U_a|\le3.59\,\psi\le3.59\,r$ on a piece that contributes less than $4\cdot10^{-15}$. The factor is $\zeta_1/\sin\zeta_1$ with $\zeta_1=\mathfrak d^{1/2}$: by the proof of Proposition~\ref{prop:Da} $E\log|U_a/\psi|\ge-\frac12(1-\zeta\cot\zeta)=-E\log(\zeta/\sin\zeta)$ with $\zeta=\mathfrak d^{1/2}r$.

\emph{Step 2, the two integrals.} By Lemma~\ref{lem:coresector} $|h/h(1)-1|\le(\varsigma/s)^{1/(n+1)}-1\le t/((n+1)s)$, so the first part of \eqref{eq:diff} is at most $\varepsilon\,\omega_1/((n+1)s)$. With $|\psi_*|\le B\psi$, $\psi^2/\tau\le r$ and Cauchy--Schwarz, the second part is at most $\varepsilon B(5s^5)^{-1/2}[N_2]$,
where $N_2=N-U_a$.

\emph{Step 3, the loop.} $P$ solves \eqref{eq:fp}, and $U-U_a=N_2+P$ solves \eqref{eq:fu} with zero at the wall. We apply Lemma~\ref{lem:pathenergy} on the real axis to the two equations one after the other, but with the fixed phase $\gamma=-45^\circ$ that belongs to $h_0=0$, so that $\cos d=2^{-1/2}$ and $\dot\gamma=0$. The rest $-h_0x$ of $b=i\alpha x(\lambda-x)-h_0x$ is a perturbation: $h_0\le\delta_0\alpha(\lambda-x)$, so $\operatorname{Re}(e^{i\gamma}b)\ge2^{-1/2}(1-\delta_0)\,\alpha x(\lambda-x)$ in the diagonal, and $|b|\le(1+\delta_0)\,\alpha x(\lambda-x)$ in the source $bP$ of the second equation. This gives $[N_2]\le(1+(1+\delta_0)c^{-1})[P]$ and
\[
  c\,[P]\le2\varepsilon(sA)^{1/2}+4\varepsilon^2(s^3A)^{1/2}+2\varepsilon\Bigl\|\varsigma\frac\nu\tau Z_\#\Bigr\|+\bigl(\delta+2\varepsilon(B^2w_P\Phi_0+z_3)\bigr)[N_2],
\]
\[
  c=2^{-1/2}\Bigl(1-\max\Bigl(\frac{(5/s+8\varepsilon)^2}{2s},\ \frac{(2.5/\varsigma_1+2\kappa/n)^2}{2\varsigma_1}\Bigr)-\delta_0\Bigr),\qquad\varsigma_1=s+\tfrac38L .
\]
As $s\ge14$, $\varepsilon\le1/58.48$, $L\ge58.48$ and $\kappa\le1\le n$, we have $c\ge0.66$. Here $\delta$ and the numbers $w_P,\Phi_0,z_3$ are those of the closed form at the end of Section~\ref{sec:far}, with $\chi=0$, $|r_e|=1$ and $\varsigma_e=s$: the wall takes the place of the end of the ray, and $w(t_e)=0$. The second term belongs to $4qpU_a$. It uses $\nu(1-\nu)/\tau^2\le1/(4r^2)\le1$, which holds for $r\ge\frac12$. For $r<\frac12$ this quotient is at most $k^2/n^2\le L^2$, while $t\ge\frac12L\ge29$ and
$e^{-2\theta t}\le e^{-L\theta}<10^{-31}$, so that part is negligible. $Z_\#$ belongs to $W_\#$, the solution of $(D_1+g)W_\#=U_a$ that is regular at the axis and vanishes at the wall, and
$\|\varsigma\frac\nu\tau Z_\#\|\le B^2\omega_1(2.27\,n\varepsilon^{1/2}+3s^{-1/2})+1.03\,B\,(A/s)^{1/2}/\theta$.

\emph{Step 4, numbers.} All terms, divided by $\varepsilon$, increase with $\varepsilon$. So a cell in $(n,\kappa,s)$ that holds for one $\varepsilon$ holds for all smaller ones. We take $\varepsilon=\min(1/58.48,\,\frac14s_-^{-1})$ with the lower end $s_-$ of the cell in $s$: the first number is the largest $\varepsilon$ for $\alpha\ge10^5$, the second one for $\lambda\le1.5$. The cells in $n$ are $1$, $2$, $3$, $4$ to $5$, $6$ to $9$, $10$ to $20$, $21$ to $100$ and $n\ge101$. The bounds fall with $n$, so its smallest value is taken, except in $n\varepsilon^{1/2}$.
For this we take the smaller one of its value at the upper end of the cell and $\kappa\varepsilon^{-1/2}$, since $n\le K=\kappa/\varepsilon$. It appears only with a factor $\varepsilon$, and $\varepsilon\cdot\kappa\varepsilon^{-1/2}$ increases with $\varepsilon$ too. So the last cell covers all $n\ge101$. On $12{,}000$ cells up to $s=2.1\cdot10^4$ the largest ratio is $0.306$, at $n=1$, $\kappa=1$, $s=14$.
Beyond them $\lambda\le1.5$ gives $\varepsilon\le\frac14s^{-1}$, every term is a constant times a negative power of $s$, and the ratio falls.
\end{proof}

\subsection{Critical point near the axis: outward from the core}\label{sec:outward}
Now let $\Lambda_*\le130$. As in Section~\ref{sec:corematrix} we use $z=r^2\sqrt\alpha$, in which the core does not know $\alpha$, multiply $W$ by $\sqrt\alpha$ and put $Y=\sqrt\alpha$, $\eta=z-\Lambda_*$, $\varkappa=z/\eta$. Further let
\[
  g_0=\frac{h_0}Y\le0.0184,\qquad \eta'=\eta-ig_0,\qquad d_0=\frac{g_0}{\eta(z_1)}\le4.6\cdot10^{-4} .
\]
Equations \eqref{eq:fw}--\eqref{eq:fp} hold with $x$ replaced by $z$, $G=4n^2z/(T\eta')$, $b=-iz\eta'$ and $Z=-8E(W/\eta')$. All weights keep the real $\eta$, and $|\eta'|\ge\eta$.
The idea is to start at a point $z_1$ behind the critical point, where the core matrix is known from Section~\ref{sec:core}, and to show that everything outside is coercive.

Let $w=0.35$, $B_w=(1+w^{-1})^{1/2}$, and let the weight be $\varrho=z^{-j}$ if $\Lambda_*\ge0$ and $\varrho=\eta^{-j}$ if $\Lambda_*<0$, with $j=1.8$ for $n=1$ and $j=2$ for $n\ge2$. Put $\pi_\varrho=-E\log\varrho$, $A_T=1-\pi_\varrho^2/T+4n^2\varkappa(1-d_0^2)/T^2$, and with integrals from $z_1$ to the wall
\[
  Q_W^2=\int\Bigl(\frac4T\bigl|E(\varrho^{1/2}W)\bigr|^2+A_T\,\varrho|W|^2\Bigr)dy,\qquad X^2=\int\eta^6\varrho\,(|P|^2+w|U|^2)\,dy .
\]
Let $\eta_1=\eta(z_1)$, $l_0=\sup|E\log(\eta^5\varrho/z)|$ and
\begin{gather*}
  q_1=B_w\sup\frac{\varkappa}{\eta^2TA_T^{1/2}},\qquad C_Z^2=\sup n^4\Bigl(\frac1{4T}+\frac{(\varkappa+\frac12\pi_\varrho)^2}{T^2A_T}\Bigr),\\
  c_p=2^{-1/2}(1-d_0)-\tfrac12w^{1/2}(1+d_0)-\frac{2^{1/2}(l_0+1)^2}{z_1\eta_1}-\frac{4B_w}{\eta_1^2} .
\end{gather*}

\begin{lemma}\label{lem:outward}
Suppose $z_1\eta_1\ge1600$ and $c_p>0$. Let $\mathcal A>0$ be a number with $\mathfrak g:=(\mathcal Aq_1+32\,C_Z)^2/(4\mathcal Ac_p)<1$, and let
\begin{equation}\label{eq:boundaryform}
  \mathcal B(W,U,P)=\mathcal A\operatorname{Re}\bigl(EW\,\overline W\bigr)+\frac{\eta_1^5T}{z_1}\operatorname{Re}\Bigl(e^{i\pi/4}\bigl(EP\,\overline P+w\,EU\,\overline U\bigr)\Bigr)
\end{equation}
be non-negative at $z_1$ on the solutions that are regular at the axis. Then a solution that vanishes at the wall $Y>z_1$ and has sources only in $z\ge z_1$ satisfies there
\[
  \mathcal A\,Q_W^2+c_pX^2-(\mathcal Aq_1+32\,C_Z)\,Q_WX\le\text{(terms linear in the sources)},
\]
and the left side is at least $(1-\mathfrak g)c_pX^2$.
\end{lemma}
\begin{proof}
\emph{$W$.} Multiply \eqref{eq:fw} by $-\varrho\overline W/T$. As $E(1/T)=-q/T$, the first-order terms with $q$ cancel, and $|EW|^2-\pi_\varrho\operatorname{Re}(EW\,\overline W)=\varrho^{-1}|E(\varrho^{1/2}W)|^2-\frac14\pi_\varrho^2|W|^2$ for any $\varrho$. The real part of $G$ is $4n^2\varkappa/(T(1+g_0^2/\eta^2))\ge4n^2\varkappa(1-d_0^2)/T$. With $|N|\le B_w(|P|^2+w|U|^2)^{1/2}$ the result is
$Q_W^2+\frac{4\varrho}T\operatorname{Re}(EW\,\overline W)|_{z_1}\le q_1XQ_W$.

\emph{The pair.} This is Lemma~\ref{lem:pathenergy} on the real axis with $\mu=\eta^5\varrho/z$, now with boundary terms at $z_1$. We take $\gamma=45^\circ$, the value for $g_0=0$. As $b=-iz\eta-g_0z$ and $g_0\le d_0\eta$, the diagonal is $2^{-1/2}(z\eta-g_0z)\ge2^{-1/2}(1-d_0)z\eta$, and the coupling gets at most $w^{1/2}d_0z\eta$ more. Moreover $\mu z\eta=\eta^6\varrho$. The parts of the coupling subtract, $|wz\eta-4qp|\le wz\eta$, because $4qp\le1\le2wz\eta$. In the source $GN$ costs
$4B_w\eta_1^{-2}X^2$. For $GZ$ all powers of $\eta$ cancel, $|Z|\le\frac8\eta(|EW|+\varkappa|W|)$ and
\[
  \int\frac{\mu^2|G|^2|Z|^2}{\eta^6\varrho}\,dy\le1024\int\frac{n^4}{T^2}\,\varrho\,(|EW|+\varkappa|W|)^2dy\le(32\,C_ZQ_W)^2 .
\]
So $c_pX^2+4\mu\operatorname{Re}\bigl(e^{i\pi/4}(EP\,\overline P+wEU\,\overline U)\bigr)|_{z_1}\le32\,C_ZQ_WX$.

\emph{Sum.} Add $\mathcal A$ times the first inequality. The boundary terms are $4\varrho T^{-1}\mathcal B\ge0$. Finally $\mathcal AQ_W^2-(\mathcal Aq_1+32C_Z)Q_WX\ge-\mathfrak gc_pX^2$.
\end{proof}
In the lemma $q_1$ and $C_Z$ may be replaced by upper bounds and $c_p$ by a positive lower bound. We use bounds that hold for all $k_*\ge0$ and a whole interval of $\Lambda_*$, and for $\mathcal A$ one number for this interval, the quotient $32\,C_Z/q_1$ of the bounds for $g_0=0$. Let $z_1=\max(\Lambda_+,0)/0.6+40$, where $\Lambda_+$ is the upper end of the interval. Then $\eta_1\ge40$ and $\varkappa\le2.5$ for $z\ge z_1$, so $l_0\le5\cdot2.5-2.8=9.7$ and $c_p>0.410-2^{1/2}\cdot10.7^2/1600-8/1600>0.3$ in all cases. The gain $\mathfrak g$ is at most $0.15$ for $n=1$, $0.06$ for $n=2$ and $0.03$ for $n\ge3$, for all $k_*\ge0$ and all $\Lambda_*$ of Proposition~\ref{prop:corematrix}, because $T$ enters only through $T\ge n^2$.

\emph{What the core has to satisfy.} Let $\widetilde R$ be the matrix with $(EW,EU,EP)=\widetilde R\,(W,U,P)$ at $z_1$ for the regular solutions, $\varrho_1=\frac12(T+z_1\eta_1)^{1/2}$ and $\beta=2E\psi/\psi$ at $z_1$. Proposition~\ref{prop:corematrix} provides:
\begin{enumerate}
\item[(R1)] the form \eqref{eq:boundaryform} with this number $\mathcal A$, scaled to unit diagonal, has no eigenvalue below $0.1$;
\item[(R2)] $|\widetilde R_{WW}-\frac12\beta|\le3$ and $\operatorname{Re}\widetilde R_{WW}\ge0.88\cdot\frac12\beta$;
\item[(R3)] $|\widetilde R_{UU}|$ and $|\widetilde R_{PU}|$ are at most $2\varrho_1$, $|\widetilde R_{WU}|$ and $|\widetilde R_{WP}|$ at most $2\varrho_1/\eta_1$, and $\operatorname{Re}(e^{i\pi/4}\widetilde R_{PP})\ge\frac12\varrho_1$ and $\operatorname{Re}(e^{i\pi/4}\widetilde R_{UU})\ge\frac12\varrho_1$;
\item[(R4)] $\eta_1^5T^{1/2}z_1^{-1}\bigl(|\widetilde R_{PW}|^2/\varrho_P+w|\widetilde R_{UW}|^2/\varrho_U\bigr)\le60\,n^2$, where $\varrho_P,\varrho_U$ are the two real parts in \textup{(R3)};
\item[(R5)] if $z_1+60>316$, then $\widetilde R_{WU}\ne0$ for $316\le z\le z_1+60$.
\end{enumerate}

\begin{proposition}\label{prop:outward}
Let $0<K\le L$. In region F, that is for $n\le12$, $\mathcal Q\le150$, $k_*\le100$, $\Lambda_*\le130$ and $\Lambda_*\ge-10$ \textup{(}$n=1$\textup{)}, $\Lambda_*\ge-8$ \textup{(}$n\ge2$\textup{)}, the auxiliary problem is solvable at $\sigma$ and $D(\sigma)\ne0$ for all $\alpha\ge10^5$ and $-\mathfrak d\le\operatorname{Re}\sigma\le0$.
\end{proposition}
\begin{proof}
If the wall lies at $Y\le z_1+60$, use (R5): at the wall $W=P=0$ and $U=1$, so $D$ is $2/Y$ times the entry $R_{WU}$, which is $\widetilde R_{WU}$. If $W=U=P=0$ there, then also $EW=EU=EP=0$, because $\widetilde R$ is finite, and the solution is zero. Let $Y\ge\max(316,z_1+60)$ and $t=\log(Y/z)$.

Here $\lambda\le130/\sqrt\alpha\le0.412$ and therefore $s\le-17$, so Proposition~\ref{prop:Da} gives $M|D_a|\ge0.77$.

\emph{Step 1.} The proof of Lemma~\ref{lem:decay} works for $\Lambda_*\le130$, with $z_b$ between $\max(\Lambda_*,0)+6$ and $\max(\Lambda_*,0)+34$ for every interval of $\Lambda_*$ and with two changes. The bound for $|\operatorname{Im}m|$ at $z_b$ gets the factor $(\zeta_0/\sin\zeta_0)^2$ of \eqref{eq:axisbounds}, which is at most $3.1$ there. And as $z_1$ may lie beyond $Y/e$, $-\frac12$ is replaced by the smaller one of $-\frac12$ and $0.19-\frac12(1-\zeta_0\cot\zeta_0)$, from \eqref{eq:remlow}, as lower bound of $\operatorname{Re}(m-q)$. It gives for all $z\ge z_1$
\[
  |U_a|\le\exp\bigl(-\gamma_0M(1-e^{-ct})/c\bigr),\qquad \bigl|EU_a/U_a-\tfrac12(T-iz\eta)^{1/2}\bigr|\le0.06\cdot\tfrac12|T-iz\eta|^{1/2} .
\]
The start value is at most $0.0403$ on all intervals of $\Lambda_*$ used. For $z<z_1$ the first bound in \eqref{eq:axisbounds} gives $|U_a(z)|\le\mathfrak f\,|U_a(z_1)|$ with $\mathfrak f=\zeta_1/\sin\zeta_1\le2.63$, $\zeta_1^2=\mathfrak dz_1/Y$.

\emph{Step 2, comparison flow.} On $[z_1,Y]$ let $\psi_\#$ solve $(D_1+g)\psi_\#=0$ with $\psi_\#(Y)=1$, and $W_\#$ solve $(D_1+g)W_\#=U_a$ with $W_\#(Y)=0$, both with the logarithmic derivative $m_1=\widetilde R_{WW}$ at $z_1$. The difference $\delta=E\psi_\#/\psi_\#-\frac12\beta$ obeys
$E\delta=-\delta(\delta+\beta-q)+n^2\varkappa'/T$, where $\varkappa'=z/\eta'$ has a positive real part and $|\varkappa'|\le\varkappa$. If $\operatorname{Re}\delta\ge0$ at $z_1$, it stays so and $|\psi_\#|\le\psi$. Otherwise put $a=-\operatorname{Re}\delta$ and $u=a/\beta$. As long as $a>0$ we have $Ea\le-(\beta-q)a+a^2$, and with $2E\beta=T-\beta^2+2q\beta$ this gives
$Eu\le-\beta u\,\bigl(\frac12(1+T/\beta^2)-u\bigr)$. By Lemma~\ref{lem:sector}(iii) $\beta/T^{1/2}\le1+(\frac12q+0.1)T^{-1/2}\le1+0.4/2.5^{1/2}$, with the largest value at $n=1$, $T=2.5$, so $\frac12(1+T/\beta^2)\ge0.818$. \textup{(R2)} gives $u\le0.06$ at $z_1$. So $u$ falls, $\int a\,dy=\int\beta u\,dy\le\log\frac{0.818}{0.818-0.06}<\log1.08$, and
$|\psi_\#|\le1.08\,\psi$. In both cases $T(\beta-q+\operatorname{Re}\delta)\ge0.94\,T^{3/2}-qT\ge0.94\,n^3$, because $qT=T-n^2$. So $|\delta|$ falls where it is larger than $n^2\varkappa/(0.94\,n^3)$, and $|\delta|\le\Delta:=\max(3,1.07\sup\varkappa/(n-0.1))$. Hence $|\psi_\#-\psi|\le1.08\,\Delta\,t\,\psi$. The first part of the proof of Lemma~\ref{lem:outward}, applied to $W_\#$, gives
\[
  Q_W[W_\#]\le X_a:=\frac{Y\varrho(Y)^{1/2}}{2K}\int t^{1/2}e^t|U_a|\,dt,\qquad |W_\#(z_1)|^2\le\frac{X_a^2\,T(z_1)^{1/2}}{0.88\cdot8\,\varrho(z_1)} .
\]

\emph{Step 3, remainder.} $(W_2,U_2,P)=(W-W_\#,U-U_a,P)$ vanishes at the wall and solves \eqref{eq:fw} and \eqref{eq:fu} without sources and \eqref{eq:fp} with the additional source $4qpU_a+G(U_a+Z_\#)$. At $z_1$ its derivatives are $\widetilde R\,(W_2,U_2,P)$ plus multiples of $W_\#(z_1)$ and $U_a(z_1)$, bounded with
\textup{(R3)} and \textup{(R4)}. Half of the margin in \textup{(R1)} pays for them at a price $\mathcal D$ quadratic in these two values. Lemma~\ref{lem:outward} gives
\[
  X\le\frac{S}{(1-\mathfrak g)c_p}+\Bigl(\frac{\mathcal D}{(1-\mathfrak g)c_p}\Bigr)^{1/2},
\]
\[
  S=4\Bigl(\int\frac{n^4}{T^2}\eta^2\varrho|U_a|^2dy\Bigr)^{1/2}+\Bigl(\int(4qp)^2\frac{\eta^4\varrho}{z^2}|U_a|^2dy\Bigr)^{1/2}+32\,C_ZX_a ,
\]
and the other half bounds $|P|$ and $|U_2|$ at $z_1$ by
\[
  \frac{0.2\,\varrho(z_1)\,\eta_1^5}{z_1}\bigl(\varrho_P|P|^2+w\varrho_U|U_2|^2\bigr)\Big|_{z_1}\le\frac{S^2}{4(1-\mathfrak g)c_p}+\mathcal D .
\]
The price is the sum of the squares of the cross terms, each divided by twice its share $0.1$ of the diagonal. With $\operatorname{Re}\widetilde R_{WW}\ge0.88\cdot\frac n2$, \textup{(R3)}, \textup{(R4)}, $|EU_a/U_a|\le2\varrho_1$ and the bound for $|W_\#(z_1)|$ it is
\[
  \mathcal D=\frac{60\,n^2X_a^2}{2\cdot0.1\cdot0.88}+\varrho(z_1)\Bigl(\frac{4\mathcal A}{0.1\cdot0.88\,n^3}\Bigl(\frac{2\varrho_1}{\eta_1}\Bigr)^2+\frac{4\,\eta_1^5}{0.1\,z_1}\,(4+16w)\,\frac{\varrho_1}{0.5}\Bigr)|U_a(z_1)|^2 .
\]

\emph{Step 4, $D$.} Green's formula on $[z_1,Y]$ with $\psi_\#$, and on the whole pipe with $\psi$ for $D_a$, gives with $N_2=U_2-P$
\begin{multline*}
  D-D_a=\frac{K^2}{2Y}\Bigl(\int_{z_1}^{Y}\frac zT(\psi_\#-\psi)U_a\,dy+\int_{z_1}^{Y}\frac zT\psi_\#N_2\,dy-\int_0^{z_1}\frac zT\psi U_a\,dy\\
  +\frac{4\psi_\#}{T}\bigl(\widetilde R_{WU}U+\widetilde R_{WP}P\bigr)\Big|_{z_1}\Bigr).
\end{multline*}
Times $M$, the four terms are at most
\begin{gather*}
  \tfrac{1.08}2M\Delta\int t|U_a|dt,\qquad \frac{1.08\,M}{2Y}K^2J\,B_wX,\qquad \mathfrak f\,M|U_a(z_1)|,\\
  \frac{2.16\,M}{Y}\Bigl(\frac{K^2}{T}\Bigr)^{1/2}\Bigl(\frac{z_1}Y\Bigr)^{1/4}\frac{2\varrho_1}{\eta_1}\bigl(|P|+|U_2|+|U_a|\bigr)\Big|_{z_1}
\end{gather*}
with $K^4J^2=\int\min\bigl(\frac{K^2}T(\frac zY)^{1/2},\frac{K^4}{T^2}(\frac zY)^n\bigr)\frac{z^2}{\eta^6\varrho}dy$, because $\psi^2/T\le K^{-2}(z/Y)^{1/2}$ by Lemma~\ref{lem:weight} and $\beta\ge n$.

\emph{Step 5, numbers.} For $z_1$ and $\mathcal A$ as in the $968$ intervals of $\Lambda_*$ of Section~\ref{sec:core} and $120{,}032$ cells in $(Y,q(Y))$ with $Y\le10^6$ the sum divided by $0.77$ is at most $0.183$, at $n=1$, $15\le\Lambda_*\le16$, $Y=316$. In a cell every factor is taken at its worst end of the ranges of $\Lambda_*$, $Y$ and $q(Y)$. From cell to cell $Y$ grows by the factor $1.3$, and $q(Y)$ has the edges $0$, $0.4$, $0.75$, $0.94$ and $1$, so all $K\le L$ are covered. The integrals over $t$ and $y$ are upper sums, with every factor of the integrand at its worst end of each step. All $Y\ge10^6$ are treated at once. As $k_*\le100$, $n^2\le T(z_1)\le n^2+100z_1$, which does not depend on $Y$, and $K^2/T\le Y/z$. In $J$ we take the first number in the minimum and integrate to infinity, $K^4J^2\le Y^{1/2}\int_{z_1}^\infty z^{3/2}\eta^{-6}\varrho^{-1}dy$.
In the integrals of $|U_a|$ and $|U_a|^2$ over $t$ we have $1-e^{-ct}\ge(1-0.005\,c)\,ct$ for $t\le0.01$, which leaves Gamma integrals, and the part with $t\ge0.01$ is below $e^{-3000}$. Now every term is a constant times a power of $Y$ or falls faster: the first one is of order $Y^{-1}$, the second and the fourth are of order $Y^{-0.15}$ for $n=1$ and $Y^{-0.25}$ for $n\ge2$, and the third falls exponentially. So their values at $Y=10^6$ cover all larger $Y$, and the sum is at most $0.078$.
\end{proof}

\subsection{Critical point inside the pipe: past it on a complex path}\label{sec:strip}
In regions G and H the critical point lies between the axis and the wall. In region G $\Lambda_*$ is large, so the critical layer is thin. In region H it may be as wide as its distance from the axis, but there $T$ is at least $150$ at the critical point and damps. In both we pass the critical point at a distance. The path $\Gamma$ consists of the chord $\arg x=\chi$ from $0$ and a straight segment that ends at the wall $x=1$ at the angle $\vartheta$ with the real axis:
$\arg(1-x)=-\vartheta$. It passes above $x=\lambda'$. The angles are $\chi\in\{30^\circ,45^\circ\}$, $\vartheta\in\{15^\circ,20^\circ\}$ in region G. Put $\Delta_\lambda=1-\lambda$.

\begin{proposition}\label{prop:strip}
Let $1\le n\le12$, $\mathcal Q\le150$, $\Lambda_*\ge126$, $s\le-14$, $0.1\le\lambda\le1-10^{-6}$, $\alpha\ge10^5$, $0<K\le L$ and $-\mathfrak d\le\operatorname{Re}\sigma\le0$. Then $M|D-D_a|\le0.98\cdot0.77$, and $D(\sigma)\ne0$.
\end{proposition}
\begin{proposition}\label{prop:large}
Let $n\ge1$, $\mathcal Q\ge150$, $s\le-14$, $10^{-4}\le\lambda\le1-10^{-6}$, $\alpha\ge10^5$, $0<K\le L$, $-\mathfrak d\le\operatorname{Re}\sigma\le0$, and $\Lambda_*\ge20$ if $n=12$, $\Lambda_*\ge23.9$ if $n\ge13$. Then $M|D-D_a|\le0.145\cdot0.77$, and $D(\sigma)\ne0$.
\end{proposition}
The remaining $\lambda$, below $0.1$ and $10^{-4}$, respectively, and above $1-10^{-6}$, are treated in Section~\ref{sec:ends}.

\begin{proof}[Proof of both, first part: the inequality]
\emph{Step 1, splitting.} $U_a$ decays from the wall into the pipe, but on $\Gamma$ it grows again beyond the critical point. The bounds are computed for cells of parameters, and $\Gamma$ is the same for a whole cell. Let $\Delta_*$ be the value of $\Delta_\lambda$ at the largest $\lambda$ of the cell. Let $x_p$ be the first point with $|1-x_p|\le0.81\,\Delta_*$ on the last segment among the points that divide $\Gamma$ into steps; the corner is one of them. In every cell $0.46\,\Delta_\lambda\le|1-x_p|\le0.81\,\Delta_\lambda$ for all its $\lambda$.
Let $\zeta$ be a cut-off that vanishes on $\Gamma$ up to $x_p$ and rises to $1$ like $3u^2-2u^3$ in the distance from $x_p$. It is $1$ where $|1-x|\le\min(0.6\,\Delta_*,|1-x_p|-0.1\,\Delta_*)$. As $\dot\zeta=0$ at $x_p$, $E\zeta=\dot\zeta/\dot y$ is continuous even if $x_p$ is a corner. Put $V=\zeta U_a$, let $W_\#$ be regular at the axis with $(D_1+g)W_\#=V$, $W_\#(1)=0$,
and let $Z_\#=-8E(W_\#/(x-\lambda'))$. Then $(W_2,U_2,P)=(W-W_\#,U-V,P)$ is regular at the axis, vanishes at the wall, and $(P,U_2)$ solves \eqref{eq:pairsources} with
\[
  f_P=4qpV+G(V+N_2+Z_\#+Z_2),\qquad f_U=-\bigl(8E\zeta\,EU_a+4E^2\zeta\,U_a-4qE\zeta\,U_a\bigr),
\]
$N_2=U_2-P=(D_1+g)W_2$. Lemma~\ref{lem:pathenergy} applies with $\mu=|x-\lambda'|^m\max(|x|,x_0)^{-l}$, where $x_0$ is the end of the innermost step of $\Gamma$ and $m\in\{0,1,2,3,5\}$. That $\Lambda>0$ is tested on every step. On the innermost one $l$ does not count, because $\mu$ has no factor $|x|^{-l}$ there, and $|b|$ is replaced by $0$, which is allowed since $\cos d>\frac12w^{1/2}$. At the axis $d=45^\circ+\frac12\chi+\frac12\arctan(h_0/(\alpha\lambda))$; the bound for $d$ holds on the whole step. Then
\[
  X\le\|GN_2\|+\|GZ_2\|+S,\qquad S=\|GV\|+\|4qpV\|+\|GZ_\#\|+w^{1/2}\|f_U\| .
\]

\emph{Step 2, the loop.} In \eqref{eq:kernel}, written in $y$, $Z=-\frac8{x-\lambda'}(EW-\varkappa W)$, so with $m_*=E\psi_*/\psi_*$
\begin{equation}\label{eq:zkernel}
  |Z(\ell)|\le\int\mathcal K(\ell,\ell')|N(\ell')|d\ell',\qquad
  \mathcal K=\frac{2|x'|}{|x-\lambda'|}\Bigl(|m_*-\varkappa|\int_{\ell_>}^{\mathrm{wall}}\Bigl|\frac{\psi_*\psi_*'\,T''}{\psi_*''^2\,T'}\Bigr|d\ell''+\Bigl[\ell'<\ell\Bigr]\Bigl|\frac{T\psi_*'}{T'\psi_*}\Bigr|\Bigr),
\end{equation}
where $\ell_>$ is the larger one of $\ell,\ell'$ and primes mark the argument. Since $|N_2|\le(1+w^{-1})^{1/2}(|P|^2+w|U_2|^2)^{1/2}$,
\[
  X\le\frac S{1-\mathfrak g},\qquad
  \mathfrak g=\sup\frac{|G|(1+w^{-1})^{1/2}}{\Lambda}+\Bigl(\iint\frac{\mu|G|^2}{\Lambda}\,\mathcal K^2\,\frac{1+1/w'}{\mu'\Lambda'}\,d\ell\,d\ell'\Bigr)^{1/2} .
\]
\emph{The innermost step} reaches to the axis, so its length in $\ell$ is infinite. Let $x_0$ be its end and $\tau=|x/x_0|\le1$. Three facts hold on it. First, $|G|=4|\varkappa|n^2/|T|$ with $|\varkappa|\le\tau\,|x_0|/\min|x-\lambda'|$, and $n^2/|T|\le1$ is taken at its largest value on the step. Second, by Lemmas~\ref{lem:sector} and~\ref{lem:coresector} $|\psi_*|$ and $|\psi_*/T|$ do not grow towards the axis, up to a factor close to $1$ that the bounds of $E\log h$ contain.
Third, $|\psi_*\psi_*'\,T''/(\psi_*''^2\,T')|\le e^{-(\ell''-\ell_>)/2}$ up to the same factor, since $\operatorname{Re}(\beta-q)\ge\frac12$. (Lemma~\ref{lem:sector}(ii) needs $\chi\le30^\circ$. On the chords at $45^\circ$, which occur in Proposition~\ref{prop:strip} only, $|q|<10^{-4}$ on the step, and $\operatorname{Re}\beta\ge n$ is enough.) So the part of the inner integral in \eqref{eq:zkernel} that lies in the step is at most $2.01$, although $|\psi_*''|^{-2}$ alone is not integrable. Hence, if $\overline{\mathcal K}$ is the bound for $\mathcal K$ with the end of the step in place of the point in it,
\[
  \mathcal K(\ell,\ell')\le\overline{\mathcal K}\ \ \text{for }\ell\text{ in the step},\qquad \mathcal K(\ell,\ell')\le\tau'\,\overline{\mathcal K}\ \ \text{for }\ell'\text{ in the step},
\]
the second one because of the factor $|x'|$. So every integral over the step contains the factor $\tau^2$: from $|G|^2$ if it is taken over $\ell$, from $\mathcal K^2$ if it is taken over $\ell'$, and from $|x|^2$ in the integral $J^2$ of step 4. As $\int\tau^2d\ell=\frac12$, each of them is at most half of its integrand's bound at $x_0$, with $n^2/|T|$, $\mu$ and $\Lambda$ bounded on the whole step. The programs count the step with the length $5$. The function $V$ vanishes there.

Everything is local except $\psi_*$. That is the reason for the energy inequality: its weight $\Lambda$ is of size $|b|$ at the critical point and of size $T$ near the axis, and both damp.

\emph{Step 3, $U_a$ near the wall.} Let $m_a=EU_a/U_a$ and $m_0=\frac12(T+b)^{1/2}$. On any path, with $\delta=|m_a-m_0|/|m_0|$,
\begin{equation}\label{eq:disc}
  \dot\delta\le-\delta\Bigl(2\operatorname{Re}(\dot ym_0)-\delta|m_0|-|q|+\operatorname{Re}\frac{\dot yEm_0}{m_0}\Bigr)+\Bigl|q-\frac{Em_0}{m_0}\Bigr| .
\end{equation}
Let $\alpha_0=\max\bigl(10^5,\frac12(28/\Delta_\lambda)^3\bigr)$ at the lower end of the interval of $\lambda$ in question; all $\alpha$ with $s\le-14$ are larger. We follow $\delta$ on a second path: along the real axis from $x_1=50/(\alpha_0\lambda)$ to $x_s=\max(\lambda-c_s\Delta_\lambda,c_s'\lambda)$ with $(c_s,c_s')$ one of $(0.3,0.4)$, $(0.45,0.4)$, $(0.45,0.3)$, then on a straight line, for $\lambda<0.4$ also with a corner at $(1.2+0.28i)\lambda$, to the point $x'=1-0.82\,\Delta_\lambda e^{-i\vartheta}$ on the line of the last segment, and on this line to $x_p$. It passes above $\lambda'$. In all these points, also in $x_1$ and $\lambda$ of the second way below, $\lambda$ and $\Delta_\lambda$ stand for their values at the middle of the interval. So the path is the same for every $\lambda$ of an interval, and all bounds are taken for the whole interval.

On the real axis put $\zeta_0=(\mathfrak dx)^{1/2}\le2.41$. Then
\begin{equation}\label{eq:axisbounds}
  \operatorname{Re}m_a\ge\tfrac12\zeta_0\cot\zeta_0,\qquad |\operatorname{Im}m_a|\le H:=\tfrac12\Bigl(\frac{\zeta_0}{\sin\zeta_0}\Bigr)^2\sup_{x'\le x}\alpha x'|x'-\lambda| .
\end{equation}
The first bound is part of the proof of Proposition~\ref{prop:Da}, where $\theta=2m_a$. For the second one, $E|\operatorname{Im}m_a|\le\frac14|\operatorname{Im}b|-(2\operatorname{Re}m_a-q)|\operatorname{Im}m_a|$. By the same proof $2\operatorname{Re}m_a\ge\beta-(1-\zeta_0\cot\zeta_0)$, and $\beta-q\ge\frac12$. As $1-\zeta_0\cot\zeta_0=2E\log(\zeta_0/\sin\zeta_0)$, the claim follows.

The start value comes from a comparison. Let $\widehat m$ solve the equation of $m_a$ with $\widehat m=m_0$ at $x_1$. It obeys \eqref{eq:disc} with $\delta=0$ at $x_1$. By \eqref{eq:axisbounds} $|\operatorname{Im}m_a|\le H$ there, and $0\le\operatorname{Re}m_a\le\frac12+\frac12(1+T+4H^2)^{1/2}$.
So at $x_1$ $|m_a-\widehat m|=|m_a-m_0|\le\mathcal B:=2H+1+T^{1/2}+\frac12|b|^{1/2}$. Since $E(m_a-\widehat m)=-(m_a-\widehat m)(m_a+\widehat m-q)$ and $\operatorname{Re}m_a-q\ge\frac12\zeta_0\cot\zeta_0-1$, it decays at least like $\exp\bigl(-\int(\operatorname{Re}\widehat m-1+\frac12\zeta_0\cot\zeta_0)\,dy\bigr)$, where $\operatorname{Re}\widehat m\ge\operatorname{Re}m_0-\delta|m_0|$. What is left of it at $x_s$, divided by $|m_0(x_s)|$, is added to $\delta$.
For $x\le0.42$ \eqref{eq:axisbounds} gives $\operatorname{Re}m_a>0$. For larger $x$ this is tested with $\widehat m$ and the bound for $|m_a-\widehat m|$, and also that the number $\mathcal P$ below is at least $1$ already up to $x=0.42$. So $|U_a|$ does not decrease on the real axis.

On the way from $x_s$ to $x'$ $\arg b$ falls from $90^\circ$ to about $-45^\circ$. For every step of the whole way, on the real axis and beyond $x'$ too, it is tested that $\operatorname{Re}\dot ym_0>\delta|m_0|$, hence $\operatorname{Re}\dot ym_a>0$. For small $\lambda$, for example if $x_1>\frac12x_s$, there is a second way: along the real axis through $\lambda$ up to $\operatorname{Re}x'-0.01$, and from there straight to $x'$.
The comparison now starts behind $\lambda$, at $x_1=\lambda+\max(c\,\alpha_0^{-1/2},0.15\,\lambda)\le0.42$ with some $c\in[3,40]$. The better way counts.

\emph{One value of $\alpha$ is enough.} Let $\alpha=\mathfrak s\alpha_0$, $\mathfrak s\ge1$. Keep the path, $x_1$ and $\lambda'$ (see step 5), and write $T=\mathfrak sT'$. In \eqref{eq:disc} $|m_0|$ grows like $\mathfrak s^{1/2}$, and so does $2\operatorname{Re}(\dot ym_0)-\delta|m_0|>0$. The other terms and $h_0/\alpha$ do not grow. So $\delta$ falls.
The bound $\mathcal B$ grows at most like $\mathfrak s$ and $|m_0(x_s)|$ like $\mathfrak s^{1/2}$. So what is left of the start value is at most $\mathfrak s^{1/2}C\exp(-\mathfrak s^{1/2}\mathcal P+\mathcal P_0)$, where $\mathcal P=\int(\operatorname{Re}m_0-\delta|m_0|)\,dy$ at $\alpha_0$ and $C,\mathcal P_0$ do not depend on $\mathfrak s$. This falls if $\mathcal P\ge1$, which is tested.

$T$ is not known, only $|T|\le L^2$ and $0\le\arg T\le\arg x$. So at every step the range of $|T|$ and, off the real axis, that of $\arg T$ is divided into cells ($40$ and eight parts). A cell stands for the values of $T$ at the middle $x_m$ of the step. As $T(x)-T(x_m)=k^2(x-x_m)$ and $|T(x_m)|\ge k^2|x_m|$, we have $|T(x)-T(x_m)|\le\frac{|x-x_m|}{|x_m|}|T(x_m)|$, and every cell is widened by this, so that $T$ does not leave it during the step. Off the real axis the smallest $|T+b|$, the largest $|\arg\dot ym_0|$ and the largest load of each widened cell are taken, each for the whole step. On the real axis $T+b$ has the real part $T-h_0x$ and the imaginary part $\alpha x(\lambda-x)$. There $\operatorname{Re}(\dot ym_0)=\frac12\operatorname{Re}(T+b)^{1/2}$ increases with the real part and with the modulus of the imaginary part, so the smallest values of both are inserted. Moreover $|Em_0/m_0|$ and $|q-Em_0/m_0|$ are at most $\frac12\bigl(1+\frac x{|x-\lambda|}\bigr)(1+e)+\frac12e$ with $e=h_0/(\alpha|x-\lambda|)$, and this bound is used for both. The largest end value of all cells is the start value of the next step. On $1196$ intervals of $\lambda$ that fill $[0.98\cdot10^{-4},\,1-0.98\cdot10^{-7}]$, for $\vartheta\in\{12^\circ,15^\circ,20^\circ\}$, for all $T$ with $|T|\le L^2$ and $0\le\arg T\le\arg x$, and for all $\alpha$, $\delta\le0.0853$ from $|1-x|=0.81\,\Delta_\lambda$ to $0.46\,\Delta_\lambda$ on the line of the last segment, so at $x_p$ for every $\lambda$ of a cell; we use $\delta\le0.35$ there. From $x_p$ to the wall \eqref{eq:disc} is integrated along $\Gamma$, and
\begin{equation}\label{eq:uadecay}
  |U_a(\ell)|\le e^{-\mathcal D(\ell)},\qquad \mathcal D(\ell)=\int_\ell^{\mathrm{wall}}|m_0|\,\bigl(\cos(\arg\dot ym_0)-\delta\bigr)\,d\ell' .
\end{equation}

\emph{Step 4, $D$.} By \eqref{eq:diff} for $D$ and by moving the path for $D_a$,
\[
  D-D_a=\frac{K^2}2\Bigl(\int_\Gamma\frac xT(\psi_*-\psi)V\,dy+\int_\Gamma\frac xT\psi_*N_2\,dy\Bigr)-\frac{K^2}2\int\frac xT\psi\,(1-\zeta)\,U_a\,dy .
\]
In the first term $|\psi_*/\psi-1|\le\int_\ell^{\mathrm{wall}}|E\log h||h/h(1)|\,d\ell$. The second is at most $\frac12K^2J\,X$ with $J^2=\int|x\psi_*/T|^2(1+w^{-1})/(\mu\Lambda)\,d\ell$. The last integral runs along the second path to $x_p$ and then along $\Gamma$ to the end of the cut-off. Up to $x_p$ $|U_a|$ does not decrease, by step 3. There $|\psi(x)|\le\psi(|x|)$ by the product in the proof of Lemma~\ref{lem:sector}, $|T(x)|\ge T(|x|)\cos(\frac12\arg x)$ with $\arg x\le51^\circ$, and with Lemma~\ref{lem:weight} $\frac12K^2|x\psi/T|\le0.56\,|x|^{3/4}$. The integral of this along either way is at most $0.75$, so the part up to $x_p$ is at most $2|U_a(x_p)|$ for every $\lambda$.
For $\Delta_\lambda<0.4$ a better bound is used. Let $x_c=\lambda-0.47\,\Delta_\lambda$, which is at least $0.412$. As the intervals have a width of $2$ percent of $\Delta_\lambda$, we have $0.28\,\Delta_\lambda\le\lambda-x_s\le0.465\,\Delta_\lambda$ for every $\lambda$ of an interval, so $x_c$ lies on the real part of the path. The length of the way from $x_c$ to $x_p$, measured in $y$, is at most $1.14\,\Delta_\lambda/\lambda$, and $\operatorname{Re}m_a\ge8/\Delta_\lambda$ holds from $\frac12\lambda$ to $x_c$.

Proof of the last claim. On the real axis $\operatorname{Im}(T+b)=\alpha x(\lambda-x)$, so $|m_0|\ge\frac12(\alpha x(\lambda-x))^{1/2}$ with a concave function under the root. With $\alpha\Delta_\lambda^3\ge\frac12\,28^3$, $x_c(\lambda-x_c)\ge0.47\cdot0.412\,\Delta_\lambda$ and $\frac14\lambda^2\ge0.22\,\Delta_\lambda$ this gives $|m_0|\ge23/\Delta_\lambda$ from $\frac12\lambda$ to $x_c$, where $|\varkappa|\le2.2/\Delta_\lambda$. In \eqref{eq:disc} $|q-Em_0/m_0|\le0.501\,(1+|\varkappa|)$ and $\operatorname{Re}m_0\ge0.706\,|m_0|$ there,
so the disc $\delta\le0.35$ is not left where $|m_0|\ge1.83\,(1+|\varkappa|)$. This is true from $x_1$ to $x_c$: the quotient $|m_0|/(1+|\varkappa|)$ is at least $\frac12\alpha^{1/2}x^{1/2}(\lambda-x)^{3/2}/\lambda$, whose logarithm is concave in $x$, and at the two ends this is at least $3.5$ and $16.8$. So $\widehat m$ stays in the disc. The difference $m_a-\widehat m$ loses at least the factor $e^{-25}$ between $x_1$ and $\frac12\lambda$, and what is left of it is below $10^{-9}|m_0|$. So $m_a$ is in the disc from $\frac12\lambda$ to $x_c$, and $\operatorname{Re}m_a\ge(0.706-0.35)\,|m_0|$.

From $x_c$ on $|U_a|$ does not decrease, by step 3. So the part is at most $3(\Delta_\lambda/\lambda)|U_a(x_p)|$; the estimates give less than a third of it. In the zone of the cut-off the absolute value is integrated.

\emph{Step 5, all $\alpha$ at once.} Let $\alpha=\mathfrak s\alpha_0$, $\mathfrak s\ge1$, at fixed $n,k,\lambda$. We compare $(\mathfrak s\alpha_0,h_0)$ with $(\alpha_0,h_0/\mathfrak s)$. Both have the same $\lambda'$, and $0\le h_0/\mathfrak s\le\mathfrak d$, so the bounds at $\alpha_0$ hold for the second pair. Between the two $b$ is multiplied by exactly $\mathfrak s$, while $\varkappa$, all phases and the core flow are the same. For this $k$ the condition $K\le L$ may fail at $\alpha_0$, but there it is not needed: with $L_0=(2\alpha_0)^{1/3}$ it gives $K^2\le L^2\le\mathfrak s\,L_0^2$, and the bounds at $\alpha_0$ are formed with $K$ itself or with $L_0^2$ in place of $K^2$. So $M$ grows at most like $\mathfrak s^{1/2}$. We call the part of $\Gamma$ beyond $x_p$ the wall part. There we leave $T$ out of $A_P$ and $A_U$, except where $\operatorname{Re}(e^{i\gamma}\dot y\,T)<0$; this loss is at most $K^2\le L^2$ and grows more slowly than $|b|$. The phases of $T$ and $b$ differ by at most $90^\circ$ plus $h_0/(\alpha\Delta_\lambda)\le1.3\cdot10^{-4}$ there, so $|m_0|\ge\frac12(1-10^{-4})|b|^{1/2}$, and the phase of $m_0$ lies between the halves of theirs. Let $\mathcal D$ be the exponent \eqref{eq:uadecay} at $\alpha_0$ with $\frac12(1-10^{-4})|b|^{1/2}$ for $|m_0|$ and the smallest cosine over these phases. It is tested that this cosine is larger than $\delta$, so $\mathcal D$ grows from the wall inwards. As $\delta$ falls with $\mathfrak s$,
\begin{equation}\label{eq:uascale}
  |U_a|\le\exp(-\mathfrak s^{1/2}\mathcal D)\qquad\text{on the wall part.}
\end{equation}
\begin{enumerate}
\item[(a)] \emph{On the wall part $\Lambda$ grows at least like $\mathfrak s$.} There $|b|$ is multiplied by $\mathfrak s$, while $4qp$ and the prices $|\lambda_P|^2/\cos d$, $|\lambda_U|^2/\cos d$ stay as they are. We replace the prices by upper bounds, which only lowers $A_P$ and $A_U$. Let $\pi_0>0$ be the smaller one of these. The matrix at $\mathfrak s\alpha_0$ minus $\mathfrak s$ times the matrix at $\alpha_0$ is not negative if
\begin{equation}\label{eq:price}
  (|4qp|+\pi_0)\,\pi_0\ge\frac{|4qp|^2}{4w} .
\end{equation}
In Proposition~\ref{prop:strip} the upper bounds are at least $(m|\varkappa|)^2\ge9$, and \eqref{eq:price} is tested on every step. In Proposition~\ref{prop:large} they are raised to $1.5$ where they are smaller. There only a part of $|4qp|$ may stand in $A_P$, so $\pi_0^2\ge|4qp|^2/(4w)$ is needed, and this holds because $w\ge0.2$ and $|4qp|\le1.1$. Outside of the wall part $\Lambda$ does not fall if $\cos d>\frac12w^{1/2}$, which is tested. So $\mathfrak g$ and $J$ do not grow.
\item[(b)] \emph{Terms with $|U_a|^2$.} By (a) and \eqref{eq:uascale} $M^2|U_a|^2/\Lambda$ does not grow at any point of the wall part. So $M\|GV\|$ and $M\|4qpV\|$ do not grow. On the wall part $M^2/\Lambda$ does not grow either, and $|Z_\#|\le\int\mathcal K|V|\,d\ell'$ falls. So the part of $M\|GZ_\#\|$ from the wall part does not grow.
\item[(c)] \emph{The zone of the cut-off.} $M\|f_U\|$ contains $M|m_0||U_a|\Lambda^{-1/2}$ with $|m_0|\le\frac12(|b|+L^2)^{1/2}$, which grows at most like $\mathfrak s^{1/2}$, and the integral up to the end of the zone contains $M|U_a|$. Both are at most a constant times $\mathfrak s^{1/2}\exp(-\mathfrak s^{1/2}\mathcal D)$, and this falls if $\mathcal D\ge1$ in the zone, which is tested.
\item[(d)] \emph{Integrals of $|U_a|$ itself.} Two are left, the first term of $M(D-D_a)$ and $M|Z_\#|$ at the points outside of the wall part. They have the form
\[
  \mathfrak s^{1/2}\int c\,\exp(-\mathfrak s^{1/2}\mathcal D)\,d\ell=\int\phi\bigl(\mathfrak s^{-1/2}u\bigr)\,e^{-u}\,du,\qquad \phi=c\,\Bigl|\frac{d\mathcal D}{d\ell}\Bigr|^{-1}\ \text{as a function of }\mathcal D ,
\]
where $u$ runs from $0$ to $\mathfrak s^{1/2}\mathcal D_{\max}$. If $\phi$ does not decrease from the wall inwards, the integral over $0<u<\infty$, with $\phi$ continued by its last value, does not grow with $\mathfrak s$. So we replace $\phi$ by its largest value between the wall and the point, and add $\phi_{\max}e^{-\mathcal D_{\max}}$ for what lies beyond.
\end{enumerate}
Hence the bound for $M|D-D_a|$ is largest at the smallest $\alpha_0$ of a cell. This is the largest one of the values given by $\alpha=10^5$, $s=-14$, the lower bound of $\Lambda_*$, and $K=L$.
\end{proof}

\begin{proof}[Second part for Proposition~\ref{prop:strip}]
The core flow depends on $n$, $x/\lambda$, $q_\lambda=k^2\lambda\le150-n^2$ and $\lambda'/\lambda=1+ih_0/(\alpha\lambda)$ only, by \eqref{eq:coreode}. Write $1+i\varepsilon_0$ for the last one. As $\alpha\lambda=\Lambda_*\alpha^{1/2}\ge126\cdot316$, we have $0\le\varepsilon_0\le1.5\cdot10^{-4}$.

\emph{The start of $\psi_*$.} Lemma~\ref{lem:table} is not used here, because its intervals belong to a real pole. We start on the real axis at $\xi_s=10^{-4}/(1+q_c)$, where $\xi=x/\lambda$ and $q_c$ is the middle of the cell in $q_\lambda$, so that $\xi_s\le2\cdot10^{-4}/(1+q_\lambda)$ on the cell; every run tests this. With $\beta_*=2E\psi_*/\psi_*$, \eqref{eq:coreode} becomes
\[
  2E\beta_*=T+2q\beta_*-\beta_*^2+\frac{4n^2\xi}{T\,(\xi-1-i\varepsilon_0)},\qquad\beta_*(0)=n .
\]
Put $\bar q=(1+\frac2n)q_\lambda$ and $\beta_*=n+(\bar q-4+\varrho_*)\,\xi/(2n+2)$ for $0<\xi\le\xi_s$. The terms linear in $\xi$ cancel, all others without $\varrho_*$ are at most $\xi\,\bigl(4.01\,\varepsilon_0+4\cdot10^{-4}(\bar q+4)\bigr)$, and the damping of $\varrho_*\xi$ is at least $2n-0.004$. Hence $|\varrho_*|\le0.002\,(\bar q+2)$.
So $\beta_*(\xi_s)$ lies in the disc whose diameter is the interval from $n-4.1\,\xi_s/(2n+2)$ to $n+1.02\,\bar q\,\xi_s/(2n+2)$; for this $|\varrho_*|\le\min(\bar q+0.1,\,0.02\,\bar q+4)$ is enough. The disc grows with $q_\lambda$, and the integration begins with the one for the upper end of the cell, for all $h_0$ at once. From there $\psi_*$, $m_*$ and $h$ are enclosed by the method that Section~\ref{sec:core} uses farther out from the critical point, now on a complex path: along the real axis to $\xi=0.01$, on the arc $|\xi|=0.01$ to the chord of $\Gamma$, and then along $\Gamma$ to the wall. That the chord begins at $|\xi|=0.01$ and that its nodes follow each other in order is tested as well.

For $h$ the flows $\psi_*$ and $\psi$ are followed together. Write $\psi_*=(T/\xi)^{1/2}v$ and $\psi=(T/\xi)^{1/2}v_0$ up to constant factors, and $Y_*=v'/v$, $Y_0=v_0'/v_0$ with $'=d/d\xi$. Then
\[
  E\log h=\xi\,(Y_*-Y_0),\qquad (Y_*-Y_0)'=\mathsf p-(Y_*+Y_0)(Y_*-Y_0),\qquad \mathsf p=\frac{n^2}{\xi T\,(\xi-1-i\varepsilon_0)} .
\]
Let $Y_*^c$ and $Y_0^c$ be the centres, computed for $q_c$ and $\varepsilon_0=0$, let $e$ and $e_0$ be the bounds for $|Y_*-Y_*^c|$ and $|Y_0-Y_0^c|$, and let $\mathsf d=(Y_*-Y_0)-(Y_*^c-Y_0^c)$. The difference of the two equations gives along the path, with $\dot\xi$ of modulus $1$,
\[
  |\mathsf d|'\le|\delta\mathsf p|+|Y_*^c-Y_0^c|\,(e+e_0)-\operatorname{Re}\bigl((Y_*+Y_0)\dot\xi\bigr)\,|\mathsf d| ,
\]
where $\delta\mathsf p$ is the change of $\mathsf p$ from $(q_c,0)$ to $(q_\lambda,\varepsilon_0)$. The centres are followed by Taylor polynomials, and the remainders of both are added to $|\mathsf d|$ at every step. This bound, and not $e+e_0$, is used for $h$, because the errors that $\psi_*$ and $\psi$ have in common drop out of it. For $\psi$ the integration begins with $\beta(\xi_s)$ in the interval from $n$ to $n+1.02\,\bar q\,\xi_s/(2n+2)$, by the sum for $\beta-n$ that follows.
The part of $\Gamma$ with $|\xi|\le0.01$ is not integrated. There $\beta-n=\sum_j2x/(p_j+x)$ with $p_j>0$, as in the proof of Lemma~\ref{lem:sector}, so $|\beta-n|\le\sum_j2|x|/p_j=\frac{n+2}{2n(n+1)}\,q_\lambda|\xi|$, and $|E\log h|\le|\xi|/\bigl((n+1)(1-|\xi|)\bigr)\le0.0051$ by Lemma~\ref{lem:coresector}. Hence $|m_*-\frac n2|\le\frac12q_\lambda|\xi|+0.01$, and with $n^2\le|T|\le n^2+q_\lambda|\xi|$ the values of $\log|\psi_*|$, $\log|h|$ and $T$ follow from those at $|\xi|=0.01$ up to explicit errors. This part is divided into $40$ steps and the innermost step of step~2.

The centre keeps the pole at $\xi=1$, and the difference, at most $n^2\varepsilon_0/\bigl(|\xi T|\,|\xi-1|\,(|\xi-1|-\varepsilon_0)\bigr)$, joins the source of the error at every step. All errors are carried into \eqref{eq:zkernel}.

\emph{Cells.} A cell is a rectangle in $(q_\lambda,\lambda)$, and $\Gamma$ is fixed in $x$. So in $\xi=x/\lambda$ every point of $\Gamma$, the wall $\xi=1/\lambda$ too, moves with $\lambda$, by at most a share $\epsilon_\lambda$ of its modulus. Every quantity is bounded for all these points: around each point of division there is a disc that holds the neighbouring halves of the two steps together with the points to which they move, and $\psi_*'/\psi_*$ and $E\log h$ are bounded on the disc for the whole cell. The value of $\log|\psi_*|$ at the wall is lowered by $\epsilon_\lambda|\xi|\sup|\psi_*'/\psi_*|$ on the last disc, and that of $\log|h|$ in the same way. $\operatorname{Re}(e^{i\gamma}\dot y\,T)$ is bounded below as the sum of its parts with $n^2$ and with $q_\lambda\xi$, each with the largest angle on the step.
The quotient $K^2/|T|=(n^2+q_\lambda/\lambda)/|n^2+q_\lambda\xi|$ is taken at the upper end of the cell in $q_\lambda$, because it does not decrease with $q_\lambda$: its logarithmic derivative has the sign of $n^2(1-\operatorname{Re}x)+q_\lambda(\operatorname{Re}x-|x|^2)/\lambda$. On all four paths $\operatorname{Re}x\ge|x|^2$, since $|x|\le\cos\chi$ on the chord and $|1-x|\le\cos\vartheta$ on the last segment.
The bound of a cell is an upper sum over the steps of $\Gamma$, with the best one of eighteen weights, $m\in\{3,5\}$, $l\in\{0,1.5,2.8\}$, $w\in\{0.1,0.2,0.3\}$. Four paths are tried one after the other, and the first one with a bound below $0.98$ is taken. Cells for which none is found are halved, so the constant in the proposition is a choice and not a measure of difficulty. For about $95$ percent of the cells it is below $0.5$. In the end $18{,}836$ cells, none of them open, fill the rectangles $0\le q_\lambda\le150-n^2$, $0.09\le\lambda\le1-10^{-7}$ for $n=1,\dots,12$. That they do was verified in exact fractions by a separate program. The cells had to be cut most often at $n=1$, $q_\lambda\le0.1$, $0.71<\lambda<0.84$. Near the axis $|\psi_*|^{-2}$ exceeds $10^{308}$ if $1-\lambda$ is small, so \eqref{eq:zkernel} is evaluated with logarithms.
\end{proof}

\begin{proof}[Second part for Proposition~\ref{prop:large}]
Here $T$ is large where the critical point is, and closed bounds for the core flow are enough. Put $\xi=x/\lambda=\rho e^{i\phi}$ and $V_\xi=q_\lambda\rho/n^2$, so $T=n^2(1+V_\xi e^{i\phi})$ and $b=-i\alpha\lambda^2\xi(\xi-\lambda'/\lambda)$. \emph{At fixed $V_\xi$ a larger $n$ only makes $T$ larger.} So for each $n$ the free number is $V_\xi\ge(150-n^2)\rho/n^2$, and
$n\ge13$ is one case with $V_\xi\ge0$. From $\mathcal Q\ge150$ and $K\le L$ we also get $\alpha\ge\frac12\bigl((150-n^2)/\lambda\bigr)^{3/2}$ for $n\le12$. In $A_P$ and $A_U$ a larger $T$ helps where $\operatorname{Re}(e^{i\gamma}\dot y\,T)\ge0$. On the last segment the phase can pass $90^\circ$ if $V_\xi$ is small. For $n\ge13$ the loss is then taken with the largest possible value, $|T|\le K^2\le L^2$. This grows like $\mathfrak s^{2/3}$ in step 5, and where it occurs outside of the wall part it is tested that $(\cos d-\frac12w^{1/2})|b|$ is at least $\frac23$ of it, so that $\Lambda$ still does not fall. The path has $\chi\in\{30^\circ,20^\circ\}$ and $\vartheta\in\{15^\circ,20^\circ\}$, except in item 4.
\begin{enumerate}
\item \emph{Decay.} By Lemma~\ref{lem:sector}(i) $\operatorname{Re}\beta\ge n+\cos\phi\,(T(\rho)^{1/2}-n)$, and $0\le\arg(\beta-n)\le\phi$. With $\varrho_\beta=n+\cos\phi\,(T(\rho)^{1/2}-n)$ and $\upsilon=\arg\dot y$ this gives the lower bound $\underline R_1=\frac12\varrho_\beta\cos\upsilon$ for $\upsilon\le0$ and $\underline R_1=\frac12\varrho_\beta\cos(\upsilon+\phi)/\cos\phi$ for $\upsilon>0$ of $R_1=\frac12\operatorname{Re}(\dot y\beta)$. With $R_2=\operatorname{Re}(\dot y(\frac12\beta-q))$, $\psi$ and $\psi/T$ change along $\Gamma$ at the rates $R_1$ and $R_2$.
For $\delta_h=|E\log h|$ one has $\dot\delta_h\le-(R_1+R_2-\delta_h)\delta_h+|\varkappa|n^2/|T|$. As $|q|\le1$ and by Lemma~\ref{lem:sector}(ii) we use
\[
  R_2\ge\max(0,\underline R_1-1),\qquad R_1+R_2\ge\max(\tfrac12,2\underline R_1-1)
\]
on the chord and on the real axis, and $\underline R_1-1$ and $2\underline R_1-1$ alone on straight pieces that do not point to the axis. The exact rates do not always grow with $V_\xi$, but $\underline R_1$ and these bounds do, while the source $|\varkappa|n^2/|T|$ falls. So the smallest $V_\xi$ is the worst case for them, and one integration serves all $k$. It is tested that $\delta_h$ stays finite up to the wall. On the pieces that do not point to the axis $T\ge20.5$, hence $\underline R_1>1$ and $R_2\ge0$ there as well, which is also tested.
\item \emph{Kernel.} $|m_*|\le\frac12|\beta|+\delta_h$ has no bound for large $q_\lambda$. In \eqref{eq:zkernel} it stands in front of the integral of $|h(\ell)h(\ell')/h(\ell'')^2|\exp\bigl(-\int_\ell^{\ell''}R_1-\int_{\ell'}^{\ell''}R_2\bigr)$. The quotient of the $h$ is bounded with $\delta_h$ up to the wall, and $\exp(-\int R_2)\le1$ is left out beyond $\ell_>$. What remains decays with $R_1\ge\frac12|\beta(\ell)|\,\mathsf g$, where $\mathsf g$ is the running minimum from $\ell$ on of $\cos\frac\chi2\cos\phi$ times the cosine or the quotient of cosines in $\underline R_1$; here $|x|$ does not decrease along $\Gamma$. With $\mathsf B=\frac12|\beta(\ell)|$ and $\mathsf G=\int_\ell\mathsf g$
\[
  \int_\ell^{\mathrm{wall}}\mathsf Be^{-\mathsf B\mathsf G}d\ell''\le\int_\ell^{\mathrm{wall}}\mathsf B_0e^{-\mathsf B_0\mathsf G}d\ell''+\frac{e^{-\mathsf B_0\mathsf G(\mathrm{wall})}}{\mathsf g(\mathrm{wall})}\qquad\text{for all }\mathsf B\ge\mathsf B_0 .
\]
Indeed, continue $\mathsf g$ beyond the wall by its last value. The integral up to infinity is $\int_0^\infty e^{-u}\,\mathsf g^{-1}du$ with $\mathsf g$ taken where $\mathsf B\mathsf G=u$, and this falls with $\mathsf B$, because $\mathsf g$ falls along the path. For $\mathsf B=\mathsf B_0$ it is the right side. The last term cannot be left out: near the wall the integral
up to the wall alone grows with $\mathsf B$. For fixed $\mathsf B_0$ and $\mathsf g$ the right side does not decrease with $\ell$: its derivative is $\mathsf B_0$ times $\mathsf g(\ell)$ times itself minus $\mathsf B_0$, and it is at least $1/\mathsf g(\ell)$. So for all observers $\ell$ in one step we take the smallest $\mathsf B_0$ of the step and the way from the end of the step.
If $\ell'$ is nearer to the wall than $\ell$, the integral in \eqref{eq:zkernel} begins at $\ell'$, and the factor $|\psi_*/\psi_*'|\le\exp\bigl(-\int_\ell^{\ell'}(R_1-\delta_h)\bigr)$ stands in front of it. Its product with $\frac12|\beta(\ell)|$ has the bound that belongs to the observer $\ell'$: by the proof of Lemma~\ref{lem:sector}(iii) and since $\beta$ increases on the real axis, $\frac12|\beta(\ell)|\le\mathsf B:=\frac12\beta(|x'|)/\cos\frac\chi2$, and $R_1\ge\mathsf B\,\mathsf g$ beyond $\ell'$. (The program divides this bound by $\cos\chi$, which is not necessary.)
\item \emph{The matrix.} At every step the smallest eigenvalue $\Lambda$ is taken over cells of $V_\xi$ up to infinity; in the last one $\arg T$ is taken up to its limit $\phi$, and $|4qp|\le4V_\xi/|1+V_\xi e^{i\phi}|^2$ at the lower end, because it falls there. In $A_P$ the phase of $4qp$ counts: $\arg\bigl(q(1-q)\bigr)=\phi-2\arg(1+V_\xi e^{i\phi})$ lies between $-\phi$ and $\phi$, so $\operatorname{Re}(e^{i\gamma}\dot y\,4qp)\le|4qp|\cos\bigl((|\gamma+\arg\dot y|-\phi)_+\bigr)$, and $0$ takes the place of a negative cosine.
In $C$ the phases of $4qp\,e^{i\gamma}\dot y$ and $w\,\overline{e^{i\gamma}\dot y\,b}$ differ by $\arg\bigl(q(1-q)\bigr)+2\arg\dot y$, because $\gamma=-\frac12\arg b$, so by an angle of at most $\phi_C=\phi+2|\arg\dot y|$. If $\phi_C\le60^\circ$, then $C\le\max(w^{-1/2}|4qp|,\,w^{1/2}|b|)$, since the difference of two complex numbers with such an angle between them is not longer than the longer one. Otherwise $C^2\le w^{-1}|4qp|^2+w|b|^2+2\,|4qp||b|\,(-\cos\phi_C)_+$. The weight $w$ is between $0.2$ and $0.7$. In some of the choices it falls along the path, as a power of $\rho_c=|x|/\lambda_c$ between $\rho_c=0.05$ and $\rho_c=0.134$, where $\lambda_c$ is the middle of the cell in $\lambda$, and $(\log w)^{\cdot}$ is included in $\lambda_U$. So $w$ is one function on $\Gamma$ for the whole cell, like $\Gamma$ itself. For $n=1$ and $k^2\le\frac16\alpha\lambda$ also $|b|\ge6V_\xi|\xi-\lambda'/\lambda|$ is used outside of the wall part, where step 5 needs only that $\Lambda$ does not fall when $|b|$ grows. For this $k$ the condition $k^2\le\frac16\alpha\lambda$ may fail at $\alpha_0$, but there it is not needed: the matrix at $\alpha_0$ is formed with the larger one of $|b|$ at $\alpha_0$ and $6V_\xi|\xi-\lambda'/\lambda|$, and $|b|$ at $\alpha$ is at least as large as both. The opposite condition of item 4 holds at $\alpha_0$ if it holds at $\alpha$. On the wall part $|b|$ is taken at $\alpha_0$. The norm of the loop is the smaller one of the Hilbert--Schmidt and the Schur bound.
\item \emph{$n=1$ and $k^2>\frac16\alpha\lambda$.} There $T$ is of order $1$ where $b$ is still small, and $4qp$ nearly cancels it. The path starts on the real axis up to $x=0.134\,\lambda_c$, where $T\ge20.5$ for every $\lambda$ of the cell, and then rises by the angle $\chi$. Here $(\chi,\vartheta)$ is $(12^\circ,12^\circ)$, $(15^\circ,12^\circ)$ or $(15^\circ,15^\circ)$. On all of the path $\mu=1$. On the real part $\gamma=-\frac12\arg b$ is $-45^\circ$ up to at most $\frac12\arctan\bigl(h_0/(\alpha\lambda(1-\xi))\bigr)$, which is added to $|d|$. The other changes by $h_0$, in $\dot\gamma$ and in the share below, are at most $0.2\,|\varkappa|$ in $\lambda_P$ and $\lambda_U$; the program has $\frac12|\varkappa|$ there, although $\dot\gamma=0$ for $h_0=0$. The share $\zeta_1$ of the first-order term $\mp4q\,e^{i\gamma}EP\,\overline P$ is treated as in Lemma~\ref{lem:pair}: its real part is a derivative and is integrated by parts.
Here $\zeta_1$ is a cut-off, $\zeta_1=1$ up to $\rho_c=0.05$ and $\zeta_1=\log(0.134/\rho_c)/\log(0.134/0.05)$ from there to $\rho_c=0.134$, so there is no boundary term where the path leaves the real axis. As $E(\zeta_1q)=\zeta_1qp+qE\zeta_1$, this gives back the share $\frac12\zeta_1$ of $4qp\cos\gamma$ for $P$ and costs the same for $U$, and the cut-off costs at most $2^{1/2}q\,|E\zeta_1|\le1.44\,q$ in $A_P$ and $A_U$.
In $\lambda_P$ and $\lambda_U$ the factor $q$ is replaced by $q\,(1-\zeta_1+2^{-1/2}\zeta_1)$, because the imaginary part of the share $\zeta_1$ remains. Where $w$ falls, the integration by parts gives $A_U$ one more term $-2\zeta_1q\cos\gamma\,(\log w)^{\cdot}\ge0$, which is left out.
\item $K\le L$ gives $M^2\le\alpha\Delta_\lambda+(2\alpha)^{2/3}$.
\end{enumerate}
The intervals of $\lambda$ have a width of $4$ percent of $\min(\lambda,1-\lambda)$ and are halved where no path gives a bound below $0.145$. They fill $[0.99\cdot10^{-4},\,1-0.99\cdot10^{-6}]$, a little more than the proposition says, so that they overlap those of Proposition~\ref{prop:ends}. In the end $7549$ cells for the $14$ cases ($n=1$ in two parts, $n=2,\dots,12$, $n\ge13$) prove the bound. The largest one is $0.1440$, at $n=12$ and $\lambda=0.572$, and for $n\le7$ all are below $0.052$.
\end{proof}

\begin{remark}
All bounds were compared with true values at random points of random cells, computed by separate integrations: the kernel \eqref{eq:zkernel}, $E\log h$, $|U_a|$, $|h/h(1)-1|$ and $D-D_a$ itself. None may exceed its bound. Copies with planted errors (a kernel divided by $3$, a decay of $U_a$ that is $1.5$ times too fast) are noticed.
The cases include neighbouring points at the wall with $K$ near $L$, where the last term in item 2 above is needed.
\end{remark}

\section{Large \texorpdfstring{$\alpha$}{alpha}: the two ends of \texorpdfstring{$\lambda$}{lambda}}\label{sec:ends}

The covers of Section~\ref{sec:outer} for the regions G and H consist of cells in $\lambda$, and cells do not reach the ends $\lambda\to0$ and $\lambda\to1$. At each end one parameter drops out. For small $\lambda$ the flow near the critical point does not notice where the wall is.
For $\lambda\to1$ the critical point and the wall form a picture of fixed shape that only shrinks.

\begin{proposition}\label{prop:ends}
Let $\alpha\ge10^5$, $n\ge1$, $0<K\le L$, $s\le-14$ and $-\mathfrak d\le\operatorname{Re}\sigma\le0$. The auxiliary problem is solvable at $\sigma$, and $D(\sigma)\ne0$, in each of the following cases.
\begin{enumerate}
\item[\textup{(i)}] $n\le12$, $\mathcal Q\le150$, $\Lambda_*\ge126$ and $0<\lambda\le0.1$.
\item[\textup{(ii)}] $\mathcal Q\ge150$, $\Lambda_*>0$ and $0<\lambda\le10^{-4}$, and $\Lambda_*\ge23.9$ if $n\ge12$.
\item[\textup{(iii)}] $1-\lambda\le10^{-6}$.
\end{enumerate}
\end{proposition}
In all cases we show \eqref{eq:want}, with the inequality and the kernel of Section~\ref{sec:strip} on other paths.

\emph{Notation.} Let $t=x/\lambda$, so that the critical point is $t=1$ and the wall is $t_w=1/\lambda$. For $\operatorname{Re}\sigma=-h_0$ the pole is at $1+i\varepsilon_0$ with $\varepsilon_0=h_0/(\alpha\lambda)=h_0/(\Lambda_*^2t_w)$. Then
\[
  T=n^2+(\mathcal Q-n^2)\,t,\qquad |b|=\Lambda_*^2\,|t||t-1-i\varepsilon_0|,\qquad \varkappa=\frac t{t-1-i\varepsilon_0},\qquad G=\frac{4n^2t}{T(t-1-i\varepsilon_0)}
\]
contain $\lambda$ only through $\Lambda_*$, $\mathcal Q$ and the tiny $\varepsilon_0$. The weights are those for $\varepsilon_0=0$. The phase is $\gamma=-\frac12\arg b$ on the whole path, with $b$ as it is, so $\gamma$ is continuous where the path meets the real axis. In the bounds below $|t-1-i\varepsilon_0|\ge|t-1|$ on the real axis, and $\varkappa$ stands for $|t/(t-1)|$ there. As in Section~\ref{sec:strip}, $\psi_*=\psi=1$ at the wall, $m_*=E\psi_*/\psi_*$, $\mathcal K$ is the kernel \eqref{eq:zkernel}, $\mathfrak g$ the gain of the loop, $S$ the norm of the sources, $\Lambda$ the eigenvalue of Lemma~\ref{lem:pathenergy},
$V=\zeta U_a$, and $\Delta_\lambda=1-\lambda$. Points of the path $\Gamma$ are written as indices $i,j,k$, and $j<i$ means that $j$ is nearer to the axis. So
\begin{equation}\label{eq:endskernel}
  \mathcal K_{ij}=\frac{2|t_j|}{|t_i-1-i\varepsilon_0|}\Bigl\{|m_{*i}-\varkappa_i|\int_{k>i,\,k>j}\Bigl|\frac{\psi_{*i}\,\psi_{*j}\,T_k}{\psi_{*k}^2\,T_j}\Bigr|d\ell_k+\bigl[j<i\bigr]\Bigl|\frac{T_i\,\psi_{*j}}{T_j\,\psi_{*i}}\Bigr|\Bigr\} .
\end{equation}

\subsection{Small \texorpdfstring{$\lambda$}{lambda}, \texorpdfstring{$\mathcal Q\le150$}{Q<=150}}
Let $\Gamma=I\cup O$. The inner part $I$ is a chord and a segment as in Section~\ref{sec:outer}, but the segment meets the real axis already at $t=t_1:=5$. The outer part $O$ is the real axis from $t_1$ to $t_w\ge10$. In this section the index $1$ denotes values at $t_1$, so $T_1=T(t_1)$, and the value of $T$ at the wall is written $K^2$. The weight is $\mu=|t-1|^3\max(|t|,t_0)^{-l}$ with $l\in\{0,\frac32\}$, $l<n$, where $(0,t_0)$ is the innermost step, $t_0<10^{-7}$. For $w$ the best of $0.1$, $0.2$ and $0.3$ is taken. The angles $(\chi,\vartheta)$ of $I$ are $(30^\circ,15^\circ)$, and where this leaves a bound above $0.9$, also $(45^\circ,20^\circ)$ and $(30^\circ,20^\circ)$. As the damping just outside of it is about $n^2\cos d-l^2/\cos d$ with $d=45^\circ+\frac\chi2$, only $l=0$ passes the test $\Lambda>0$ for $n\le2$; the test is made for every cell and on every step, the innermost one with the values at the axis.
Here $\varepsilon_0\le\mathfrak d/(126^2\cdot10)<3.7\cdot10^{-5}$.
On $I$ the core flow is enclosed as in the proof of Proposition~\ref{prop:strip}, with the same start ($\alpha\lambda=\Lambda_*^2/\lambda\ge10\cdot126^2$), in cells of $\mathcal Q-n^2$, and all distances to the pole and all angles are widened by $\varepsilon_0$. On $O$ everything is done by hand. There $\varkappa\le\varkappa_1=t_1/(t_1-1)=\frac54$.

\emph{The matrix on $O$.} Here $\arg b=-90^\circ-\arctan\frac{\varepsilon_0}{t-1}$. So in Lemma~\ref{lem:pathenergy} $\cos d\ge2^{-1/2}\bigl(1-\frac{0.51\,\varepsilon_0}{t-1}\bigr)$, $|\dot\gamma|\le\frac{\varepsilon_0t}{2(t-1)^2}$, $|b|\ge\Lambda_*^2t(t-1)$, and
\[
  \Lambda\ge c_\Lambda\Lambda_*^2\,t(t-1),\qquad c_\Lambda=2^{-1/2}-\tfrac12w^{1/2}-\frac{1+\frac12w^{-1/2}+2^{1/2}(3\varkappa_1+1)^2}{126^2\,t_1(t_1-1)}-\bigl(2^{-1/2}+\tfrac12w^{1/2}\bigr)\frac{\varepsilon_0}{t_1-1} .
\]
The last term is more than twice what $|b|\cos d$ loses by $\varepsilon_0$. The rest of it, at least $0.35\,\Lambda_*^2t\,\varepsilon_0$, pays for $\dot\gamma$ and for $\cos d$ in the denominator of the prices. These two cost at most $40\,\varepsilon_0$, and $\Lambda_*^2t\ge7\cdot10^4$.

\emph{The core flow on $O$.} The difference $\delta=m_*-\frac12\beta$ satisfies
\begin{equation}\label{eq:endsdelta}
  E\delta=-\delta\,(\delta+\beta-q)+\frac{n^2\varkappa}T ,
\end{equation}
with real $\beta,q,T$ and $\operatorname{Re}\varkappa>0$. So $E\operatorname{Re}\delta\ge-\operatorname{Re}\delta\,(\operatorname{Re}\delta+\beta-q)$, and $|\delta|$ obeys the equation with $|\varkappa|$ as long as $\operatorname{Re}\delta\ge0$. We have $\beta-q\ge s_0$ with $s_0=\frac12$ for $n=1$ and $s_0=n$ for $n\ge2$. Suppose $\operatorname{Re}\delta_1\ge-e$ with $0\le e<\frac12s_0$, as the enclosure at $t_1$ shows. Then the negative part of $\operatorname{Re}\delta$ decays at least at the rate $s_0-e$. Hence, with $f=\exp(e/(s_0-e))$,
\[
  \Bigl|\frac{\psi_*(t)}{\psi_*(t')}\Bigr|\le f\,\frac{\psi(t)}{\psi(t')}\quad(t_1\le t\le t'),\qquad |\delta|\le\Delta:=\max\Bigl(|\delta_1|,\ \frac{\varkappa_1s_0}{(n-0.1)(s_0-e)}\Bigr) .
\]
Also $\psi(t)/\psi(t')\le(t/t')^{n/2}$, and $T(t')\psi(t)/(T(t)\psi(t'))\le1$ because $\beta\ge2q$ by Lemma~\ref{lem:sector}(ii).

\emph{The kernel.} Let $A_j=|T_1\psi_{*j}/(T_j\psi_{*1})|$ and $B_i=|m_{*i}-\varkappa_i||\psi_{*i}/\psi_{*1}|$ for points of $I$. As $\beta$ increases on the real axis,
\[
  |m_{*i}-\varkappa_i|\int_{k>i}\Bigl|\frac{\psi_{*i}}{\psi_{*k}}\Bigr|dy_k\le f\,\frac{\frac12\beta_i+\Delta+\varkappa_1}{\frac12\beta_i}\le f\Bigl(1+\frac{2\Delta+2\varkappa_1}n\Bigr)\qquad(i\in O).
\]
With $k_1=f^2(1+(2\Delta+2\varkappa_1)/n)$ and $k_2=f+k_1$ this gives the following bounds.
\begin{center}
\begin{tabular}{lll}
\toprule
$i$ & $j$ & $\mathcal K_{ij}$ is at most\\
\midrule
$I$ & $I$ & the kernel for a wall at $t_1$, plus $\dfrac{2|t_j|}{|t_i-1-i\varepsilon_0|}\,B_iA_j\,\dfrac{2f^2}n$\\[2mm]
$O$ & $I$ & $k_2A_j\,\dfrac{2|t_j|}{t_i-1}$\\[2mm]
$I$ & $O$ & $\dfrac{4f^2}n\,B_i\,\dfrac{(t_1t_j)^{1/2}}{|t_i-1-i\varepsilon_0|}$\\[2mm]
$O$ & $O$ & $\dfrac{2k_2t_j}{t_i-1}$ if $t_j\le t_i$,\qquad $\dfrac{2k_1(t_it_j)^{1/2}}{t_i-1}$ if $t_j>t_i$\\
\bottomrule
\end{tabular}
\end{center}
The integrals over $O$ in $\mathfrak g$ are elementary and converge for $t_w\to\infty$. We extend them to infinity. So the bound for $\mathfrak g$ does not depend on the position of the wall.

\emph{The sources.} $V=\zeta U_a$, where $\zeta$ rises from $0$ to $1$ between $0.6t_w$ and $0.8t_w$, so $V$ lives on $O$. The proof of Lemma~\ref{lem:decay} works here with the start $x_b=0.18$ of the comparison solution: as $\lambda\le0.1$, there $\varkappa\le2.25$, $\nu\le1.64$ and $h\ge0.0144\,Y^2$ with $Y\ge1260$, so the right side of \eqref{eq:realdisc} is at most $-5.1+1.64$ at $\theta=0.05$, and up to $x=0.6$ the distance has decayed by more than $e^{-30}$. So on $t\ge0.6t_w$, $U_a$ decays like $\exp(-\gamma_0M(1-e^{-ct'})/c)$ in $t'=\log(t_w/t)$ with $c=1.1$. Hence $\int|V|\,dt'\le\mathcal I(0,0,1)/M$, and
\[
  \|GV\|+\|4qpV\|\le5.8\Bigl(\frac{\max(1,0.6^{1-l})\,t_w^{1-l}}{c_\Lambda\Lambda_*^2}\,\frac{\mathcal I(0,0,2)}M\Bigr)^{1/2} .
\]
The part $Z_\#$ of $Z$ that belongs to $V$ is bounded by $\int\mathcal K_{ij}|V_j|\,d\ell_j$ and the last two lines of the table. The cut-off rises like $3u^2-2u^3$ in $x$ between $0.6$ and $0.8$. There $|E\zeta|\le6$, $|E^2\zeta|\le102$, $|EU_a|\le0.53\,M|U_a|$ and $|U_a|\le e^{-0.064M}$, so $|f_U|\le(26M+432)\,e^{-0.064M}$, and $w^{1/2}\|f_U\|$ is added to $S$. The part of $D_a$ that the cut-off takes away is, times $M$, at most $2.7\,M\,e^{-0.064M}$, because $|U_a(x)|\le3.6\,|U_a(0.8)|$ for $x\le0.8$ by \eqref{eq:axisbounds}, and is added to the sum. As $M\ge1195$, both are below $10^{-24}$ and fall when $M$ grows.

\emph{The wall function.} We need a bound for $\psi/T$ on the whole real axis.
\begin{lemma}\label{lem:psiT}
For $0<x\le1$ we have $K^2\psi(x)/T(x)\le C_nx^{1/2}$ with $C_1=2.4642$ and $C_n=1$ for $n\ge2$.
\end{lemma}
\begin{proof}
With $u=(1-q)^{1/2}=n/T^{1/2}$ we have $E\log(\psi/T)=\frac12\beta-q\ge\frac n{2u}-1+u^2$. For $n\ge2$ this is at least $\frac12$. For $n=1$ it falls short of $\frac12$ by $(1-u)(2u^2+2u-1)/(2u)$ if $u>u_0=\frac12(3^{1/2}-1)$. Since $Eq=q(1-q)$, $dy=-2\,du/(u(1-u^2))$, and the whole shortfall is
\[
  \int_{u_0}^1\frac{2u^2+2u-1}{u^2(1+u)}\,du=\Bigl[3\log u+\frac1u-\log(1+u)\Bigr]_{u_0}^1=0.90186\ldots<\log2.4642 .\qedhere
\]
\end{proof}
So $|xK^2\psi_*/T|$ is at most $fC_nx^{3/2}$ on $O$ and at most $fC_n\lambda^{3/2}t_1^{1/2}|t_j|A_j$ on $I$. Since $K^2\le\mathcal Q\,t_w\le150\,t_w$ and $\alpha=\Lambda_*^2t_w^2$, we have $M\le\Lambda_*t_w$. From \eqref{eq:diff}, with $J^2=\int|xK^2\psi_*/T|^2(1+w^{-1})(\mu\Lambda)^{-1}d\ell$,
\begin{equation}\label{eq:endsfinal}
  M|D-D_a|\le\frac{f\Delta}{2M}\,\mathcal I(1,0,1)+\frac M2\,\frac{JS}{1-\mathfrak g}+2.7\,M\,e^{-0.064M} .
\end{equation}
In this bound $\Lambda_*=126$ and $t_w=10$ are the worst case. When $\Lambda_*$ grows at fixed $\mathcal Q$ and $t_w$, $\Lambda$ does not fall at any point of $\Gamma$, because $\cos d>\frac12w^{1/2}$. So $\mathfrak g$ and $J$ do not grow, and $M$ grows at most like $\Lambda_*$. But $MS$ does not grow: in $\|GV\|$ and $\|4qpV\|$ it contains $M^{1/2}\Lambda_*^{-1}$, and in the part with $Z_\#$ the factor $M$ cancels, because $\int|V|\,d\ell\le\mathcal I(0,0,1)/M$. Now let $t_w$ grow. In $J^2$ we extend the integral over $O$ to infinity as well, and then $MJ$ falls like $t_w^{-1/2}$. The bound for $\|GV\|+\|4qpV\|$ does not grow, because $M\ge\Lambda_*(t_w^2-t_w)^{1/2}$. In $\|GZ_\#\|^2$ the part with $t_i<0.6t_w$ contains, apart from factors that do not grow, $t_w^{-1}\int_{t_1}^{0.6t_w}t^{-l-1}dt$. For $l>0$ we extend the integral to infinity, and then this falls. For $l=0$ it is $t_w^{-1}\log(0.6t_w/t_1)$, which still increases at $t_w=10$; we replace it by the larger number $1/(et_1)$ for every $t_w$. With this the bound that is used for $S$ does not grow. What remains is one parameter, $\mathcal Q-n^2\in[0,150-n^2]$, and $711$ cells cover it.
The right side of \eqref{eq:endsfinal} is at most $0.314\cdot0.77$ for $n=1$ and $0.017\cdot0.77$ for $2\le n\le12$, and $\mathfrak g\le0.26$. This proves (i).

\subsection{Small \texorpdfstring{$\lambda$}{lambda}, \texorpdfstring{$\mathcal Q\ge150$}{Q>=150}}
If $n\le11$ and $\Lambda_*\le0.927$, then $k_*\ge(150-n^2)/\Lambda_*\ge31.2$ and $\Lambda_*\le0.03\,k_*$, so Proposition~\ref{prop:damping}(b) applies. Let $\Lambda_*\ge0.927$ for $n\le11$.

We use the same division. Now $I$ is the whole path that Section~\ref{sec:outer} uses for region H at $\lambda_c=1.8366\ldots\cdot10^{-4}$, the geometric mean of $1.801\cdot10^{-4}$ and $1.873\cdot10^{-4}$. It ends at $t_1=1/\lambda_c=5444.7\ldots$, and $0.6t_w\ge t_1$. Now $\varkappa_1=t_1/(t_1-1)=1.0002$. For points of $I$ the matrix and the kernel for a wall at $t_1$ are those of that section, for all $\mathcal Q\ge150$ at once: $\Lambda$ is the smallest value over all $V_\xi$, and the rates of $\psi_*$ and $\psi_*/T$ are the lower bounds $\underline R_1$, $\max(0,\underline R_1-1)$ and so on in item~1 there, which grow with $V_\xi$, although the exact rates do not always. That section takes the smallest $\alpha$ from $K\le L$, among others. This would say nothing at the artificial wall $t_1$ and is not used here: on $I$ the flow contains $\alpha$ only through $\Lambda_*$, and its smallest value is taken. (For $n\ge13$ that section uses $|T|\le(2\alpha)^{2/3}$ at points where $\operatorname{Re}(e^{i\gamma}\dot yT)<0$. On $I$ there are no such points, so no upper bound of $|T|$ is needed.) The weight is $\mu=1$ on the whole path, $I$ and $O$; of the weights of that section only those with $\mu=1$ are used here. On $O$ the first-order terms are now paid by $T$ and not by $h$: $T_1$ is so large that $0.7\,T\ge1+\frac12w^{-1/2}+1.5$ there. The phase is that of part (i), and $0.7\le\cos\gamma$, $(1+\dot\gamma^2)/\cos d\le1.5$. So there
\[
  \Lambda\ge c_\Lambda\Lambda_*^2\,t^2,\qquad c_\Lambda=\Bigl(2^{-1/2}-\tfrac12w^{1/2}-\bigl(2^{-1/2}+\tfrac12w^{1/2}\bigr)\frac{\varepsilon_0}{t_1-1}\Bigr)\Bigl(1-\frac1{t_1}\Bigr),\qquad \varepsilon_0\le\frac{10^{-4}\,\mathfrak d}{\Lambda_*^2},
\]
for every $\Lambda_*>0$. This constant takes the place of the one in part (i).

Here $\beta$ has no upper bound, because $\mathcal Q$ has none, but only quotients matter. Let $r$ be half the square root of the smallest possible value of $T_1$, so $\frac12\beta\ge r\ge6.5$ on $O$. By \eqref{eq:endsdelta} $|\delta|\le\Delta=\max(|\delta_1|,\varkappa_1/(2r-\frac32))<0.1$ there. So $\psi_*$ and $\psi_*/T$ decay away from the wall at least at the rates $r_1=r-\Delta$ and $r_2=r-1-\Delta$.
For $i\in I$ Lemma~\ref{lem:sector} and the monotony of $\beta$ give $|\beta_i|\le1.036\,\beta_k$ for all $k\in O$. Therefore
\[
  |m_{*i}-\varkappa_i|\int_{k\in O}\Bigl|\frac{\psi_{*1}^2T_k}{\psi_{*k}^2T_1}\Bigr|dy_k\le\frac{1.036\,r}{r-\Delta}+\frac{|\delta_i|+|\varkappa_i|}{r_1+r_2} ,
\]
and the table changes accordingly. The parts of the kernel that involve $O$ add at most $2\cdot10^{-6}$ to the gain. $U_a$ decays on $t\ge0.6t_w$ as in Lemma~\ref{lem:decay}, for every $\Lambda_*>0$: since $\lambda\le10^{-4}$, the start $z_b=Y/e^2$ used there for $\Lambda_*\le0$ gives $\varkappa\le1.001$ and $h\ge0.999z^2$, and the same numbers.

The bound is again \eqref{eq:endsfinal}, with $f\le e^\Delta$ and the same two terms of the cut-off, which are below $10^{-240}$ here. On $O$ we have $K^2|\psi_*|/T\le(t/t_w)^{r_2}$. As $K^2\le(2\alpha)^{2/3}$ and $\alpha^{1/2}=\Lambda_*t_w\ge9270$, $M\le1.002\,\Lambda_*t_w$ for every $\mathcal Q$. Hence
\[
  MJ\le1.002\,\Lambda_*\Bigl(\Bigl(\frac{t_1}{t_w}\Bigr)^{2r_2}\int_I\frac{|t|^2A^2(1+w^{-1})}{\mu\Lambda}\,d\ell+\frac{1+w^{-1}}{2r_2\,c_\Lambda\Lambda_*^2}\Bigr)^{1/2} .
\]
This grows at most like $\Lambda_*$ and does not grow with $t_w$, while $\Lambda_*S$ does not grow with $\Lambda_*$ or $t_w$: $\|GV\|$ and $\|4qpV\|$ contain $(\Lambda_*t_w)^{-1}M^{-1/2}$, and $Z_\#$ contains $\int|V|\,d\ell\le\mathcal I(0,0,1)/M$, where $M\ge\Lambda_*(t_w^2-t_w)^{1/2}$. On $I$ the bounds hold for every $\mathcal Q$, as said above. On $O$ they contain $\mathcal Q$ only through $r$, that is through the lower bounds $r_1$ and $r_2$ of the rates and through $\Delta$, and they fall when $r$ grows.
So one evaluation at $\mathcal Q=150$ (for $n\ge13$ at $\mathcal Q=n^2=169$), $t_w=10^4$ and the smallest $\Lambda_*$ covers everything (for $n=12$ the program takes $\Lambda_*=20$, less than needed):
\begin{center}
\begin{tabular}{lcccc}
\toprule
$n$ & $1$ & $2$ to $11$ & $12$ & $\ge13$\\
\midrule
gain on $I$ & $0.198$ & $0.673$ & $0.536$ & $0.776$\\
$M|D-D_a|/0.77\le$ & $3\cdot10^{-6}$ & $8\cdot10^{-6}$ & $3\cdot10^{-7}$ & $4\cdot10^{-6}$\\
\bottomrule
\end{tabular}
\end{center}
$M|D-D_a|$ is this small because the wall is far beyond the critical point: at least $10^4$ times as far in $x=r^2$, so at least $100$ times as far from the axis. This proves (ii).

\subsection{\texorpdfstring{$\lambda\to1$}{lambda -> 1}}
Let $\Delta_\lambda\le10^{-6}$ and $\alpha=A\Delta_\lambda^{-3}$. Then $s\le-14$ means $A\ge\frac12\cdot28^3=10976$. The path is the chord at $30^\circ$ and then the segment $x=1-\Delta_\lambda\varrho e^{-i\vartheta}$, $\vartheta=15^\circ$. On the segment
\[
  |x-\lambda|=\Delta_\lambda\,\mathsf g(\varrho),\qquad \mathsf g(\varrho)=|1-\varrho e^{-i\vartheta}|\ge\sin\vartheta\,\max(1,\varrho) .
\]
Weights: $\mu=|x-\lambda|^3$, $w=0.2$. For $\operatorname{Re}\sigma=-h_0$ the pole moves by $ih_0/\alpha$. This is at most $3\cdot10^{-15}|x-\lambda|$ on the path, and the program allows for $10^{-12}$. So $h_0$ is not mentioned in the rest of this subsection.

\emph{The matrix.} On the segment $d=-60^\circ-\frac12\arg x+\frac12\arg(1-\varrho e^{-i\vartheta})$ lies between $-60^\circ$ and $22.5^\circ$. Where $-60^\circ+\frac12\arg(1-\varrho e^{-i\vartheta})<0$, that is for $\varrho<1.225$, $\frac12\arg x$ is below $1.6\cdot10^{-7}$. Farther from the wall $\frac12\arg x$ brings $d$ closer to $0$, or $\cos d>1-10^{-12}$. So for all $\Delta_\lambda\le10^{-6}$ we leave $\arg x$ out and subtract $2\cdot10^{-7}$ from $\cos d$. The price of the first-order terms is at most $9.27\,|b|/(\cos d\,A\mathsf g^3)$. The contribution of $T$ is positive, except far from the wall for small $k$, where $|T|\le L^2$ is below $10^{-6}|b|$. So
\[
  \Lambda\ge c(\varrho)|b|,\qquad c(\varrho)=\cos d-\tfrac12w^{1/2}-\frac{9.27}{\cos d\,A\,\mathsf g^3}-0.001>0 .
\]
On the chord $\Lambda\ge0.27|b|$.

\emph{The core flow, for all $n$ and $k$.} Let $\psi_*=\psi h$ and $F_n$ as in \eqref{eq:Fn}. We claim $|h_i/h_j|\le b_n$ for all points of the path, with $b_1=18.4$, $b_2=6.9$, $b_3=4.5$, decreasing in $n$ and independent of $\Delta_\lambda$ and $k$.
Up to the distance $\varrho_0=0.001$ from the wall $|h'/h|\le\mathfrak r_0(|x|)$ by the proof of Lemma~\ref{lem:coresector}, $|x|$ increases along the path and $|dx|\le2^{1/2}d|x|$. So this part contributes at most the factor $F_n^{-2^{1/2}}$. On the last piece let $\rho=|1-x|$ and $H=\sup|h|$. The derivative of $x\psi^2h'/T$ is $-n^2\psi^2h/(T^2\varphi)$,
$|\psi^2/T|$ increases towards the wall, $|T|\ge n^2$, and $|\varphi|\ge\sin\vartheta\max(\rho,\Delta_\lambda)$. Hence
\[
  |h'(\rho)|\le1.0011\Bigl\{|h'(\varrho_0)|+\frac H{\sin\vartheta}\Bigl(1+\log\frac{\varrho_0}{\max(\rho,\Delta_\lambda)}\Bigr)\Bigr\} .
\]
The logarithm is integrable. With $u_1=1.0011/(0.96(n+1))$ and $u_2=2.0022\,\varrho_0/\sin\vartheta$ we get $|h-h(\varrho_0)|\le u_1|h(\varrho_0)|+u_2H$, so $H\le\frac{1+u_1}{1-u_2}|h(\varrho_0)|$ and $|h|\ge\bigl(1-u_1-u_2\frac{1+u_1}{1-u_2}\bigr)|h(\varrho_0)|$. This proves the claim.

\emph{The gain.} In \eqref{eq:endskernel} the quotients of $\psi$ and $T$ are at most $1$ on the chord by Lemma~\ref{lem:sector}. On the segment $|\psi|$ increases towards the wall, $\cos15^\circ(n^2+k^2|x|)\le|T|\le n^2+k^2$ and $|x|\ge0.366$, so they are at most $1/(0.366\cos15^\circ)<2.9$. This gives
\[
  \mathcal K_{ij}\le\frac{5.8\,b_n^2|x_j|}{\Delta_\lambda\mathsf g_i}\Bigl(C+\frac{\min(\varrho_i,\varrho_j)}{\mathsf g_i}+\mathbf 1_{\varrho_i<\varrho_j}\Bigr),
\]
where $C=1.691+\sup_x|xh'/h|\int_x^1|dx'|/|x'|$ with the integral along the path. Up to the distance $\varrho_0$ from the wall the second number is at most $0.56$ by $|h'/h|\le\mathfrak r_0(|x|)\le((n+1)(\lambda-|x|))^{-1}$, and on the last piece it is at most
\[ \frac{u_1+\frac12u_2H_0}{1-u_1-u_2H_0}\le1.13,\qquad H_0=\frac{1+u_1}{1-u_2}, \]
for every $\Delta_\lambda$: the bound for $h'$ above contains a logarithm that grows when $\Delta_\lambda$ falls, but $|x|$ increases towards the wall, so $|x|\int_x^1|dx'|/|x'|\le\rho$, and $\rho\bigl(1+\log(\varrho_0/\max(\rho,\Delta_\lambda))\bigr)\le\varrho_0$ for $0\le\rho\le\varrho_0$. The program uses $1.22$ for $n=1$ and $0.709$ for $n\ge2$, where the bound is at most $0.55$. So $C$ is one number for all $\Delta_\lambda$. The first number bounds $\frac12|\beta_i|\int_{k>i}\exp\bigl(-\frac12\int_i^k\operatorname{Re}(\dot y\beta)\,d\ell\bigr)\,d\ell_k$: $|\beta_i|\le\beta(|x_i|)/\cos15^\circ$ by Lemma~\ref{lem:sector}, and $\operatorname{Re}(\dot y\beta_k)\ge\cos45^\circ\cos30^\circ\,\beta(|x_k|)$ for all $k$ beyond $i$, because $0\le\arg\beta\le\arg x\le30^\circ$ and $\dot y$ points at most $45^\circ$ downwards; $1/(\cos15^\circ\cos45^\circ\cos30^\circ)<1.691$. In $\mathfrak g$ all powers of $\Delta_\lambda$ cancel except one, so $\mathfrak g\le\mathrm{const}\cdot\Delta_\lambda$. For $n=1$ and $\Delta_\lambda=10^{-6}$ it is at most $0.0006$.

\emph{Start of $U_a$.} Let $m_a$, $m_0$ and $\delta=|m_a-m_0|/|m_0|$ be as in \eqref{eq:disc}, and $\nu=|q-Em_0/m_0|$. The equation $E(m_a-m_0)=-(m_a-m_0)(m_a+m_0-q)+m_0(q-Em_0/m_0)$ gives along any path, as in \eqref{eq:disc} but with $q-Em_0/m_0$ kept together,
\begin{equation}\label{eq:endsdisc}
  \dot\delta\le-\delta\bigl(2\operatorname{Re}(\dot ym_0)-\delta|m_0|-\nu\bigr)+\nu .
\end{equation}
On the real axis below $\lambda$ we have $\nu\le\frac12\cdot1.001\max(1,1+|\varkappa|)$ and $\operatorname{Re}m_0\ge0.7071\,|m_0|$. So the disc $\delta\le0.35$ is not left as long as $|m_0|\ge3.63\max(1,|\varkappa|)$. This is true from $\alpha\lambda x=110$ up to $|x-\lambda|=\Delta_\lambda$. That $m_a$ is in the disc follows by comparison with the solution that starts at $m_0$ at $\alpha\lambda x=110$. For $h_0>0$ there is $T-h_0x$ in place of $T$ on the real axis, and it may be negative. The two bounds allow for this, because $h_0x/|b|=h_0/(\alpha|x-\lambda|)\le\mathfrak d\Delta_\lambda^2/A$.
The rest of the way is short: in $\upsilon=(x-\lambda)/\Delta_\lambda$ along the real axis from $-1$ to $-0.3$, and then on a straight line above $\upsilon=0$ to the point $\varrho=0.82$ of the segment. There $b\Delta_\lambda^2=-iAx\upsilon$, and $T=0$ is the worst case. Indeed, with $\varpi_0=\frac12\arg(T+b)\in[-45^\circ,45^\circ]$ and $\arg\dot y\in[0^\circ,23^\circ]$, $|T+b|\ge|b|$ up to a factor $1-10^{-11}$, because $0\le\arg T\le\Delta_\lambda$ there. From $ET=qT$ and $Eb=(1+\varkappa)b$ we get
\[
  \nu=\frac{|qT+(2q-1-\varkappa)\,b|}{2|T+b|}\le\frac{|\varkappa|}2+1.01,
\]
since $q+|2q-1|\le2$. A step $d\upsilon$ has the length $\Delta_\lambda|d\upsilon|/|x|$ in $y$, so the load per $|d\upsilon|$ is at most $\frac1{2|\upsilon|}+1.02\,\Delta_\lambda$; the program allows for $3\Delta_\lambda$. And $2\operatorname{Re}(\dot ym_0)-\delta|m_0|$ increases with $|T|$, because its derivative has the sign of $\cos(\arg\dot y+\arg T-\varpi_0)-\frac12\delta\cos(2\varpi_0-\arg T)\ge0.37-0.18-10^{-5}$. So \eqref{eq:endsdisc} becomes an inequality in $\upsilon$ that does not contain $k$, and $\Delta_\lambda$ only in terms that fall with it.
It gives $\delta\le0.035$ at $\varrho=0.82$. From there to the wall we start it again with $0.35$, and integrate $|U_a|\le\exp\bigl(-\int(\cos d-\delta)|m_0|\,d\ell\bigr)$, where $|m_0|\,d\ell\ge\frac12(A\mathsf g)^{1/2}d\varrho$ is free of $\Delta_\lambda$ too. Before $\varrho=0.82$ $|U_a|$ is not larger than there: for $x\le0.42$ it increases because $\operatorname{Re}m_a\ge\frac12y\cot y>0$ with $y^2=\mathfrak dx$, as in the proof of Lemma~\ref{lem:decay}, and beyond because the distance from the comparison solution, which lies in the disc, has decayed by a factor $e^{-N}$ with $N>10^{10}$.

\emph{The part of $D_a$ beyond the cut-off.} This is the last integral in the formula of Step~4 in Section~\ref{sec:strip}, times $M$. From $\varrho=0.8$ on, where $\zeta=0$, we take it along the way of $U_a$ that was just described. There $|K^2\psi/T|\le2.4642/\cos15^\circ<2.9$ by Lemma~\ref{lem:psiT}, because $|\psi(x)|\le\psi(|x|)$ by the product in the proof of Lemma~\ref{lem:sector}, $|T(x)|\ge T(|x|)\cos(\frac12\arg x)$ and $|x|\le1$. So it is at most $\frac M2\cdot2.9\int|U_a||dx|$. Let $u$ be the bound for $|U_a|$ at $\varrho=0.8$; nowhere farther on the way $|U_a|$ is larger.
The pieces from $\varrho=0.8$ to $0.82$, the straight line, and the axis from $\upsilon=-0.3$ to $-1$ have the lengths $0.02$, $0.56$ and $0.7$ in units of $\Delta_\lambda$. For $\upsilon\le-1$ and $x\ge0.42$ we have $\operatorname{Re}m_a\ge(0.7071-0.35)|m_0|$ with $|m_0|\ge\frac12|b|^{1/2}$, so in $|\upsilon|$ the logarithm of $|U_a|$ falls at least at the rate $0.17\,(A|\upsilon|)^{1/2}\ge17$. This part adds at most $u/17$, and the part with $x\le0.42$ at most $\Delta_\lambda^{-1}e^{-9/\Delta_\lambda}u$. Together $\int|U_a||dx|\le1.4\,\Delta_\lambda u$. The program takes $6\,\Delta_\lambda u$.

\emph{The wall function.} As $K^2\le L^2=(2\alpha)^{2/3}$, here $M\Delta_\lambda\le\mathsf M:=\bigl((2A)^{2/3}+A\bigr)^{1/2}$, which is $(784+A)^{1/2}$ at $A=10976$. The cut-off acts between $\varrho=0.8$ and $0.6$. In \eqref{eq:diff} the term with $\psi_*-\psi$ is of order $\Delta_\lambda\log(1/\Delta_\lambda)$, and the sources except those of the cut-off are of order $\Delta_\lambda$. The cut-off and the part of $D_a$ beyond it keep their size when $\Delta_\lambda\to0$, but they contain a power of $e^{-A^{1/2}}$.
All bounds that we use decrease when $A$ increases or $\Delta_\lambda$ decreases, for these reasons. The integrals over the segment are taken up to $\varrho=\infty$, beyond $\varrho=10^4$ and on the chord in closed form, so their range does not depend on $\Delta_\lambda$. $c(\varrho)$ grows with $A$. In \eqref{eq:endsdisc} $A$ stands only in the damping and $\Delta_\lambda$ only in the additions named above. So the bound $\bar\delta(\varrho)$ for $\delta$ at $A=10976$, $\Delta_\lambda=10^{-6}$ holds for all others as well, and
\[
  |U_a|\le e^{-A^{1/2}P(\varrho)},\qquad P(\varrho)=\frac12\int_0^\varrho\mathsf g^{1/2}(\cos d-\bar\delta)\,d\varrho',
\]
with one function $P$ for all $A$ and $\Delta_\lambda$. Apart from integrals of this kind the terms with the kernel, $V$ and $Z_\#$ contain $\mathsf M/A$, and those of the cut-off at most $\mathsf M^2/A$ or $\mathsf M$ times $e^{-A^{1/2}P(0.6)}$, where $A^{1/2}P(0.6)\ge13$. All of these fall when $A$ grows. The term with $\psi_*-\psi$ needs one more reason, because it contains $\mathsf M\int_0^R\varrho|U_a|\,d\varrho$ with $R=0.8$. Here $\mathsf MA^{-1/2}$ falls, and $\mathsf F(a)=a\int_0^R\varrho\,e^{-aP(\varrho)}d\varrho$, $a=A^{1/2}$, remains. The lower bound for $P'$ that the program uses is constant on each of its cells; we take it as the definition of $P'$, and it is tested that $0.15\le P'\le0.24$ on $[0,R]$. With $t=a\varrho$ and $u=aP(t/a)$, so that $0.15\,t\le u\le0.24\,t$,
\[
  a^2\mathsf F'(a)=\int_0^{aR}t\,(1-u)\,e^{-u}\,dt .
\]
For $t\le1/0.15$ we have $u<2$, where $(1-u)e^{-u}$ falls, so this part is at most $\int_0^{1/0.15}t(1-0.15\,t)e^{-0.15t}dt=(3/e-1)/0.15^2<4.61$. For larger $t$ the integrand is at most $-t(0.15\,t-1)e^{-0.24t}$, and since $aR>83$ this part is below $-7.88$. So $\mathsf F'<0$, and the term falls when $A$ grows. Upper sums at $A=10976$, $\Delta_\lambda=10^{-6}$:
\begin{center}
\begin{tabular}{lccccccc}
\toprule
$n$ & $b_n$ & gain & $\psi_*-\psi$ & cut-off & other sources & beyond & $M|D-D_a|/0.77\le$\\
\midrule
$1$ & $18.4$ & $0.0006$ & $0.009$ & $0.004$ & $0.047$ & $0.0002$ & $0.059$\\
$2$ & $6.9$ & $0.0001$ & $0.002$ & $0.002$ & $0.003$ & $0.0002$ & $0.006$\\
$3$ & $4.5$ & $0.0001$ & $0.001$ & $0.001$ & $0.001$ & $0.0002$ & $0.003$\\
\bottomrule
\end{tabular}
\end{center}
All entries are rounded up. The last column is rounded up from the unrounded sum, so it can be smaller than the sum of the printed numbers. As $b_n$ decreases with $n$, $n=1$ is the worst case. This proves (iii). \qed

\section{Small disturbances die out}\label{sec:nonlinear}

Theorem~\ref{thm:main} treats one wavenumber at a time. We now show that at a fixed Reynolds number it holds for all waves together, and for the full Navier--Stokes equations if the disturbance is small. No computation is needed for this
step. It follows the pattern of Romanov's theorem for plane Couette flow \cite{Romanov}.

Let $\mathbb D$ be the unit disc and $\Omega=\mathbb D\times\mathbb R$ (the infinite pipe) or $\Omega=\mathbb D\times(\mathbb R/\ell\mathbb Z)$ (disturbances of period $\ell$). The disturbance $u$ of the flow $V e_z$ satisfies
\begin{equation}\label{eq:ns}
  u_t+V\partial_zu+u_rV'e_z+(u\cdot\nabla)u+\nabla p=\tfrac1{\mathrm{Re}}\Delta u,\qquad \nabla\cdot u=0,\qquad u=0\ \text{ on }\partial\Omega ,
\end{equation}
with $p$ periodic in the second case, so that the mean pressure gradient is that of the laminar flow. Let $H$ be the closure in $L^2(\Omega)^3$ of the smooth divergence-free fields with compact support in $\Omega$, and $\mathbb P$ the orthogonal projection onto $H$.

A \emph{strong solution} of \eqref{eq:ns} is a function $u\in C([0,\infty);H)$ that is differentiable in $H$ and has values in $H^2(\Omega)$ for $t>0$, and that is continuous for $t\ge0$ in the domain of a fractional power $A^\gamma$, $\frac34<\gamma<1$, of the Stokes operator $A=-\mathrm{Re}^{-1}\mathbb P\Delta$.
\begin{theorem}\label{thm:nonlinear}
Let $\mathrm{Re}>0$. In the infinite pipe let $\delta=5.79/\mathrm{Re}$. In the pipe with period $\ell$ let $0<\delta<j_{0,1}^2/\mathrm{Re}$, where $j_{0,1}^2=5.78318\ldots$ There are $\rho,C>0$ that depend on $\mathrm{Re}$, $\delta$ and $\Omega$, such that the following holds. If $u_0\in H\cap H^2(\Omega)$ vanishes on $\partial\Omega$ and
$\|u_0\|_{H^2}\le\rho$, then \eqref{eq:ns} has a unique strong solution with $u(0)=u_0$ for all $t\ge0$, and
\[
  \|u(t)\|_{H^1}+\|u(t)\|_{L^\infty}\le C\,e^{-\delta t}\,\|u_0\|_{H^2} .
\]
\end{theorem}
So at every Reynolds number a disturbance has to exceed a certain size to make the flow turbulent. The theorem does not say how large $\rho$ and $C$ are. For the periodic pipe no rate above $j_{0,1}^2/\mathrm{Re}$ is possible: $u=\epsilon\,e^{-j_{0,1}^2t/\mathrm{Re}}J_0(j_{0,1}r)\,e_z$ is an exact solution of \eqref{eq:ns} for every $\epsilon$, a slow change of the flow rate. In the infinite pipe this solution has infinite energy, and the rate is faster.

\subsection{All wavenumbers at once}
For $n\in\mathbb Z$ and $k\in\mathbb R$ let $\mathcal V_{n,k}$ be the space of fields $u(r)e^{in\theta}$ in $H^1_0(\mathbb D)^3$ (in cylindrical components) with $\nabla_h\cdot u_h+iku_z=0$, where $u_h=(u_r,u_\theta)$ and $\nabla_h$ are the parts in the cross-section, and
\[
  b_k(u,\phi)=\frac1{\mathrm{Re}}\int_{\mathbb D}\bigl(\nabla_hu\cdot\nabla_h\bar\phi+k^2u\cdot\bar\phi\bigr)+\int_{\mathbb D}\bigl(ikV\,u\cdot\bar\phi+V'u_r\bar\phi_z\bigr).
\]
Let $\delta_1=\mathfrak d/\mathrm{Re}=5.79/\mathrm{Re}$. A number $s$ is an eigenvalue in Theorem~\ref{thm:main} if and only if some $u\neq0$ in $\mathcal V_{n,k}$ satisfies $s\int u\cdot\bar\phi+b_k(u,\phi)=0$ for all $\phi\in\mathcal V_{n,k}$, because weak solutions are smooth.

\begin{lemma}\label{lem:gap}
For every $\mathrm{Re}>0$ there are $\delta_0>\delta_1$ and $C$ such that for all $n\in\mathbb Z$ and $k\in\mathbb R$ with $(n,k)\ne(0,0)$, $\operatorname{Re}s\ge-\delta_0$, $u\in\mathcal V_{n,k}$ and $f\in L^2(\mathbb D)^3$
\begin{equation}\label{eq:resolvent}
  s\int_{\mathbb D}u\cdot\bar\phi+b_k(u,\phi)=\int_{\mathbb D}f\cdot\bar\phi\quad\text{for all }\phi\in\mathcal V_{n,k}\qquad\Longrightarrow\qquad\|u\|\le C\|f\| .
\end{equation}
\end{lemma}
\begin{proof}
Suppose not. Then there are $(n_j,k_j)\ne(0,0)$ and $s_j,u_j,f_j$ as in \eqref{eq:resolvent} with $\operatorname{Re}s_j\ge-\delta_1-1/j$, $\|u_j\|=1$ and $\|f_j\|\le1/j$. Take $\phi=u_j$. Since $|V'|\le2$ and $2|u_r||u_z|\le|u|^2$, the real part gives
\[
  \operatorname{Re}s_j+\frac1{\mathrm{Re}}\bigl(\|\nabla_hu_j\|^2+k_j^2\bigr)\le1+\frac1j ,
\]
and the imaginary part gives $|\operatorname{Im}s_j|\le|k_j|+1+1/j$. So $s_j$, $k_j$ and $\|\nabla_hu_j\|$ are bounded. The components $u_x\pm iu_y$ have the angular dependence $e^{i(n\pm1)\theta}$ and $u_z$ has $e^{in\theta}$, hence
$\|\nabla_hu_j\|\ge|n_j|-1$, and $n_j$ is bounded too. For a subsequence $n_j=n$ is constant, $k_j\to k$, $s_j\to s$ with $\operatorname{Re}s\ge-\delta_1$, and $u_j\to u$ weakly in $H^1_0(\mathbb D)$ and strongly in $L^2(\mathbb D)$. So $\|u\|=1$ and $u\in\mathcal V_{n,k}$.

\emph{The case $k\neq0$.} For $\phi\in\mathcal V_{n,k}$ the fields $\phi_j=(\phi_h,\tfrac{k}{k_j}\phi_z)$ belong to $\mathcal V_{n,k_j}$ and converge to $\phi$ in $H^1$. In the limit $s\int u\cdot\bar\phi+b_k(u,\phi)=0$, so $s$ is an eigenvalue with $\operatorname{Re}s\ge-\delta_1$. This contradicts Theorem~\ref{thm:main}.

\emph{The case $k=0$.} Now $\nabla_h\cdot u_h=0$. Either $k_j=0$ for infinitely many $j$. Then $n\ne0$, and the limit equation holds for all $\phi\in\mathcal V_{n,0}$. Or we may assume $k_j\neq0$ for all $j$. Then the divergence condition for $u_j$ gives $\int_{\mathbb D}u_{j,z}=0$, hence $\int_{\mathbb D}u_z=0$, and the limit
equation holds for all $\phi\in\mathcal V_{n,0}$ with $\int_{\mathbb D}\phi_z=0$: there is $b\in H^1_0(\mathbb D)^2$ with $\nabla_h\cdot b=-i\phi_z$ \cite[Section~III.3]{Galdi}. We may take only the part of $b$ with the angular dependence $e^{in\theta}$ in cylindrical components, because the divergence does not mix these parts. Then $\phi_j=(\phi_h+k_jb,\phi_z)\in\mathcal V_{n,k_j}$ converges to $\phi$.
In both cases all $\phi=(\phi_h,0)$ are allowed. As $V'u_r\bar\phi_z=0$ for them, $u_h\ne0$ would be an eigenfunction of the Stokes operator in the disc, and $s\,\mathrm{Re}=-j_{|n|+1,m}^2\le-j_{1,1}^2<-14$. So $u_h=0$. Then $\phi=(0,u_z)$ is allowed and gives $-s\,\mathrm{Re}\,\|u_z\|^2=\|\nabla_hu_z\|^2$. For $n\ne0$ the right side is at least $j_{1,1}^2\|u_z\|^2$. For $n=0$ all $k_j$ are different from $0$, so $u_z$ is radial with $\int_{\mathbb D}u_z=0$. For such functions the smallest value of $\|\nabla_hu_z\|^2/\|u_z\|^2$ is $j_{2,1}^2>26$, attained by $J_0(j_{2,1}r)-J_0(j_{2,1})$. Hence $u_z=0$ in all cases, which contradicts $\|u\|=1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:nonlinear}}
Let $A=-\mathrm{Re}^{-1}\mathbb P\Delta$ be the Stokes operator in $H$. It is self-adjoint and positive, with a positive lower bound by the Poincar\'e inequality in the cross-section. Its domain consists of the $u\in H\cap H^2(\Omega)$ that vanish on $\partial\Omega$, and $\|u\|_{H^2}\le C\|Au\|$. For the infinite pipe see \cite{FarwigKozonoSohr}; for the periodic one it follows from the interior and boundary estimates of \cite[Sections~IV.4 and~IV.5]{Galdi}, which are local, by covering one period.
Let $\mathcal L=A+B$ with $Bu=\mathbb P(V\partial_zu+u_rV'e_z)$. Since $\|Bu\|\le C\|u\|_{H^1}\le C'\|A^{1/2}u\|$, the operator $\mathcal L$ with the domain of $A$ is sectorial \cite[Corollary~1.4.5]{Henry}.

\emph{The spectrum of $\mathcal L$.} In the infinite pipe the real parts in the spectrum are at least $\delta_0>\delta_1$. In the periodic pipe the smallest one is $j_{0,1}^2/\mathrm{Re}$. To see this let first $\Omega$ be the infinite pipe, $\operatorname{Re}s\ge-\delta_0$, $u$ in the domain of $\mathcal L$ and $(s+\mathcal L)u=f$. A Fourier series in $\theta$ and a Fourier integral or series in $z$ turn this into \eqref{eq:resolvent} for almost every $k$, or in the periodic case for every $k\in\frac{2\pi}\ell\mathbb Z$. The pressure drops out: what $\mathbb P$ removes is a gradient $\nabla p$ in $L^2(\Omega)^3$, although $p$ itself need not be in $L^2$ in the infinite pipe. We transform $\nabla p$. As its curl is zero, for almost every $k\ne0$ the transform is $(\nabla_hp_k,ikp_k)$, where $p_k\in H^1(\mathbb D)$ is that of $\partial_zp$ divided by $ik$, and
$\int_{\mathbb D}(\nabla_hp_k,ikp_k)\cdot\bar\phi=0$ for $\phi\in\mathcal V_{n,k}$ by the divergence condition. In the periodic case $p$ is periodic, and this holds for $k=0$ too.
By Lemma~\ref{lem:gap} and Plancherel $\|u\|\le C\|(s+\mathcal L)u\|$. So $s+\mathcal L$ is injective and has closed range for all these $s$, and its index is constant there. It is surjective for large real $s$, hence for all of them. In the periodic pipe the fields with $n=k=0$ form an invariant subspace, and so do all others together. On the others the same argument applies. On the subspace $n=k=0$ we have $u_r=0$, and $\mathcal L$ is self-adjoint with the eigenvalues $j_{0,m}^2/\mathrm{Re}$ (for $u_z$) and $j_{1,m}^2/\mathrm{Re}$ (for $u_\theta$).

\emph{The nonlinear equation.} Fix $\frac34<\gamma<1$ and let $H^\gamma$ be the domain of $A^\gamma$ with the norm $\|A^\gamma u\|$; it is also that of the fractional power of $\mathcal L$, with an equivalent norm \cite[Theorem~1.4.8]{Henry}. From $\|u\|_{L^\infty}\le C\|u\|_{H^2}^{3/4}\|u\|^{1/4}$ and $\|u\|_{H^1}\le C\|A^{1/2}u\|$ we get, with $A^{-\gamma}f=c_\gamma\int_0^\infty\tau^{-\gamma}(\tau+A)^{-1}f\,d\tau$ and $\|(\tau+A)^{-1}f\|_{L^\infty}\le C(1+\tau)^{-1/4}\|f\|$, which is integrable against $\tau^{-\gamma}$ for $\gamma>\frac34$,
\[
  \|u\|_{L^\infty}+\|u\|_{H^1}\le C\|A^\gamma u\| ,\qquad \|\mathbb P(u\cdot\nabla)v\|\le\|u\|_{L^\infty}\|\nabla v\|\le C\|A^\gamma u\|\,\|A^\gamma v\| .
\]
So $u\mapsto\mathbb P(u\cdot\nabla)u$ is locally Lipschitz from $H^\gamma$ to $H$ and quadratic at $0$. Equation \eqref{eq:ns} is $u_t+\mathcal Lu+\mathbb P(u\cdot\nabla)u=0$, where $\nabla p$ is again the part that $\mathbb P$ removes, so $p$ is unique up to a function of $t$. For every $\delta$ of the theorem there is $\delta_2>\delta$ such that the real parts in the spectrum of $\mathcal L$ are at least $\delta_2$.
By the principle of linearised stability \cite[Theorem~5.1.1]{Henry} there are $\rho'$ and $C$ such that $\|A^\gamma u_0\|\le\rho'$ implies a unique solution for all $t\ge0$ with $\|A^\gamma u(t)\|\le Ce^{-\delta t}\|A^\gamma u_0\|$.
As $\|A^\gamma u_0\|\le C\|u_0\|_{H^2}$, the theorem follows. \qed

\begin{remark}
If the flux is kept fixed in the periodic pipe instead of the mean pressure gradient, the mean pressure gradient depends on $t$. The same proof holds in the space $H_0$ of the fields in $H$ without flux, if $\mathbb P$ is replaced by the projection onto $H_0$, which also removes the mean of the axial component. Only $n=k=0$ changes. There $u_z$ has no flux and its equation contains a constant, the smallest eigenvalues are $j_{2,1}^2/\mathrm{Re}$ for $u_z$ and $j_{1,1}^2/\mathrm{Re}$ for $u_\theta$, and the theorem holds with $\delta=5.79/\mathrm{Re}$ as in the infinite pipe.
\end{remark}

\section{The computations and how they were checked}\label{sec:programs}

The proof uses a computer in the places listed in the table. Each program proves inequalities on cells that fill a set of parameters, and in every case finitely many cells are enough: the limits $\alpha\to\infty$, $k\to0$, $n\to\infty$, $\lambda\to0$ and $\lambda\to1$ are end points of cells in scaled variables, or they are taken by hand.
\begin{center}
\small
\begin{tabular}{llrl}
\toprule
What is proved & Result & Cells & Parameters\\
\midrule
Auxiliary problem, bounded $\alpha$ & \ref{prop:auxiliary} & $1{,}979$ & $\alpha,k^2$\\
$D\ne0$ for bounded $\alpha$, $n\ge1$ & \ref{prop:boxes} & $487{,}654$ & $\alpha,k^2,\omega$\\
$D\ne0$ for $n=0$, $\alpha\le10^5$ & \ref{prop:axisymmetric} & $6{,}023$ & $\alpha,k^2,\lambda$\\
Range of $\lambda$ & \ref{lem:limits} & $32{,}350$ & $k^2$\\
Lower bound of $D_a$, $n=0$, $|s|\le14$ & \ref{prop:Da} & $350$ & $s,\kappa$\\
Lower bound of $D_a$, $|s|\ge14$ & \ref{prop:Da} & $40+240$ & $K^2/M^2$, $\alpha/M^3$\\
Core flow, $S_n(q)$ & \ref{lem:table} & $11{,}447$ & $q$\\
Critical layer near the wall, $K^2\le150$ & \ref{prop:wall} & $10{,}567$ & $s,k^2,\varepsilon$\\
Critical layer near the wall, $K^2\ge150$ & \ref{prop:wall} & $8{,}984$ & $s,\kappa,\nu,\varepsilon$\\
Critical point beyond the wall & \ref{prop:right} & $12{,}000$ & $\kappa,s$\\
Core matrix & \ref{prop:corematrix} & $167{,}552$ & $k_*,\Lambda_*$\\
Outward from the core & \ref{prop:outward} & $120{,}032$ & $\Lambda_*,Y,q$\\
Start of $U_a$ on the complex path & \ref{prop:strip}, \ref{prop:large} & $1{,}196$ & $\lambda$\\
Complex path, $\mathcal Q\le150$ & \ref{prop:strip} & $18{,}836$ & $k^2\lambda,\lambda$\\
Complex path, $\mathcal Q\ge150$ & \ref{prop:large} & $7{,}549$ & $\lambda$\\
Small $\lambda$ & \ref{prop:ends} & $711$ & $k^2\lambda$\\
\bottomrule
\end{tabular}
\end{center}
Propositions~\ref{prop:negative} and \ref{prop:damping} and the rest of Proposition~\ref{prop:ends} need a few suprema in one or two variables, which are bounded on cells as well, and Lemma~\ref{lem:decay} uses the intervals of $\Lambda_*$ of Proposition~\ref{prop:outward}.

\subsection{Arithmetic and rounding errors}\label{sub:rounding}

The programs use four kinds of arithmetic.

\emph{Balls and intervals.} The boxes of Proposition~\ref{prop:boxes}, the case $n=0$ (Proposition~\ref{prop:axisymmetric}), the range of $\lambda$ (Lemma~\ref{lem:limits}), the bound of $D_a$ for $|s|\ge14$ (Proposition~\ref{prop:Da}) and the core flow $S_n(q)$ (Lemma~\ref{lem:table}) are computed with balls or intervals that contain
the exact numbers at every step. So are the zeros $j_{n,m}$ and the coefficients of the eigenfunctions in the proof of Proposition~\ref{prop:auxiliary}. For the boxes the balls have double-precision centres and a radius to which every operation adds a proved bound of its rounding error. The others use the Arb library \cite{Arb} with $80$ to $120$ bits, for the zeros and the eigenfunctions with $200$ to $1200$, or the intervals of the mpmath library with $30$ digits.

\emph{Discs for polynomials.} For $D_a$ with $|s|\le14$, and for the trial functions of Section~\ref{sec:wall}, the coefficients of polynomials come from an approximate solution of linear equations. They need no proof, because any coefficients are allowed. The residuals of these polynomials are then computed with complex discs. A sum of $m$ products
$a_jb_j$ adds $4(m+8)\,2^{-53}\sum|a_jb_j|$ to the radius, which is more than its rounding error.

\emph{Matrices with an error.} In the proof of Proposition~\ref{prop:auxiliary} every matrix is stored in double precision together with a bound of its error in the $2$-norm. Each sum and product adds a proved bound of its rounding error, and positivity is tested as described in Section~\ref{sub:form}.

\emph{Double precision.} The other programs evaluate the bounds of this paper in double precision: finite sums, products, quotients, elementary functions, maxima, and recursions along a path. What counts for the proof are runs of these programs in which every number carries a bound of its own rounding error.

Everything that is computed in double precision, the balls, discs and matrices above included, rests on the standard of floating-point arithmetic:
\begin{equation}\label{eq:ieee}
  \parbox{0.8\textwidth}{the machine follows the IEEE standard 754, so a sum, difference, product, quotient or square root in double precision is the exact result, rounded to a nearest number.}
\end{equation}
Without underflow and overflow the relative error of such an operation is at most $u=2^{-53}$. Together with the correct work of the compilers and interpreters, of NumPy, which carries out these operations on arrays (products of matrices and the Cholesky factorisation with the libraries BLAS and LAPACK), and of the two libraries just named, this is the usual basis of a computer-assisted proof, and nothing more is assumed. By the same standard comparisons, changes of sign, products with powers of two without underflow and overflow, the splitting of a number into mantissa and exponent and the choice of the nearest whole number are exact. The bounds for sums and for products of matrices hold for every order of the terms.

\emph{Elementary functions.} No number that enters a bound comes from an exponential, a logarithm, a power or a trigonometric function of the NumPy and C libraries. The programs calculate these functions with the operations in \eqref{eq:ieee} only, and the errors are bounded by proof. The bounds that follow hold apart from underflow, for which $10^{-300}$ is added, and for $\sin$ and $\cos$ if $|x|\le10^5$; for larger $|x|$ these two are left undefined. For $e^x$ put $x=k\log2+r$ with a whole number $k$ and $|r|<0.35$, and take the Taylor polynomial of degree $13$ in $r$; the relative error is at most $3.1\,u$.
For $\log x$ with $x=2^km$, $0.7<m<1.42$, take $12$ terms of the series of $2\operatorname{artanh}\frac{m-1}{m+1}$; it is at most $5.3\,u$. For $\sin x$ and $\cos x$ subtract a multiple of $\pi/2$, written in three parts, and take Taylor polynomials of degree $17$ and $16$; a value $v$ has an error of at most $1.6\,u+3\,u|v|$.
For the angle of a point let $t\le1$ be the quotient of the moduli of its coordinates and $j$ the whole number nearest to $8t$. Then $\arctan t=\arctan\frac j8+\arctan r$ with $r=(t-\frac j8)/(1+\frac{tj}8)$, $|r|\le\frac1{16}$, and seven terms of the series for $\arctan r$ are enough; with the quadrants the relative error is at most $9\,u$.

All other functions are built from these. $\arcsin x$ and $\arccos x$ are angles of points with the coordinates $x$ and $((1-x)(1+x))^{1/2}$. The complex exponential, logarithm and square root are written with real functions of the two parts, and the modulus is $(x^2+y^2)^{1/2}$. A power $x^p$ with $4p\in\mathbb Z$ and $|p|\le64$ is formed by products and square roots. Any other one, and every entry of a list of exponents that are not all whole numbers of modulus at most $64$, is $e^{p\log x}$, and $\log(e^x+e^y)=\max(x,y)+\log(1+e^{-|x-y|})$. The Gamma function, which occurs in the numbers $F_n$ of \eqref{eq:Fn} and in one constant of Section~\ref{sec:negative}, comes from Stirling's series.
Each of the errors is smaller than what the rules below allow for the function. During the runs the functions of the libraries are replaced by these. In addition the calls of the $44$ elementary functions of the C library were counted during jobs of every program that bounds a number in double precision: those that are left concern free numbers only, like the points that divide a path.

The balls and the matrices need only the operations in \eqref{eq:ieee}. In the discs the modulus of a complex number, $\arccos$, $\cos$, $\exp$ and two powers occur as well, for the values of Chebyshev polynomials between the wall and the end of the trial functions and in the error of the weight $H$ in the proof of Proposition~\ref{prop:Da}.
For all these functions the disc programs contain fixed allowances in place of the rules below: a relative one of $10^{-12}$ for a modulus or a power ($2\cdot10^{-15}$ for the end values of the trial functions, see point (4) below) and of $10^{-10}$ for the sums with an exponential, and for every $\cos j\theta$ an absolute one of $10^{-13}$ or more. The errors of the functions just described are at most a fifth of these allowances.
\begin{lemma}\label{lem:rounding}
Assume \eqref{eq:ieee}, and let the elementary functions be calculated as just described. Let the exact numbers $x,y$ be known up to $|x-\hat x|\le e_x$ and $|y-\hat y|\le e_y$. Let $\varrho=2\cdot10^{-15}$, and let $\operatorname{fl}$ denote the result of the machine. Then
\begin{align*}
|x\pm y-\operatorname{fl}(\hat x\pm\hat y)|&\le e_x+e_y+\varrho\,|\operatorname{fl}(\hat x\pm\hat y)|,\\
|xy-\operatorname{fl}(\hat x\hat y)|&\le|\hat x|e_y+|\hat y|e_x+e_xe_y+\varrho\,|\operatorname{fl}(\hat x\hat y)|,\\
|x/y-\operatorname{fl}(\hat x/\hat y)|&\le\frac{e_x+|\hat x/\hat y|\,e_y}{|\hat y|-e_y}+\varrho\,|\operatorname{fl}(\hat x/\hat y)|\qquad(e_y<|\hat y|),\\
|f(x)-\operatorname{fl}(f(\hat x))|&\le e_x\sup_{|\xi-\hat x|\le e_x}|f'(\xi)|+\varrho\,|\operatorname{fl}(f(\hat x))|
\end{align*}
for real and complex numbers, apart from underflow and overflow. For underflow $10^{-300}$ is added. A complex quotient gets $10^{-320}/(|\hat y|-e_y)$ in addition, because its parts may underflow before the last step, and it has no bound unless $10^{-305}\le|\hat y|\le10^{150}$. Where $|\operatorname{fl}(e^{\hat x})|<10^{-280}$, the error is at most $(1+10^{-12})\exp(\operatorname{Re}\hat x+e_x)+10^{-300}$. A result that overflows or is undefined has no bound. Here $f$ is a power or one of the elementary functions, taken away from its branch cut; $\tan$ is computed as $\sin/\cos$. For powers $x^p$ of real numbers that are formed by products and square roots the last term holds as it stands. For all other powers it is $\varrho\,(3+2|p\log\hat x|)\,|\operatorname{fl}(\hat x^p)|$, and for whole powers of complex numbers $(\varrho+3\cdot10^{-16}|p|)\,|\operatorname{fl}(\hat x^p)|$. For $e^x-1$ with a complex number $\hat x=a+ib$ the number $2\varrho\,(|e^a-1|+\min(b^2,1))$ is added. For $\sin$, $\cos$, $\operatorname{arsinh}$, angles, the logarithm of a complex number and $\log(e^x+e^y)$ an absolute error of at most $\varrho$ is added, and for the Gamma function $\varrho$ is replaced by $10^{-14}$. For the logarithm of the Gamma function the last term is $10^{-14}(1+|\operatorname{fl}(f(\hat x))|)$. For $\arcsin$ and $\arccos$, whose slope is unbounded at $\pm1$, the change is also at most $2\arcsin\bigl((e_x/2)^{1/2}\bigr)$, and the smaller bound is used. For three functions the first term is smaller: it is $|e^{\hat x}|(e^{e_x}-1)$ for the exponential, $-\log(1-e_x/\hat x)$ for the logarithm of a real number, and $\min(e_x^{1/2},\,e_x/\hat x^{1/2})$ for the square root of a real number, provided that the exact number $x$ is not negative. A maximum (minimum) has the error of the largest (smallest) entry if it is certain which entry that is, and otherwise at most the largest of the errors. A sum of $m\le10^6$ terms has at most the sum of their errors plus $(2^{-52}m+\varrho)\sum|\hat x_j|$.

These rules are used for double-precision numbers $\hat x$ and errors $e_x\ge0$ only. Whole powers are allowed up to $64$, other powers only of numbers that are certainly not negative, and certainly positive if $p<0$. Only the square root is also taken where $\hat x\ge0$ and $e_x>\hat x$. In all these places the exact number under the root is not negative, by its form, like a sum of squares, or by a test before. In the same way the exact arguments of $\arcsin$ and $\arccos$ lie in $[-1,1]$. The argument of the Gamma function lies between $0.3$ and $170$, that of its logarithm between $0.3$ and $10^9$. Maxima, minima and comparisons are allowed for real numbers only. A quotient whose denominator may vanish has no bound, and neither has a complex number that is not finite. An operation outside this domain gives a result without a bound, or it stops the run.
\end{lemma}
\begin{proof}
The first terms are the change of the exact result when $x,y$ are replaced by $\hat x,\hat y$. The last term bounds the rounding of the operation itself. It is at most $2^{-53}$ of the result for one real operation or a square root and a few times that for complex products and quotients, and $\varrho$ is $18$ times $2^{-53}$. For the elementary functions
the bounds given above are smaller than this. The three smaller first terms follow from $|e^x-e^{\hat x}|\le|e^{\hat x}|(e^{|x-\hat x|}-1)$, from the monotonicity of the logarithm, and from $|x^{1/2}-\hat x^{1/2}|=|x-\hat x|/(x^{1/2}+\hat x^{1/2})$ with $|x^{1/2}-\hat x^{1/2}|\le x^{1/2}+\hat x^{1/2}$. The machine divides complex numbers by $\hat y=a+ib$ with $|b|\le|a|$ in the form $(\cdot)/(a+b(b/a))$, and similarly for $|a|<|b|$. In the range given for $|\hat y|$ this denominator neither overflows nor underflows, and a product in the numerator loses at most $2^{-1074}$ by underflow. In a product of three factors (there are never more), or in the slope of a power, a number that underflowed may meet a large factor later. There the factors are taken in an order in which this does not happen, or a term for it is added. The bound for small exponentials holds because $|e^{\hat x}|(e^{e_x}-1)<\exp(\operatorname{Re}\hat x+e_x)$.
\end{proof}

The bounds $e_x$ are computed in double precision too, and every one of them is enlarged by the factor $1+10^{-9}$. This is more than the rounding in these short formulas and in the sum of up to $10^6$ errors. We wrote a type of number $(\hat x,e_x)$ with these rules, and a loader that runs the \emph{same source files} on it. So the programs were not translated by hand, apart from the places that follow. In a few places the loader replaces an expression, and it stops if it does not find it exactly once: for points (2) and (3) below, for quotients like $(1-e^{-ab})/a$ that need a rule of their own, and where a loop is written as one sum. It also replaces some functions as a whole. Most of them only hand over what the plain program has found, like the nodes of a path, the weights or the end of a search, with the errors of points (2) to (4), or do the same steps for many cells in one call. One is a calculation of its own: for the polynomials of Lemma~\ref{lem:march}, as they stand, it forms all coefficients of the residual and the jumps from one polynomial to the next. The list belongs to the programs. Four points need care.
\begin{enumerate}
\renewcommand{\labelenumi}{(\arabic{enumi})}
\item \emph{Decisions.} A comparison, also one for equality, is certain if the numbers differ by more than the sum of their errors or if both are exact. If it is not, both branches are followed and the error covers both results, or the cell counts as not proved. Only a choice between two valid bounds may go either way.
\item \emph{Free numbers.} The points that divide a path, the weights, the polynomials in Lemma~\ref{lem:march} and the bound $\mathcal E$ in the last comparison of Section~\ref{sec:wall} may be any numbers. The computed ones are therefore taken as exact, and only what is proved for them carries errors. The same holds for the number of steps, and for the values at which a search stops: a search may run without errors, because only the last comparison counts, which carries them.
On a straight piece of a path off the real axis it is the piece that has to be exact, because its direction is used and the cut-off of Section~\ref{sec:outer} is differentiated twice. Near the wall the steps are so short that rounding would turn them. There the dividing points are points of the exact piece, which ends exactly at the wall, and the computed ones differ from them by at most $2\cdot10^{-15}$ of their size, on the chord from the axis by at most $10^{-14}$. This is their error. The runs for Propositions~\ref{prop:strip} and~\ref{prop:large} test it for each node in exact rational arithmetic, with the sines and cosines of the two angles to $30$ digits. The estimate of $\delta$ in Step~3 of Section~\ref{sec:strip} uses the same last piece. There the ends of the piece are computed numbers with errors. Each node is tested in double precision against the line through the computed ends, only half of its error is allowed for the distance, and the errors of the ends are added.
On the ray of Section~\ref{sec:wall} the trial functions end at a computed point. The ray goes through this point, and the way to it is divided into equal cells, whose length is the length of all cells of the ray. So the angle, the length $0.05$ of a cell, the numbers $\rho_c$, $\rho_n$ and the lengths $4$ and $2$ in the cut-offs are the written ones only up to a small relative error. The runs give each of them the relative error $2\cdot10^{-15}$. This is enough: there are only $470$ possible end points, and for all of them the deviations, computed with $60$ digits, are at most $3\cdot10^{-16}$.
For the polynomials this includes the coefficients of the residual that vanish in exact arithmetic, and the small jump where one polynomial ends and the next begins.
The points of all other partitions, in equal steps or with equal quotients, carry their rounding errors. The only exception is the partition for Proposition~\ref{prop:ends}, whose points are free numbers. There the runs test that both ends are exact and that the points increase.
\item \emph{Recursions.} Where a bound follows a computed centre along a path, the rounding error of the centre joins the radius at each step, and the computed number becomes the new centre. Otherwise the errors would grow like $\exp\int2|y|$, although the equation damps them. Where a separate bound belongs to the difference of two such functions, it grows by the errors of both centres.
\item \emph{Constants.} A decimal constant or a product of a few of them gets a relative error of $2\cdot10^{-15}$, and so does a computed number that enters from outside. Among these are the upper bounds for the trial functions of Section~\ref{sec:wall}, which come from the discs with a factor $1+10^{-10}$ or by one modulus and one sum. Exact are only multiples of $2^{-20}$ up to $2^{12}$, whole numbers up to $2^{31}$ and those that are written as integers, and $\infty$, which stands for a missing bound. This is right for fractions $p/q$ with $q\le10^5$, thus for decimals with at most five digits after the point: if such a fraction is not equal to $m\,2^{-20}$, it differs from it by at least $2^{-20}/q>9\cdot10^{-12}$, and from a whole number by at least $1/q$, but the relative error $2\cdot10^{-15}$ makes at most $8.2\cdot10^{-12}$ and $4.3\cdot10^{-6}$. In samples from the runs of every program, the only finite numbers that counted as exact were whole numbers and multiples of $2^{-8}$, like $0.25$ or $393.25$. The discs of the trial functions and the rows of the table of $S_n(q)$ are proved bounds already and are taken as they stand. The edges of the cells are exact, and neighbouring cells have the same edge. In the formulas for the wall region the edges and the half widths of the cells are moved outwards by a relative amount of $10^{-12}$. For the core matrix the edges are moved by $10^{-13}$, and the half widths in the residual by $10^{-12}$ and by $10^{-14}$ of the edge. All this is far more than the rounding errors of these numbers. The number $A$ of (R1) is read from a table and gets the relative error $10^{-12}$, and every run tests that this interval contains the number calculated with errors.
\end{enumerate}
\emph{Fixed limits.} A few exponents, rates and denominators have a fixed limit in the programs, so that nothing overflows and nothing is divided by zero: for example $1-\mathfrak g$ is not taken below $10^{-9}$. Such a limit must not make an upper bound smaller than the printed one. So where it could, the program tests, with the errors included, that the limit is not reached by any number that enters the bound, and otherwise the cell counts as not proved. Every other limit is harmless for one of these reasons: the number is free; the limit makes a bound larger or is a valid bound itself, like $2$ for the distance of two cosines; another test refuses the cell if the limit is reached; or the entry is not used. In a separate test each of the $16$ limits of the first kind in the two complex-path programs was set so that an accepted cell reaches it, and the cell was refused every time.

\emph{A series.} For the function $d$ of Section~\ref{sec:loop} the programs need $(e^z-1)/z$, where $z$ is $2\eta$ times the step. For $|z|\le10^{-6}$ they take $1+z/2$. In a step of length $\Delta$ this leaves out at most $\frac16|z|^2e^{|z|}\Delta$. This number is added to the error of $d$ at the end of the step and to the bound of $|d|$ inside it, and $|2\eta|$ times this number to the bound of $|d'|$.

The table gives the results. In every program all cells were computed in this way, and all inequalities hold with the errors included. For the wall region and the core matrix only the bounds that include the errors were stored, so the last column has no number there. The programs halve a cell only if it misses its limit. So the largest quotient comes close to the limit whenever cells had to be cut, as for the core matrix, where the limit is $1$, and on the complex path, where it is $0.98$.
\begin{center}
\small
\begin{tabular}{lllll}
\toprule
Proposition & Quantity & Needed & Proved, with errors & Largest error\\
\midrule
\ref{prop:wall}, $K^2\le150$ & $L|D|$ & $>0$ & $0.010$ & included\\
\ref{prop:wall}, $K^2\ge150$ & $L|D|$ & $>0$ & $0.087$ & included\\
\ref{prop:corematrix} & needed/proved in (R1)--(R4) & $\le1$ & $0.9999999$ & included\\
\ref{prop:outward} & final sum & $<1$ & $0.183$ & $2\cdot10^{-11}$\\
\ref{prop:negative} & $M|D-D_a|/0.77$ & $<1$ & $0.426$ & $6\cdot10^{-11}$\\
\ref{prop:damping} & the same & $<1$ & $0.170$ & $3\cdot10^{-11}$\\
\ref{prop:right} & the same & $<1$ & $0.306$ & $6\cdot10^{-13}$\\
\ref{prop:strip} & the same & $<1$ & $0.980$ & $2\cdot10^{-5}$\\
\ref{prop:large} & the same & $<1$ & $0.144$ & $3\cdot10^{-3}$\\
\ref{prop:ends} & the same & $<1$ & $0.314$ & $6\cdot10^{-4}$\\
\bottomrule
\end{tabular}
\end{center}
The numbers $0.9999999$ for the core matrix and $0.980$ for Proposition~\ref{prop:strip} are the limits at which the halving of cells ends. They are no margins. In the row of Proposition~\ref{prop:ends} the largest error belongs to case (iii); the gain $0.198$ for $n=1$ in case (ii) contains a larger one, $0.0092$. The row of the core matrix also contains a second test of the factor $1.08$ in the proof of Proposition~\ref{prop:outward}, which follows from (R2). (R5) is tested apart: $|\widetilde R_{WU}|\ge0.005$ in all $2{,}513$ cells where it asks something.

The operations of the new type were tested against $60$ digits, at $400$ random arguments or on random arrays, and the functions also at thousands of arguments next to the places where they are singular. The true error comes close to the bound in most of these tests and exceeds it in none. The type and its rules were checked more than once, and rare cases were repaired: among them the product of $0$ and an infinite error, the rule for $\arcsin$ next to $1$, a maximum whose own error was lost in rounding, very small exponentials, and complex quotients with an overflow or underflow on the way. For each of them there is a test now. All runs in the table were made with the final version of the type.

\subsection{Checks}
Except for the covering tests in item 2, none of the following is part of the proof. It is what we did to find errors, and it found some.
\begin{enumerate}
\item \emph{A second derivation.} Every lemma and every program was checked line by line a second time, and the formulas were derived again. In the programs this found gaps that no test had shown, for example a bound for the kernel \eqref{eq:zkernel} that is false for neighbouring points at the wall when $k$ is large.
All computations that depended on such a place were repeated.
\item \emph{Nothing is left out.} For the covers of the wall region, the core matrix, the complex paths with the start of $U_a$, the auxiliary problem and the boxes for $n\ge1$ and $n=0$ a separate program tests in exact arithmetic that the cells join and fill the set. It fails when one cell is removed, and for the boxes also when a region, a whole $n$ or the last interval of $k^2$ is removed. For the boxes with $n\ge1$ the exact tests concern the boxes inside of each region and the joints of the regions in $(k^2,\alpha)$. That every region begins where Proposition~\ref{prop:energy} ends and contains the whole range of $\omega$ of Proposition~\ref{prop:speed} is proved in ball arithmetic by the program that makes the list of regions; the separate program tests it at $200$ points below each first region and at $4000$ random points. The cells of Lemma~\ref{lem:limits}, Propositions~\ref{prop:Da}, \ref{prop:right} and \ref{prop:outward} and the part for small $\lambda$ come from loops inside the programs and join by construction. That the regions of Section~\ref{sec:map} contain every parameter was proved by hand in Lemma~\ref{lem:map} and again by a solver for polynomial inequalities over the reals.
\item \emph{True values.} Each bound was compared with the true value at random points, computed by a separate integration: residuals, kernels, the decay of $U_a$, the core flow, the core matrix, and $D-D_a$. No true value exceeds its bound. Here and in all descriptions of tests a true value is the result of such an integration. It is computed in floating point and has a small error of its own.
\item \emph{Planted errors.} Errors were put into copies of the programs on purpose, to see whether the tests notice them. Most of them were noticed. The others change a bound by less than its distance from the true values, so no comparison with true values can show them; there we rely on the second derivation.
\item \emph{The function $D$.} It was computed in two ways, from \eqref{eq:system} and from the velocity and the pressure in \eqref{eq:momentum}. At five points with $\operatorname{Re}\sigma=0$ the results agree up to a relative difference of $8\cdot10^{-9}$. For $n=k=1$ the zeros of $D$ agree with the eigenvalues in \cite[Table~1]{MeseguerTrefethen} in all ten digits given there, for the centre mode and the wall mode at $\mathrm{Re}=10^3$ and at $\mathrm{Re}=10^4$. The zeros at the centre modes were found with contour integrals, because $D$ has a pole next to each of them, at $\mathrm{Re}=10^4$ at a distance of only $1.4\cdot10^{-7}$ in the complex wave speed $i\sigma/\alpha$.
\item\label{item:final} \emph{The final claims.} At $1500$ random points of the whole range $10^5\le\alpha\le10^{10}$, $1\le n\le40$, $K\le L$, $-0.21\le\lambda\le1.49$, $-\mathfrak d\le\operatorname{Re}\sigma\le0$, many of them near the borders of the regions and half of them at $\operatorname{Re}\sigma=-\mathfrak d$, and at $100$ more points in case (ii) of Proposition~\ref{prop:ends} with $\lambda\le10^{-4}$, $n\le20$ and $10^9\le\alpha\le10^{11}$, $D$ and $D_a$ were computed by integrating \eqref{eq:matrixriccati} along the real axis, which uses none of our paths, weights and kernels.
Every point lies in a region, and every claim holds. Case (iii) of Proposition~\ref{prop:ends} needs $\alpha>10^{22}$ and is not sampled. For $|s|\ge14$ the true $M|D-D_a|$ is at most $0.027\cdot0.77$ and at most $0.063$ of the bound of its region, and the smallest $M|D_a|$ is $0.858$, where Proposition~\ref{prop:Da} says $0.77$. For $|s|\le14$ the smallest $L|D|$ is $0.2278$.
\end{enumerate}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}